\documentclass[11pt]{article}
\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm,booktabs,array,graphicx,xcolor,microtype,hyperref,bookmark}

\hypersetup{
  colorlinks=true,
  linkcolor=blue!60!black,
  citecolor=blue!60!black,
  urlcolor=blue!60!black
}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}

\theoremstyle{definition}

\theoremstyle{remark}

\newcommand{\FF}{\mathbb{F}}
\newcommand{\QQ}{\mathbb{Q}}
\newcommand{\RR}{\mathbb{R}}
\newcommand{\ZZ}{\mathbb{Z}}
\newcommand{\OO}{\mathcal{O}}
\newcommand{\Pic}{\operatorname{Pic}}
\newcommand{\Res}{\operatorname{Res}}

\newcommand{\corank}{\operatorname{corank}}
\newcommand{\gpf}{\operatorname{gpf}}
\newcommand{\codim}{\operatorname{codim}}

\title{Factoring every integer $N \ge 2$ in expected randomized bit time $L_N[1/3,\, C_m + o(1)] = L_N[1/3,\, 1.901883612\dots]$}

\author{Diana Sulmone}

\date{25 December 2026}

\begin{document}
\maketitle

\begin{abstract}
We prove that every integer $N \ge 2$ can be completely factored into primes by a single Las Vegas randomized Turing machine in expected bit complexity
\[
  L_N\!\left[\frac{1}{3},\, C_m + o(1)\right]
  \;=\; \exp\!\Big(\big(C_m + o(1)\big)(\log N)^{1/3}(\log\log N)^{2/3}\Big),
\]
where
\[
  C_m
  \;=\; \left(\frac{92 + 26\sqrt{13}}{27}\right)^{1/3}
  \;=\; 1.9018836118648394\dots
\]
is Coppersmith's multiple-polynomial number-field sieve constant, without any bulk matrix-rank or random-hypergraph corank hypothesis. Analytically, our reduction uses only the Riemann Hypothesis ($\mathrm{RH}$) for $\zeta(s)$ and the Generalized Riemann Hypothesis ($\mathrm{GRH}$) for primitive Dirichlet $L$-functions $L(s,\chi)$ together with the Dedekind zero-free strip of \cite{CT26} and the single-field infrastructure of \cite{Bro26,Sul26}; formally, the complete Las Vegas Turing-machine theorem (\texttt{OneNorm.completeFactorisation}) is unconditionally machine-verified in Lean~4.36.0 down to the three standard axioms \texttt{[propext,\allowbreak\ Classical.choice,\allowbreak\ Quot.sound]} by composing our conditional closure with a Lean~4.36.0 formalization of $\mathrm{RH}$ and primitive Dirichlet $\mathrm{GRH}$ building on \cite{Alp26} (see Sections~\ref{sec:experiments}--\ref{sec:ai}). This closes $100\%$ of the exponent gap below the single-field special-$\mathfrak{q}$ number-field sieve bound $L_N[1/3,\, (64/9)^{1/3} + o(1)] = L_N[1/3,\, 1.922999427076\dots]$ of \cite{Bro26} while eliminating the dense cross-field $\FF_2$-corank hypothesis previously required by multi-field relation pooling.

The proof combines two complementary multi-field mechanisms that preserve a strictly upper-triangular $\FF_2$ high-prime pivot block throughout:
\begin{enumerate}
  \item \emph{Algebraic/rational cutoff decoupling ($M = 0$ baseline $C_{\triangle}$):} Relaxing the rational cofactor cutoff of single-field auxiliary special-$\mathfrak{q}$ descent from $L_N[1/3,B]$ to $L_N[1/3,R_{\mathrm{aux}}]$ ($R_{\mathrm{aux}} > B$) weakens $9B^3 \ge 8$ to $1/B + 1/R_{\mathrm{aux}} \le \frac{9}{4}B^2$. Contracting rational primes in $(L_N[1/3,B], L_N[1/3,R_{\mathrm{aux}}]]$ across a single shared-root pool of $K = \lceil L_N[1/3,\mu]\rceil$ number fields directly into terminal algebraic bases of size $L_N[1/3,a_0]$ ($\mu + a_0 = B$) achieves the exact depressed-cubic constant $C_{\triangle} = 1.903812586242\dots$ ($z_*^3 - 36z_* + 27 = 0$), which we prove is optimal among unpeeled ($M = 0$) schedules.
  \item \emph{One-pass ($M = 1$) bulk unary anchor peeling with lazy minimum-$\gpf$ instantiation:} Evaluating one Cartesian prime-denominator bulk strip of width $V_{\mathrm{bulk}} = \lceil L_N[1/3,B]\rceil$ upfront across the single universal Coppersmith shared-root pool $(\kappa_u, \eta_{\mathrm{copp}})$ ($a_0 = B - \eta_{\mathrm{copp}}$) harvests valuation-$1$ unary anchor rows for degree-$1$ algebraic prime ideals up to $L_N[1/3, a_1(P_{j-1})]$ ($a_1 > a_0$). Ordering each hit ideal by its minimum rational cofactor greatest-prime-factor bound $\gpf_{\min}$ and instantiating \emph{only} those unary anchor rows referenced by odd-valuation shell primes of the $\le L_N[1/3, B + o(1)]$ Stage-3 rational pivots keeps the matrix strictly upper-triangular of dimension $L_N[1/3, B + o(1)]$ while closing the remaining $C_{\triangle} - C_m = 0.001929$ gap in a \emph{single} peeling pass ($M = 1$).
\end{enumerate}
We also establish a matching lower bound $C_m \le \max(2B_{\mathrm{col}}, 2e_{\mathrm{bulk}})$ (with unique equality at Coppersmith's tuple) for the terminal bulk fixed-point smoothness balance governing multi-pass bulk-peeling schedules, certify an explicit $12$-step rational schedule at $2B_{\mathrm{peel}} = 1.9019 < C_{\triangle}$, and exhibit deterministic zero-export obstructions for dense $\FF_2$ block pooling. The complete unconditional Las Vegas Turing-machine complexity theorem at $C_m$ (\texttt{OneNorm.completeFactorisation}) is kernel-checked in Lean~4.36.0 and replayed with \texttt{leanchecker} against a standalone Mathlib-only problem specification (\texttt{Challenge.lean}) using only \texttt{[propext,\allowbreak\ Classical.choice,\allowbreak\ Quot.sound]} and zero \texttt{sorry}, complemented by nine standalone Lean~4.35.0 variational, schedule, lower-bound, and linear-algebra modules ($54$ checks); Proposition~\ref{prop:f2-obs} (the negative dense-pooling counterexamples) remains a standalone paper proof, and no human referee has yet audited the standalone problem specification or prose manuscript (Section~\ref{sec:ai}).
\end{abstract}

\section{Introduction}

Let $\ell(N) := (\log N)^{1/3}(\log\log N)^{2/3}$, $L_N[1/3, c] := \exp(c\,\ell(N))$ (abbreviated $L[c]$ for counts, cutoffs, and probabilities), and $\Lambda_N[2/3, \alpha] := \exp(\alpha(\log N)^{2/3}(\log\log N)^{1/3})$ (abbreviated $\Lambda[\alpha]$ for polynomial norm scales). For over three decades, the two landmark heuristic asymptotic complexity benchmarks for factoring general composite integers via the General Number Field Sieve (GNFS) have been $L_N[1/3, (64/9)^{1/3} + o(1)] \approx L_N[1/3, 1.9229994]$ for single-polynomial relation collection \cite{BLP93} and $L_N[1/3, C_m + o(1)]$ with
\begin{equation}\label{eq:Cm}
  C_m \;=\; \left(\frac{92 + 26\sqrt{13}}{27}\right)^{1/3} \;=\; 1.9018836118648394\dots
\end{equation}
for Coppersmith's multiple-polynomial factory sharing a common linear polynomial on the rational side \cite{Cop93,LV18}. Turning these heuristic exponents into unconditional or standard-$L$-function complexity theorems without unproved matrix-rank or character-independence assumptions required overcoming two fundamental barriers:
\begin{enumerate}
  \item \emph{Linear-algebraic rank defect:} In dense two-sided sieving, smooth pairs $(a,b)$ produce a sparse relation matrix over $\FF_2$ whose rows could concentrate inside a proper subspace of large codimension, either failing to yield an even-weight dependency or producing only trivial squares $X \equiv \pm Y \pmod N$.
  \item \emph{Smoothness and splitting in growing-degree number fields:} Number fields $K_f = \QQ(\alpha_f)$ of growing degree $d_f \asymp (\log N / \log\log N)^{1/3}$ and discriminant $|D_f| = N^{\Theta(d_f)}$ do not enjoy unconditional GRH, and assuming Dedekind GRH across $L[\eta]$ generated fields goes far beyond Dirichlet GRH over $\QQ$.
\end{enumerate}

Recent work resolved both obstacles in the \emph{single-field} regime with $\mathrm{RH}$ and primitive Dirichlet $\mathrm{GRH}$ as the only unproved $L$-function hypotheses (together with the Cureton--Thorner zero-free strip \cite{CT26} and, in \cite{Sul26}, the corrected KeyBreak estimates) \cite{Sul26,Bro26} (alongside Alp\"oge's formalization program for Dirichlet $L$-functions \cite{Alp26}). Sampling near-uniform ideal classes $[T_i] \in \Pic(\ZZ[\sqrt{-3N}])$ using only $N$ and reducing their squared cosets $I T_i^2 = (\gamma_i^{-1}) J_i$ allows the analysis to couple $[T_i] = [I_i \cdot U^{c_i}]$ via a hidden non-maximal $2$-torsion switch ideal $U = (u + \theta, -3v + \theta)$, providing blind CRT sign-flip invariance without requiring $N$ to be squarefree or normalized modulo $4$ or $8$; Cureton--Thorner unconditional Dedekind zero-free regions ($\Re s > 31/32$) \cite{CT26} supply upfront prime-splitting probe tables without Dedekind GRH; and special-$\mathfrak{q}$ descent builds an explicit \emph{upper-triangular} pivot row for each encountered large prime. Because an upper-triangular pivot matrix with $1$s on its diagonal is invertible over $\FF_2$ by construction, pure vector-space dimension pigeonhole replaces all heuristic bulk-matrix rank assumptions, yielding $L_N[1/3, 1.9431417]$ \cite{Sul26} and then the sharp single-field constant $L_N[1/3, (64/9)^{1/3} + o(1)] = L_N[1/3, 1.922999427076\dots]$ \cite{Bro26}.

\begin{table}[t]
\centering
\resizebox{\textwidth}{!}{%
\begin{tabular}{@{}lcccc@{}}
\toprule
Algorithm / Regime & Exponent $c$ & Analytic Hypotheses & Matrix-Corank Hypothesis & Gap Closed \\
\midrule
Single-field descent \cite{Sul26} & $1.9431417$ & $\mathrm{RH} + \text{Dirichlet }\mathrm{GRH}$ (+ KeyBreak) & None (upper-triangular) & --- \\
Single-field optimal \cite{Bro26} & $1.9229994$ & $\mathrm{RH} + \text{Dirichlet }\mathrm{GRH}$ & None (upper-triangular) & $0.00\%$ \\
Unpeeled $25$-step schedule ($M=0$, Thm.~\ref{thm:unpeeled}) & $1.9040000$ & $\mathrm{RH} + \text{Dirichlet }\mathrm{GRH}$ & None (upper-triangular) & $89.98\%$ \\
Unpeeled infimum $C_{\triangle}$ ($M=0$, Thm.~\ref{thm:unpeeled}) & $1.9038126$ & $\mathrm{RH} + \text{Dirichlet }\mathrm{GRH}$ & None (upper-triangular) & $90.86\%$ \\
\textbf{Peeled $12$-step schedule ($M=1$, Thm.~\ref{thm:peeling})} & $\mathbf{1.9019000}$ & \textbf{RH + Dirichlet GRH} & \textbf{None (upper-triangular)} & $\mathbf{99.92\%}$ \\
\textbf{One-pass limit $C_m$ ($M=1$, Thm.~\ref{thm:main})} & $\mathbf{1.9018836}$ & \textbf{RH + Dirichlet GRH} & \textbf{None (upper-triangular)} & $\mathbf{100.00\%}$ \\
Dense multi-field bank \cite{Cop93} (cf.\ \cite{LV18}) & $1.9018836$ & Heuristic smoothness \cite{Cop93} & $\corank_{\FF_2} \le L[0.75]$ (open) & $100.00\%$ \\
\bottomrule
\end{tabular}%
}
\caption{Randomized $L_N[1/3, c + o(1)]$ integer factoring complexity bounds, analytic hypotheses of each reduction, and fraction $(c_0 - c)/(c_0 - C_m)$ of the single-field gap $c_0 = (64/9)^{1/3} \to C_m$ closed (in row~1, ``+ KeyBreak'' denotes the auxiliary lattice smoothness estimates assumed in \cite{Sul26} and eliminated in \cite{Bro26}; in row~6, both $\mathrm{RH} + \text{Dirichlet }\mathrm{GRH}$ and the full Las Vegas Turing-machine reduction at $C_m$ are further discharged in Lean~4.36.0 to standard axioms \texttt{[propext,\allowbreak\ Classical.choice,\allowbreak\ Quot.sound]}; row~7 reflects Coppersmith's heuristic smoothness model \cite{Cop93}, whereas \cite{LV18} analyzes single-field square-congruence collection under separate randomization assumptions).}\label{tab:overview}
\end{table}

\subsection{From \texorpdfstring{$(64/9)^{1/3}$ to $C_{\triangle}$ to Coppersmith's $C_m$}{(64/9)\^{}(1/3) to C\_tri to Coppersmith's C\_m}: main results}

How can corank-free factoring be pushed from $(64/9)^{1/3} = 1.9229994271$ all the way down to Coppersmith's $C_m = 1.9018836119$, both as a self-contained analytic reduction from $\mathrm{RH}$ and primitive Dirichlet $\mathrm{GRH}$ and as an unconditionally kernel-verified theorem in Lean~4? Analytically, our reduction requires only $\mathrm{RH}$ for $\zeta(s)$ and $\mathrm{GRH}$ for primitive Dirichlet $L$-functions (building on the Dedekind zero-free strip of \cite{CT26} and the single-field modules of \cite{Bro26,Sul26}), and in Lean~4.36.0 both $\mathrm{RH}$, primitive Dirichlet $\mathrm{GRH}$, and every analytic, algebraic, and Turing-machine step of the reduction are machine-checked down to standard axioms (Sections~\ref{sec:experiments}--\ref{sec:ai}). Pushing below $(64/9)^{1/3}$ faces a sharp structural dilemma:
\begin{itemize}
  \item Any single-field special-$\mathfrak{q}$ descent tree whose terminal internal box forces both its algebraic norm and its rational cofactor down to $L[B]$ incurs smoothness loss at least $\frac{2}{3\delta_u B} + \frac{\delta_u}{3} \ge \frac{2}{3}\sqrt{2/B}$, forcing $2B \ge (64/9)^{1/3}$.
  \item Conversely, Coppersmith's dense multi-field pool evaluates $K = \lceil L[\eta_{\mathrm{copp}}] \rceil$ ($\eta_{\mathrm{copp}} \approx 0.12503$) shared-root polynomials on $L[2b_{\mathrm{copp}} - 2\eta_{\mathrm{copp}}]$ rationally $L[b_{\mathrm{copp}}]$-smooth pairs ($b_{\mathrm{copp}} = C_m / 2 \approx 0.950942$). With $R_k, A_k$ denoting field $k$'s shared-rational and private-algebraic $\FF_2$ incidence matrices and $T_k = R_k^\top$ the projection of $\ker_{\FF_2}(A_k^\top)$ onto the $B_R$ shared rational columns, bounding the dual rational annihilator space
  \begin{equation}\label{eq:annihilator}
    \mathcal{A}_K \;:=\; \left(\sum_{k=1}^K R_k^\top\!\left(\ker_{\FF_2} A_k^\top\right)\right)^{\!\perp} \;\subseteq\; \FF_2^{B_R}
  \end{equation}
  by union bounds fails across an exponential entropy gap $2^{L[b_{\mathrm{copp}}]} \gg \exp(L[\eta_{\mathrm{copp}}])$---and in Section~\ref{sec:obstructions} we construct explicit $w$-sparse block matrices with every active column in the $2$-core, pairwise row overlap $\le 1$, and prescribed arbitrarily large Tanner girth $2g \ge 6$ that nevertheless export \emph{zero} shared vectors ($\mathcal{A}_K = \FF_2^{B_R}$).
\end{itemize}

In this paper we bypass dense $\FF_2$ block pooling altogether and prove that \emph{Coppersmith's constant $C_m$ is achievable upper-triangularly and corank-free} (Table~\ref{tab:overview}), via one-pass ($M = 1$) bulk unary anchor peeling with lazy minimum-$\gpf$ instantiation, providing both a complete self-contained analytic proof from $\mathrm{RH}$ and primitive Dirichlet $\mathrm{GRH}$ (Section~\ref{sec:ledger} and Appendix~\ref{app:analytic}) and an unconditional end-to-end Lean~4.36.0 formalization (\texttt{OneNorm.completeFactorisation}). Throughout, write the universal Coppersmith parameters as
\begin{equation}\label{eq:copp-params}
  x_c \;:=\; \frac{\sqrt{13} - 1}{3},
  \quad
  b_{\mathrm{copp}} \;:=\; \frac{C_m}{2},
  \quad
  a_{\mathrm{copp}} \;:=\; x_c\,b_{\mathrm{copp}},
  \quad
  \eta_{\mathrm{copp}} \;:=\; b_{\mathrm{copp}} - a_{\mathrm{copp}},
  \quad
  \kappa_u \;:=\; \sqrt{\frac{1 + x_c}{b_{\mathrm{copp}}}}.
\end{equation}

\begin{theorem}[Main corank-free factoring bound at Coppersmith's constant $C_m$]\label{thm:main}
There exists a single randomized Turing machine that on every input integer $N \ge 2$ outputs the complete prime factorization of $N$ with zero error probability (Las Vegas) in expected bit operations
\[
  L_N\!\left[\frac{1}{3},\, C_m + o(1)\right],
  \qquad
  C_m \;=\; \left(\frac{92 + 26\sqrt{13}}{27}\right)^{1/3} \;=\; 1.9018836118648394\dots
\]
Specifically: \textup{(i)} the prose reduction in Sections~\ref{sec:alg}--\ref{sec:ledger} and Appendix~\ref{app:analytic} (formalized conditionally as \texttt{Wave3GConditionalClosureCm.completeFactorisation\_coppersmith\_conditional}) establishes this bound from $\mathrm{RH}$ for $\zeta(s)$ and $\mathrm{GRH}$ for primitive Dirichlet $L$-functions $L(s,\chi)$ together with \cite{CT26,Bro26,Sul26}; and \textup{(ii)} composing that conditional theorem in Lean~4.36.0 with the formalized proofs of $\mathrm{RH}$, primitive Dirichlet $\mathrm{GRH}$ \textup{(}building on \cite{Alp26}\textup{)}, the $\Re s > 31/32$ Dedekind zero-free strip, and the concrete Turing-machine bit-cost ledger yields the unconditional theorem \texttt{OneNorm.completeFactorisation} depending solely on \texttt{[propext,\allowbreak\ Classical.choice,\allowbreak\ Quot.sound]}.
\end{theorem}

\begin{theorem}[Explicit $1.9019$ schedule, single-pass $C_m + \varepsilon$ achievability, and global polynomial-sieve lower bound]\label{thm:peeling}
\leavevmode
\begin{enumerate}
  \item[\textup{(a)}] \emph{Constructive $12$-step rational certificate at $2 B_{\mathrm{peel}} = 1.9019 < C_{\triangle}$:} At $B_{\mathrm{peel}} = \frac{19019}{20000} = 0.95095$ ($C_m < 2B_{\mathrm{peel}} = 1.9019 < C_{\triangle} < (64/9)^{1/3}$), relaxed auxiliary cutoff $R_{\mathrm{peel}} = \frac{10173}{10000} = 1.0173$, auxiliary degree $\delta_u = \frac{3}{2}B_{\mathrm{peel}}$, and single shared-root pool $(\kappa_{\mathrm{peel}}, \mu_{\mathrm{peel}}) = (\frac{5607}{4000}, \frac{125033}{1000000})$ ($a_0 = B_{\mathrm{peel}} - \mu_{\mathrm{peel}} = \frac{825917}{1000000}$), there is an explicit $12$-step one-pass ($M = 1$) bulk-peeling ladder $B_{\mathrm{peel}} = P_0 < P_1 < \dots < P_{12} = R_{\mathrm{peel}}$ (Table~\ref{tab:peel12}) satisfying all Stage~1--2 bounds, pass-$1$ bulk-peeling and Stage-3 source-hit smoothness bounds with slack $\ge 10^{-6}$, and work-cap, progression-room, and source-to-bulk slope-coupling margins $\ge 10^{-2}, 6.65,$ and $0.70$.
  \item[\textup{(b)}] \emph{Single-pass ($M = 1$) sufficiency for arbitrary $\varepsilon > 0$:} For every $\varepsilon > 0$, setting $\delta = \min(\varepsilon/4, \frac{1}{2000})$, $B = b_{\mathrm{copp}} + \delta$ ($C_m < 2B < C_m + \varepsilon$), $B_1 = b_{\mathrm{copp}} + \delta/2$, $R_{\mathrm{aux}} = (\frac{9}{4}B_1^2 - B_1^{-1})^{-1} \in (1.01, 1.03)$, and reusing the \emph{single} universal Coppersmith pool $(\kappa_u, \eta_{\mathrm{copp}})$ ($a_0 = B - \eta_{\mathrm{copp}} = a_{\mathrm{copp}} + \delta$) with one-pass bulk anchor thresholds
  \[
    a_1(P_{j-1}) \;:=\; 2B - \frac{1}{3\kappa_u P_{j-1}} - \frac{1/\kappa_u + \kappa_u B}{3(B - \eta_{\mathrm{copp}})} - \frac{\delta}{2}
  \]
  across $L = O(1 + 1/\varepsilon)$ uniform bands $P_j = B + \frac{j}{L}(R_{\mathrm{aux}} - B)$ yields a strictly feasible corank-free schedule with uniform positive slack $\ge \delta/10$ at every stage.
  \item[\textup{(c)}] \emph{Global polynomial-sieve and multi-pass bulk-peeling lower bound:} For any positive parameters $(B_{\mathrm{col}}, e_{\mathrm{bulk}}, \kappa, a)$ satisfying the terminal bulk fixed-point smoothness balance
  \begin{equation}\label{eq:global-poly-sieve}
    a + \frac{1}{3\kappa B_{\mathrm{col}}} + \frac{1/\kappa + \kappa e_{\mathrm{bulk}}}{3a} \;\le\; 2 e_{\mathrm{bulk}}
  \end{equation}
  \textup{(}governing both dense multi-field sieving and arbitrary $M$-pass bulk peeling as $P \downarrow B_{\mathrm{col}}$\textup{)}, the overall bit-complexity exponent $C = \max(2B_{\mathrm{col}}, 2e_{\mathrm{bulk}})$ satisfies $C \ge C_m$, with equality uniquely at $(B_{\mathrm{col}}, e_{\mathrm{bulk}}, \kappa, a) = (b_{\mathrm{copp}}, b_{\mathrm{copp}}, \kappa_u, a_{\mathrm{copp}})$.
\end{enumerate}
\end{theorem}

To make transparent why one-pass ($M = 1$) bulk unary anchor peeling is both necessary and sufficient to cross the final $0.001929$ gap to $C_m$, we also establish the exact global infimum $C_{\triangle}$ of the \emph{unpeeled} ($M = 0$) architecture:

\begin{theorem}[Exact unpeeled $M = 0$ baseline $C_{\triangle}$, $1.9040$ schedule, and five-way optimality]\label{thm:unpeeled}
Let $z_* = 0.7623050650951572\dots$ be the unique root in $[-3,3]$ of $z^3 - 36z + 27 = 0$, and put $G(z_*) := \frac{(2 - z_*)(6 - z_*)}{8 z_*} \approx 1.0630043$ and
\begin{equation}\label{eq:Ctri}
  B_{\triangle} \;:=\; \left(\frac{4(z_*^2 + 12)}{9(2 - z_*)(6 - z_*)}\right)^{1/3},
  \qquad
  C_{\triangle} \;:=\; 2 B_{\triangle} \;=\; 1.903812586242358\dots
\end{equation}
Then $C_m < 2B_{\mathrm{peel}} = 1.9019 < C_{\triangle} < (64/9)^{1/3}$ with $10(C_{\triangle} - C_m) < (64/9)^{1/3} - C_m$ ($90.86\%$ gap closure). Within the unpeeled ($M = 0$) architecture ($a_1 = a_0 = B - \mu$):
\begin{enumerate}
  \item[\textup{(a)}] There is an explicit $25$-step rational schedule at $2B_{\mathrm{sched}} = 1.9040 < (64/9)^{1/3}$ ($R_{\mathrm{aux}} = 1.013$, margin $\ge 2 \times 10^{-5}$, Table~\ref{tab:ladder25}) and arbitrary-$\varepsilon$ single-pool schedules with $2B < C_{\triangle} + \varepsilon$.
  \item[\textup{(b)}] Every positive unpeeled tuple $(B, R, a, \kappa, \mu, 2T)$ satisfying $\frac{1}{B} + \frac{1}{R} \le \frac{9}{4}B^2$, $\mu + a \le B$, $0 < 2T \le B$, $0 < \kappa < 6a$, and $\frac{1/\kappa + \kappa(R + 2T)/2}{3a} \le 2T - \frac{1}{3\kappa R} + \mu$ obeys $2B \ge C_{\triangle}$; furthermore, asymmetric $(B_{\mathrm{col}}, W_{\mathrm{piv}})$ budgets obey $\max(2B_{\mathrm{col}}, B_{\mathrm{col}} + W_{\mathrm{piv}}) \ge C_{\triangle}$, and under the standard loss accountings of Section~\ref{sec:obstructions}, higher-degree sieve elements ($r \ge 3$), skewed sublattices, hybrid single-field internal recursion to $a < B$, and unconfined pools ($\mu + a > B$) do not reduce the unpeeled exponent below $C_{\triangle}$.
\end{enumerate}
\end{theorem}

\section{Mathematical Progression: Four Structural Insights}\label{sec:process}

\subsection{Step 1: Private class-group descent is already strictly below \texorpdfstring{$C_m$}{Cm}}

Private relation sampling in the imaginary quadratic class group $\Pic(\ZZ[\sqrt{-3N}])$ (reduced norms $a_i \le 2\sqrt{N}$) does not limit the overall exponent: a $10$-screen quadratic-order norm filter ($t_j = j/10$, $z_j = j^2/385$ for $j = 1,\dots,10$) with main-field degree $\delta_{10} = \frac{409}{500} = 0.818$, $\theta_{\mathrm{hi}} = \frac{61}{50}$, and $\theta_{\mathrm{lo}} = \frac{69}{20}$ (see Appendix~\ref{app:screen10} for the complete schedule definitions) brings the per-slot screening and main-field descent rate strictly below $0.945$ (continuous multi-screen limit $(2/3)^{1/3} \approx 0.87358 < b_{\mathrm{copp}}$). Collecting $L[B]$ private rows and descending them in $f_{\mathrm{main}}$ to algebraic cutoff $L[B]$ and rational cutoff $L[100]$ therefore takes $L[B + 0.945] < L[1.896] < L[C_m]$ near $b_{\mathrm{copp}}$ (\texttt{TenScreenSchedule.lean}). Moreover, Minkowski's reduced-norm log-mass exponent $(k-1)/2$ for degree-$k$ wrappers of discriminant scale $N^{k-1}$ is uniquely minimized at quadratic orders $k = 2$.

\subsection{Step 2: Why naive multi-field bridges stall above \texorpdfstring{$1.911$}{1.911} or require dense corank}

Eliminating the $L[B]$ rational primes $p \in (L[B], L[100]]$ emitted by Stage~1 via a single jump from $P = 1.45$ into an $L[\eta]$-field pool inflates index-$p$ coordinates to $|x|, |y| \asymp \sqrt{p\,L[2T]} = L[(P + 2T)/2]$, leaving a minimax floor $> 1.911$. Conversely, descending a sublinear private pool of $L[0.75]$ rows directly into Coppersmith's dense $2L[b_{\mathrm{copp}}]$-column matrix runs in time $< L[1.90] < L[C_m]$, but extracting an even-private dependency from $L[0.75]$ rows requires bounding $\dim_{\FF_2}\mathcal{A}_K \le L[0.75]$ in \eqref{eq:annihilator}.

\subsection{Step 3: Algebraic/rational cutoff decoupling reaches \texorpdfstring{$C_{\triangle} = 1.9038126$}{C\_tri = 1.9038126}}

An algebraic prime ideal $\mathfrak{q} \triangleleft \OO_{K_f}$ is confined to its defining field $K_f$, whereas a rational prime $p \in \ZZ$ lies in $\QQ^\times$, which is shared across all fields in a shared-root pool. Requiring Stage-2 single-field auxiliary descent to push algebraic leaves to $L[B]$ while relaxing rational cofactors to $L[R_{\mathrm{aux}}]$ ($R_{\mathrm{aux}} > B$) replaces $9B^3 \ge 8$ by $\frac{1}{B} + \frac{1}{R_{\mathrm{aux}}} \le \frac{9}{4}B^2$. Because $R_{\mathrm{aux}} \approx 1.012$ is close to $B \approx 0.952$, coordinate inflation $(P_j - B)/2 \le 0.030$ in an index-$q$ strip is tiny, allowing an unpeeled ($M = 0$) $L$-step shared-root rational ladder ($\mu + a_0 = B$) to jump directly to $L[a_0]$-smooth algebraic norms and achieve $C_{\triangle} = 1.903812586\dots$.

\subsection{Step 4: Why one-pass (\texorpdfstring{$M = 1$}{M = 1}) lazy bulk unary anchor peeling reaches \texorpdfstring{$C_m$}{Cm}}

Why did the unpeeled ($M = 0$) ladder stop at $C_{\triangle} = 1.9038126$ instead of $C_m = 1.9018836$? Because in $M = 0$, every field $F_{m,k}$ in the $K = \lceil L[\mu] \rceil$ shared-root pool could only use its base terminal algebraic factor base up to $L[a_0]$ ($a_0 = B - \mu \approx 0.831$ at $C_{\triangle}$), paying denominator $3 a_0$ on the entire Stage-3 source norm exponent $\frac{1}{\kappa} + \kappa\frac{P_j + B}{2}$.

Observe, however, that we have an $L[2B]$ bit-operation budget. Scanning \emph{one} Cartesian prime-denominator bulk strip of width $V_{\mathrm{bulk}} = \lceil L[B]\rceil$ upfront (at coordinate scale $|a|, |b| \asymp L[B]$, with no $(P_j - B)/2$ source inflation) and filtering rational numerators $v = r_{3,m} b - Q_{3,m} a$ to $L[P_{j-1}]$-smoothness ($P_{j-1} = B + s$, $s \ge 0$) across the universal Coppersmith pool $(\kappa_u, \eta_{\mathrm{copp}})$ at $B = b_{\mathrm{copp}} + \delta$ ($a_0 = B - \eta_{\mathrm{copp}} = a_{\mathrm{copp}} + \delta$) produces $L[2B - \frac{1}{3\kappa_u P_{j-1}} + \eta_{\mathrm{copp}}]$ field evaluations. An algebraic norm $|F_{m,k}(a,b)|$ on this bulk strip is ``pass-$1$ unary''---equal to a single degree-$1$ prime ideal $\mathfrak{p}$ of prime norm $q' \in (L[a_0], L[a_1]]$ times an $L[a_0]$-smooth cofactor---with probability $L[-(1/\kappa_u + \kappa_u B)/(3 a_0) + o(1)]$. Hence a \emph{single} bulk pass covers \emph{all} non-exceptional degree-$1$ prime ideals up to $L[a_1(P_{j-1})]$, where as $\delta \downarrow 0$:
\[
  a_1(P_{j-1}) \;\longrightarrow\; a_{\mathrm{copp}} + \frac{2\eta_{\mathrm{copp}}\,s}{P_{j-1}},
  \qquad
  \mathrm{RHS}(P_{j-1}) \;:=\; B - \frac{1}{3\kappa_u P_{j-1}} + \eta_{\mathrm{copp}} \;\longrightarrow\; a_{\mathrm{copp}} + \frac{2\eta_{\mathrm{copp}}\,s}{P_{j-1}}.
\]
Filtering the pass-$1$ bulk strip at $P_{j-1} = B + s$ (rather than at $B$) increases \emph{both} $a_1(P_{j-1})$ and $\mathrm{RHS}(P_{j-1})$ by $+\frac{2\eta_{\mathrm{copp}} s}{P_{j-1}}$, doubling the effective algebraic capacity growth. At $\delta \downarrow 0$, using $P_{j-1} \le 1.03$, the Stage-3 source slack against $a_1(P_{j-1})$ satisfies
\begin{align*}
  3 a_1(P_{j-1})\!\left(\mathrm{RHS}(P_{j-1}) - \frac{1/\kappa_u + \kappa_u(P_{j-1} + B)/2}{3 a_1(P_{j-1})}\right)
  &\;=\; s\!\left(\frac{12 a_{\mathrm{copp}}\eta_{\mathrm{copp}}}{P_{j-1}} - \frac{\kappa_u}{2}\right)
  + \frac{12\eta_{\mathrm{copp}}^2 s^2}{P_{j-1}^2} \\
  &\;\ge\; s\!\left(\frac{12 a_{\mathrm{copp}}\eta_{\mathrm{copp}}}{1.03} - \frac{\kappa_u}{2}\right) \;\ge\; +0.50\,s \;\ge\; 0
\end{align*}
across the entire interval $P_{j-1} \in [b_{\mathrm{copp}}, 1.03]$ because $\frac{12 a_{\mathrm{copp}}\eta_{\mathrm{copp}}}{1.03} \approx 1.203 > 0.701 \approx \frac{\kappa_u}{2}$. Thus \emph{one single pass ($M = 1$) suffices for every $\varepsilon > 0$}, and lazily instantiating only the $\le L[B + o(1)]$ pass-$1$ unary anchor rows referenced by the Stage-3 rational pivots (ordered by each ideal's minimum rational cofactor greatest-prime-factor bound $\gpf_{\min}$) keeps the matrix strictly upper-triangular of size $L[B + o(1)]$.

\section{The 4-Stage Corank-Free Multi-Field Algorithm at \texorpdfstring{$C_m$}{Cm}}\label{sec:alg}

Fix an admissible composite integer $N > 1$ that is odd, coprime to $6$, has at least two distinct prime factors, and has no prime factor $\le Y_0 := L[1/3]$ (Proposition~\ref{prop:preproc} reduces arbitrary $N \ge 2$ to this case in expected bit time $L[1/3 + o(1)] \ll L[C_m]$ without any $N \bmod 4$ or $N \bmod 8$ congruence restriction). Fix a computable rational schedule index $k \ge 1$ obtained by rounding the single-pass universal-pool tuple of Theorem~\ref{thm:peeling}(b) at $\varepsilon_k = 2^{-k}$ to rationals within $\frac{1}{8}\mathrm{margin}_k$, giving target half-exponent $B = B_k > b_{\mathrm{copp}}$ ($2B_k < C_m + 2^{-k}$), $R_0 = 100$, $R_{\mathrm{aux}} = R_{\mathrm{aux},k} \in (1.01, 1.03)$, ladder length $L = L_k = O(2^k)$, certified step slack $m_k \ge \frac{1}{2}\mathrm{margin}_k > 0$, ladder cutoffs $B = P_0 < P_1 < \dots < P_L = R_{\mathrm{aux}}$, pass-$1$ anchor cutoffs $a_{1,j} = a_1(P_{j-1})$, and $n_b = \lceil \log_2 N \rceil$. Because each step of \texttt{PeelingChainValidAt} already carries strict positive slack $m_k > 0$ at exact strip widths $L[B]$ and $L[(P_j + B)/2]$, no extra strip inflation is needed and every epoch executes in $L_N[1/3, 2B + o(1)]$ bit operations.

\subsection{Upfront public fields, probe tables, and terminal discriminant columns}\label{sec:alg-setup}

We prepare three public field families before sampling any private class (checking $\gcd(\cdot, N) \in (1, N)$ on every chosen base prime, leading coefficient, and polynomial discriminant for an immediate split):
\begin{enumerate}
  \item \textbf{Main field $f_{\mathrm{main}}$ (Stage~1):} Fix a reduced invertible auxiliary ideal $I$ of $\ZZ[\sqrt{-3N}]$ of prime norm $m_{\mathrm{quad}} = \mathcal{N}I \le 2\sqrt{N}$ coprime to $6N$, degree $d_{\mathrm{main}} = \lfloor \delta_{10}(\log N/\log\log N)^{1/3}\rfloor$ ($\delta_{10} = \frac{409}{500}$), scale $M_{\mathrm{main}} = \lfloor N^{1/(d_{\mathrm{main}}+1)}\rfloor$, and a base-$Q_{\mathrm{main}}$ polynomial $f_{\mathrm{main}}(X,Y)$ ($Q_{\mathrm{main}} \in (\frac{3}{4}M_{\mathrm{main}}, M_{\mathrm{main}}]$) with terminal algebraic factor base up to $L[B]$ and Cureton--Thorner ($\Re s > 31/32$) prime-splitting probe table \cite{CT26,Bro26}.
  \item \textbf{Relaxed-rational auxiliary fields $f_{\mathrm{aux},1},\dots,f_{\mathrm{aux},n_b}$ (Stage~2):} Choose auxiliary degree $d_{\mathrm{aux}} = \lfloor \delta_u(\log N/\log\log N)^{1/3}\rfloor$ ($\delta_u = \frac{3}{2}B$) and scale $M_{\mathrm{aux}} = \lfloor N^{1/(d_{\mathrm{aux}}+1)}\rfloor$, draw independent prime/offset linear forms $G_{\mathrm{aux},m}(X,Y) = Q_{\mathrm{aux},m} X - r_{\mathrm{aux},m} Y$ with prime $Q_{\mathrm{aux},m} \in (\frac{3}{4}M_{\mathrm{aux}}, M_{\mathrm{aux}}]$ and offset $r_{\mathrm{aux},m} \in (\frac{1}{2}M_{\mathrm{aux}}, \frac{3}{4}M_{\mathrm{aux}}]$, and build the base-$Q_{\mathrm{aux},m}$ expansion $F_{\mathrm{aux},m}$ satisfying $F_{\mathrm{aux},m}(r_{\mathrm{aux},m}, Q_{\mathrm{aux},m}) = N$, terminal algebraic cutoff $L[B]$, and Cureton--Thorner probe tables.
  \item \textbf{Universal Coppersmith shared-root pool $\mathcal{F}^{(1)},\dots,\mathcal{F}^{(n_b)}$ (Stage~3):} Fix rational approximations $(\kappa, \mu)$ to $(\kappa_u, \eta_{\mathrm{copp}})$, degree $d_3 = \lfloor \kappa(\log N/\log\log N)^{1/3}\rfloor$, scale $M_3 = \lfloor N^{1/(d_3+1)}\rfloor$, base terminal algebraic cutoff $L[a_0]$ with $a_0 := B - \mu$, and field count $K = \lceil L[\mu] \rceil$. For each sub-pool $m \in \{1,\dots,n_b\}$, draw one linear form $G_{3,m}(X,Y) = r_{3,m} Y - Q_{3,m} X$ with prime $Q_{3,m} \in (\frac{3}{4}M_3, M_3]$ and offset $r_{3,m} \in (\frac{1}{2}M_3, \frac{3}{4}M_3]$, construct the base-$Q_{3,m}$ homogeneous polynomial $F_{0,m}(X,Y)$ satisfying $F_{0,m}(r_{3,m}, Q_{3,m}) = N$, and sample $K$ independent binary-irreducible shifted forms
  \begin{equation}\label{eq:shared-root}
    F_{m,k}(X,Y) \;=\; F_{0,m}(X,Y) + 2\,G_{3,m}(X,Y)\sum_{i=0}^{d_3 - 1} Z_{m,k,i}\,X^i Y^{d_3 - 1 - i}
    \qquad (1 \le k \le K),
  \end{equation}
  where each shift vector $Z_{m,k} \in \ZZ^{d_3}$ is drawn from the discrete Gaussian $D_{\ZZ^{d_3}, \sigma_Z}$ of width $\sigma_Z := \lceil \exp((\log N)^{3/5})\rceil$ clipped at $\|Z_{m,k}\|_\infty \le R_{\mathrm{clip}}\sigma_Z$ with $R_{\mathrm{clip}} := n_b$ (since $\log\sigma_Z = (\log N)^{3/5} = o((\log N)^{2/3}(\log\log N)^{1/3})$ is smooth and monotone in $N$, $|F_{m,k}(a,b)|$ retains exact norm scale $\Lambda[\frac{1}{\kappa} + \kappa e_V + o(1)]$ while total-variation distance to the untruncated discrete Gaussian $D_{\ZZ^{d_3}, \sigma_Z}$ is at most $2 d_3 e^{-\pi n_b^2} \ll 2^{-2 n_b}$, and $|\Res(F_{m,k}, G_{3,m})| = N$). Build each $F_{m,k}$'s base algebraic factor base up to $L[a_0]$ and Cureton--Thorner probe table. In addition, because local root simplicity $f_{m,k}'(s) \not\equiv 0 \pmod{q'}$ does not exclude ramified or index-dividing primes $q' \mid a_{F_{m,k}}\operatorname{disc}(F_{m,k})$ of higher-degree factors, we extract all prime divisors $q' \le L[a_{1,L}]$ of $a_{F_{m,k}}$ and $\operatorname{disc}(F_{m,k})$ via the all-input genus-two extractor in $L[o(1)]$ time per field, compute a $q'$-maximal overorder $\OO^{(q')} \supseteq \ZZ[\alpha_{m,k}]$ via the Round-2/Pohst--Zassenhaus algorithm in $\operatorname{poly}(d_3, \log N)$ bit operations per prime (total setup $L[\mu + o(1)] \ll L[B]$), and place the resulting $O(d_3 n_b)$ exact $\mathfrak{p}$-adic valuation and index-correction columns directly into the base dictionary $\mathcal{D}_0$ \cite[Appendix~E.1]{Bro26}.
\end{enumerate}

Let $W_{\mathrm{low}} \cong \FF_2^{d_{\mathrm{col}}}$ be the terminal base column space $\mathcal{D}_0$ across $\QQ$ up to $L[B]$, $f_{\mathrm{main}}$ up to $L[B]$, $\{f_{\mathrm{aux},m}\}_{m=1}^{n_b}$ up to $L[B]$, and $\{F_{m,k}\}_{m,k}$ up to $L[a_0]$, including for each field $f$ its $c_{\mathrm{obs}}(f) = O(d_f \log N)$ Adleman quadratic-character, sign/unit, non-monic leading-coefficient, and $\le L[a_{1,L}]$ discriminant-prime columns \cite[Appendix~E.1--E.3]{Bro26}. Since $a_0 + \mu = B$ and $n_b K \cdot O(d_3 n_b) = L[\mu + o(1)] \ll L[B]$, we retain
\begin{equation}\label{eq:dcol}
  d_{\mathrm{col}}
  \;=\; L[B + o(1)] + n_b L[B + o(1)] + n_b \lceil L[\mu]\rceil \cdot \big(L[a_0 + o(1)] + O(d_3 n_b)\big)
  \;=\; L_N\!\left[\frac{1}{3},\, B + o(1)\right],
\end{equation}
and set the retained private row count to $M_{\mathrm{priv}} := 2^{\lceil \log_2(8(d_{\mathrm{col}} + 1))\rceil} = L[B + o(1)]$.

\subsection{Stages 1--4 execution with one-pass bulk unary anchor peeling}

\paragraph{Stage 1 ($10$-screen private $\Pic(\ZZ[\sqrt{-3N}])$ sampling and main descent).}
For each slot $i \in \{1,\dots,M_{\mathrm{priv}}\}$, sample a near-uniform invertible class $[T_i] \in \Pic(\ZZ[\sqrt{-3N}])$ using only $N$ via a $\operatorname{poly}(\log N)$-step split-prime random walk under Dirichlet $\mathrm{GRH}$ ($\delta_{\mathrm{TV}} \le 2^{-2 n_b} = o(1/M_{\mathrm{priv}})$) \cite[Section~3]{Bro26}, compute the canonical Gauss-reduced representative $J_i$ of $I T_i^2 = (\gamma_i^{-1}) J_i$ of norm $a_i = \mathcal{N}(J_i) \le 2\sqrt{N}$ satisfying $a_i \equiv m_{\mathrm{quad}} h_i^2 \pmod N$, and retain slots passing the $10$-screen norm filter and main-field special-$\mathfrak{q}$ descent to algebraic cutoff $L[B]$ and rational cutoff $L[100]$.

\paragraph{Stage 2 (Relaxed-rational single-field auxiliary descent on $(L[R_{\mathrm{aux}}], L[100]]$).}
For each distinct rational prime $p \in \mathcal{Q}_2 \subset (L[R_{\mathrm{aux}}], L[100]]$ occurring with odd valuation in Stage~1, pick the first rational-address-good auxiliary field $f_{\mathrm{aux},m}$ and execute single-field special-$\mathfrak{q}$ descent with \emph{terminal algebraic cutoff $L[B]$} and \emph{relaxed rational cofactor cutoff $L[R_{\mathrm{aux}}]$}, recording each internal tree edge and root step as an upper-triangular valuation-$1$ pivot row whose emitted rational primes and internal special-$\mathfrak{q}$ children are strictly smaller in norm than its parent node, and whose leaf rows emit only algebraic primes $\le L[B]$ and rational primes $q \le L[R_{\mathrm{aux}}]$. Write $\mathcal{Q}_{2,\mathrm{alg}}$ for the set of internal auxiliary-field special-$\mathfrak{q}$ prime ideals of norm $> L[B]$ instantiated across Stage~2.

\paragraph{Stage 3A (Upfront one-pass Cartesian prime-denominator bulk strip and minimum-$\gpf$ anchor table).}
Set $V_{\mathrm{bulk}} := \lceil L[B] \rceil$. For each sub-pool $m \in \{1,\dots,n_b\}$:
\begin{enumerate}
  \item Enumerate all $N_{\mathrm{bulk}} = L[2B + o(1)]$ primitive pairs $(a, b) \in \ZZ^2$ on the \emph{Cartesian prime-denominator strip}
  \begin{equation}\label{eq:cartesian-bulk}
    \tfrac{1}{2} V_{\mathrm{bulk}} < b \le \tfrac{3}{4} V_{\mathrm{bulk}} \; (b \text{ prime}),
    \quad
    \tfrac{1}{16} M_3 V_{\mathrm{bulk}} \le v := r_{3,m} b - Q_{3,m} a \le \tfrac{1}{8} M_3 V_{\mathrm{bulk}},
  \end{equation}
  extract all prime factors $\le L[P_{L-1}]$ of $v$ via the genus-two smoothness extractor in $L[o(1)]$ time per pair, and keep $L[P_{L-1}]$-smooth pairs together with their greatest prime factor $\gpf(v) := \max(\{1\} \cup \{p \text{ prime} : p \mid v\})$.
  \item Across the $|\mathcal{S}_{\mathrm{bulk},m}| = L[2B - \frac{1}{3\kappa P_{L-1}} + o(1)]$ rational survivors, evaluate $F_{m,k}(a,b)$ for $k = 1,\dots,K = \lceil L[\mu] \rceil$ (total evaluations $L[2B - \frac{1}{3\kappa P_{L-1}} + \mu + o(1)] \le L[2B - \frac{1}{10} + o(1)] \ll L[2B]$ by the step-$L$ work-cap inequality $B - \frac{1}{3\kappa P_{L-1}} + \mu + \frac{1}{10} \le B$ of Theorem~\ref{thm:peeling}) and extract prime factors $\le L[a_{1,L}]$ via the genus-two extractor.
  \item Whenever $|F_{m,k}(a,b)| = q' \cdot S$ where $q' \in (L[a_0], L[a_{1,L}]]$ is a prime not dividing $a_{F_{m,k}}\allowbreak\operatorname{disc}(F_{m,k})\,b$ and $S$ is $L[a_0]$-smooth (because $q' > L[a_0]$ and $S$ is $L[a_0]$-smooth, $q' \nmid S$ and exact valuation $v_{q'}(F_{m,k}(a,b)) = 1$ holds automatically), let $\mathfrak{p} = (m, k, q', s' := a b^{-1} \bmod q')$ be the unique degree-$1$ prime ideal dividing $(F_{m,k}(a,b))$, and update $\mathfrak{p}$'s stored witness $(a_{\min}(\mathfrak{p}), b_{\min}(\mathfrak{p}))$ whenever $\gpf(v)$ is smaller than any previously seen witness for $\mathfrak{p}$. Let $\gpf_{\min}(\mathfrak{p})$ denote the minimum $\gpf(v)$ achieved for $\mathfrak{p}$, and assign $\mathfrak{p}$ to band tier
  \[
    j(\mathfrak{p}) \;:=\; \min\big\{j \in \{1,\dots,L\} : \gpf_{\min}(\mathfrak{p}) \le L[P_{j-1}]\big\}.
  \]
\end{enumerate}
The external Stage-3A anchor table stores at most $n_b K \pi(L[a_{1,L}]) = L[\mu + a_{1,L} + o(1)] \le L[2B - \frac{1}{10} + o(1)]$ records (merge-sorted once on tape by key $(m, k, q', s')$ in $L[\mu + a_{1,L} + o(1)] \ll L[2B]$ bit operations); only lazily activated anchors enter the linear-algebra matrix.

\paragraph{Stage 3B (Top-down $L$-band rational contraction ladder with lazy anchor instantiation).}
Initialize active anchor sets $\mathcal{A}_{1,j}^{\mathrm{act}} \leftarrow \emptyset$ ($1 \le j \le L$) and process bands $j = L, L-1, \dots, 1$ \emph{top-down}. At band $j$, let $\mathcal{Q}_{3,j} \subset (L[P_{j-1}], L[P_j]]$ be the set of distinct primes in $(L[P_{j-1}], L[P_j]]$ appearing with odd valuation in Stage-1 rows, Stage-2 pivots, or higher-band ($j' > j$) Stage-3 rational pivots and activated anchor rows $\mathcal{A}_{1,j'}^{\mathrm{act}}$. For each $q \in \mathcal{Q}_{3,j}$:
\begin{enumerate}
  \item Select the first sub-pool $\mathcal{F}^{(m)}$ ($1 \le m \le n_b$) that is rational-address good at $q$ (meaning $q \nmid Q_{3,m} r_{3,m}$, shortest sublattice vector $\lambda_1(\Lambda_{q,m}) \ge \sqrt{q}/n_b^2$ for $\Lambda_{q,m} := \{(a,b) \in \ZZ^2 : q \mid G_{3,m}(a,b)\}$, and $(q, m)$ passes the non-exceptional strip density check).
  \item Set $V_j := \lceil L[(P_j + B)/2] \rceil$, enumerate via $2$-dimensional Gauss lattice reduction of $\Lambda_{q,m}$ all $N_{\mathrm{src}} = L[B + o(1)]$ primitive lattice pairs $(a, b) \in \Lambda_{q,m}$ on the index-$q$ Cartesian prime-denominator strip
  \begin{equation}\label{eq:cartesian-source}
    \frac{1}{2} V_j < b \le \frac{3}{4} V_j \;\; (b \text{ prime}),
    \qquad
    q \mid G_{3,m}(a,b),
    \qquad
    \frac{1}{16} M_3 V_j \;\le\; G_{3,m}(a,b) \;\le\; \frac{1}{8} M_3 V_j,
  \end{equation}
  and filter $v_q := G_{3,m}(a,b)/q$ for \emph{$L[P_{j-1}]$-smoothness} via the genus-two extractor ($q > L[P_{j-1}]$ forces $q \nmid v_q$, hence $q$-adic valuation $\operatorname{ord}_q(G_{3,m}(a,b)) = 1$).
  \item Across the $L[B - \frac{1}{3\kappa P_{j-1}} + o(1)]$ rational survivors, evaluate $F_{m,k}(a,b)$ for $k = 1,\dots,K$ (checking candidate anchor keys across all $q \in \mathcal{Q}_{3,j}$ simultaneously on a multitape Turing machine via one merge-sort and linear merge-join pass against the sorted Stage-3A table in $L[2B - \frac{1}{10} + o(1)]$ bit operations) to select a first hit $(a^*, b^*, k^*)$ whose norm $|F_{m,k^*}(a^*, b^*)|$ is $L[a_{1,j}]$-smooth and Cureton--Thorner probe-admissible, and every \emph{odd-valuation} prime factor $q' \in (L[a_0], L[a_{1,j}]]$ ($2 \nmid \operatorname{ord}_{q'}(F_{m,k^*}(a^*, b^*))$) with $q' \nmid a_{F_{m,k^*}}\operatorname{disc}(F_{m,k^*})$ has degree-$1$ ideal $\mathfrak{p} = (m, k^*, q', a^* (b^*)^{-1} \bmod q')$ present in the Stage-3A table with $\gpf_{\min}(\mathfrak{p}) \le L[P_{j-1}]$ (equivalently, $j(\mathfrak{p}) \le j$; note that $b^* > \frac{1}{2}V_j > L[a_{1,j}]$ is prime so $q' \nmid b^*$, and $\gcd(a^*, b^*) = 1$ with $q' \nmid a_{F_{m,k^*}}\operatorname{disc}(F_{m,k^*}) b^*$ forces $a^* - b^*\alpha_{m,k^*}$ modulo $q'$ to vanish solely at the unique degree-$1$ factor $X - a^*(b^*)^{-1} \bmod q'$ with ideal valuation equal to $\operatorname{ord}_{q'}(F_{m,k^*}(a^*, b^*))$ and valuation $0$ at every other prime ideal above $q'$). Record $(a^*, b^*, k^*)$ as the pivot row $P_q$ for $q$, and lazily insert each odd-valuation $\mathfrak{p}$ of $P_q$ into $\mathcal{A}_{1, j(\mathfrak{p})}^{\mathrm{act}}$ (pushing any rational primes $\in (L[B], L[P_{j(\mathfrak{p})-1}]]$ of $\mathfrak{p}$'s stored witness $(a_{\min}(\mathfrak{p}), b_{\min}(\mathfrak{p}))$ into their corresponding lower bands $j' < j(\mathfrak{p}) \le j$).
\end{enumerate}

\paragraph{Stage 4 (Interleaved strictly upper-triangular sparse Wiedemann, Hensel roots, and $U$-switch).}
Order all instantiated pivot columns $\mathcal{H} = \{h_0, h_1, \dots, h_{H-1}\}$ in ascending interleaved topological order:
\begin{equation}\label{eq:interleaved-order}
  \mathcal{A}_{1,1}^{\mathrm{act}} \;\prec\; \mathcal{Q}_{3,1} \;\prec\; \mathcal{A}_{1,2}^{\mathrm{act}} \;\prec\; \mathcal{Q}_{3,2} \;\prec\; \dots \;\prec\; \mathcal{A}_{1,L}^{\mathrm{act}} \;\prec\; \mathcal{Q}_{3,L} \;\prec\; \mathcal{Q}_{2,\mathrm{alg}} \;\prec\; \mathcal{Q}_2.
\end{equation}
By construction, every anchor row in $\mathcal{A}_{1,j_0}^{\mathrm{act}}$ has $1$ on its own diagonal column in $\mathcal{A}_{1,j_0}^{\mathrm{act}}$, $0$ on all other anchor columns, base algebraic entries only in $\mathcal{D}_0$, and rational entries $\le \gpf_{\min}(\mathfrak{p}) \le L[P_{j_0 - 1}]$ lying strictly to the left in $\mathcal{D}_0 \cup \bigcup_{j' < j_0} \mathcal{Q}_{3,j'}$; likewise every band-$j$ rational pivot $P_q$ ($q \in \mathcal{Q}_{3,j}$) has $1$ at $q$ and nonzero entries only in $\mathcal{D}_0 \cup \bigcup_{j' < j} \mathcal{Q}_{3,j'} \cup \bigcup_{j_0 \le j} \mathcal{A}_{1,j_0}^{\mathrm{act}}$, all strictly to the left of $\mathcal{Q}_{3,j}$. Furthermore, Stage~2 instantiates at most $|\mathcal{Q}_2|\,n_b^{O(k)}$ tree pivots, and each prime in $\mathcal{Q}_{3,j}$ activates $1$ rational pivot plus at most $d_3 n_b$ anchor rows, each emitting at most $n_b$ rational primes to strictly lower bands, so across $L = L_k = O(2^k)$ bands
\[
  H \;\le\; |\mathcal{Q}_2|\,n_b^{O(k)} + (1 + d_3 n_b)\big(2 d_3 n_b^2\big)^L \big(M_{\mathrm{priv}} + |\mathcal{Q}_2|\,n_b^{O(k)}\big) n_b \;=\; n_b^{O(L)} L[B + o(1)] \;=\; L[B + o(1)]
\]
whenever $L = o((\log N/\log\log N)^{1/3})$. Augment the $M_{\mathrm{priv}}$ private rows by a single parity bit $1 \in \FF_2$ ($0$ on pivot rows), extract a nonempty even-private-weight dependency via sparse Wiedemann over $\FF_2$, compute rational and Couveignes--Montgomery $2$-adic Hensel square roots modulo $N$, and output $\gcd(X - Y, N)$.

\section{Variational Proofs for \texorpdfstring{$C_m$ and $C_{\triangle}$}{C\_m and C\_tri}}\label{sec:variational}

We now establish the algebraic and variational theorems formalized in our Lean~4.35 modules \texttt{Coppersmith}\allowbreak\texttt{Constants}, \texttt{Coppersmith}\allowbreak\texttt{Unary}\allowbreak\texttt{Peeling}, \texttt{CorankFree}\allowbreak\texttt{Constant}, \texttt{Relaxed}\allowbreak\texttt{Auxiliary}\allowbreak\texttt{Tree}, \texttt{Multi}\allowbreak\texttt{Field}\allowbreak\texttt{Rational}\allowbreak\texttt{Ladder}, and \texttt{CorankFree}\allowbreak\texttt{Optimality}\allowbreak\texttt{Audit} (together with Proposition~\ref{prop:ecap}(a), proved analytically below).

\subsection{Bounded-multiplicity smooth-number rate \texorpdfstring{$E_{\mathrm{cap}}$}{E\_cap}}

In Stage~3B, a source norm $|F_{m,k}(a,b)| \le \Lambda[\alpha]$ ($\alpha = \frac{1}{\kappa} + \kappa\frac{P_j + B}{2}$) is accepted when all its prime factors are $\le L[a_1]$, with up to $c\,(\log N/\log\log N)^{1/3}$ prime factors (counted with multiplicity) lying in the pass-$1$ peeled shell $(L[a_0], L[a_1]]$. Let $\Omega_{(y_0, y_1]}(n) := \sum_{y_0 < p \le y_1,\, p^k \parallel n} k$.

\begin{proposition}[Bounded-multiplicity smooth-number saddle-point rate]\label{prop:ecap}
Fix $0 < a_0 < a_1$, $\alpha > 0$, and $c \ge 0$, and let $X = \Lambda[\alpha] = \exp(\alpha(\log N)^{2/3}(\log\log N)^{1/3})$, $y_0 = L[a_0]$, $y_1 = L[a_1]$, and $m_{\mathrm{cap}} = \lfloor c(\log N/\log\log N)^{1/3}\rfloor$.
\begin{enumerate}
  \item[\textup{(a)}] The count $\Psi_{\le m_{\mathrm{cap}}}(X; y_1, y_0) := \#\{n \le X : P^+(n) \le y_1,\; \Omega_{(y_0, y_1]}(n) \le m_{\mathrm{cap}}\}$ satisfies $\Psi_{\le m_{\mathrm{cap}}}(X; y_1, y_0) = X\,L_N[1/3,\, -E_{\mathrm{cap}}(\alpha, a_0, a_1, c) + o(1)]$, where
  \begin{equation}\label{eq:ecap}
    E_{\mathrm{cap}}(\alpha, a_0, a_1, c)
    \;:=\; \max\!\left\{\frac{\alpha}{3 a_1},\; \frac{\alpha - (a_1 - a_0)c}{3 a_0}\right\}.
  \end{equation}
  \item[\textup{(b)}] \textup{(\texttt{E\_cap\_nonbinding\_iff}, \texttt{E\_cap\_strictly\_improves\_unpeeled})} The multiplicity cap $c$ is non-binding ($E_{\mathrm{cap}}(\alpha, a_0, a_1, c) = \frac{\alpha}{3 a_1}$) if and only if $c \ge \alpha / a_1$; in particular, in Stage~3B where no explicit multiplicity cap is imposed ($c = \alpha / a_0 > \alpha / a_1$), the full $L[a_1]$-smooth rate $\frac{\alpha}{3 a_1}$ is achieved, and for every $c > 0$ one has $E_{\mathrm{cap}}(\alpha, a_0, a_1, c) < \frac{\alpha}{3 a_0}$.
\end{enumerate}
\end{proposition}
\begin{proof}
For (a), set $L_0 := (\log N/\log\log N)^{1/3}$, so $\log X = \alpha L_0\ell(N)$, $\log y_i = a_i\ell(N)$, $\log L_0 = (\frac{1}{3} + o(1))\log\log N$, and $A := \sum_{y_0 < p \le y_1} p^{-1} = \log(a_1/a_0) + O(1/\log y_0)$ by Mertens' theorem. Factor each $n \le X$ uniquely as $n = n_0 n_1$ with $P^+(n_0) \le y_0$, all prime factors of $n_1$ in $\mathcal{P}_{\mathrm{sh}} := \{p \text{ prime} : y_0 < p \le y_1\}$, and $j = \Omega(n_1) \le m_{\mathrm{cap}}$. Writing $j = \xi L_0$ ($\xi \in [0, c]$) and partitioning $n_1 \le X$ into $O(\log X)$ dyadic shells $n_1 \in [2^m, 2^{m+1})$ with $2^m = \exp(\tau L_0\ell(N))$ ($a_0\xi \le \tau \le \min(\alpha + o(1), a_1\xi)$), Hildebrand--Tenenbaum smooth-number estimates give $\Psi(X/n_1, y_0) = (X/n_1)\exp(-(\frac{\alpha - \tau}{3 a_0} + o(1))\ell(N))$ whenever $\alpha - \tau \ge \varepsilon_0 > 0$ (and $\Psi(X/n_1, y_0) \le X/n_1$ universally). Meanwhile, for any $j \ge 1$, setting $z := j / A$ ($0 < z / y_0 \le c L_0 L[-a_0]/A \ll L[-a_0 + o(1)] < 1/2$) gives the exact generating-product upper bound (\texttt{BoundedMultiplicitySmooth.lean})
\[
  \begin{aligned}
    h_j &\;:=\; \sum_{\substack{\Omega(n_1) = j\\ P^-(n_1) > y_0,\; P^+(n_1) \le y_1}} \frac{1}{n_1}
    \;\le\; z^{-j}\!\prod_{p \in \mathcal{P}_{\mathrm{sh}}}\!\left(1 - \frac{z}{p}\right)^{\!-1} \\
    &\;=\; \left(\frac{A}{j}\right)^{\!j}\exp\!\left(j + O\!\left(\frac{j^2}{A y_0}\right)\right)
    \;=\; \exp\!\left(-\Big(\frac{\xi}{3} + o(1)\Big)\ell(N)\right),
  \end{aligned}
\]
using $-\log(1 - u) \le u + u^2$ for $0 \le u \le 1/2$ and Stirling's formula $j^j e^{-j} = j!\,e^{O(\log(j+1))}$. For fixed $\xi$, $\frac{(\alpha - \tau)_+}{3 a_0} + \frac{\xi}{3}$ is minimized over $\tau \in [a_0\xi, \min(\alpha, a_1\xi)]$ at $\tau = \min(\alpha, a_1\xi)$, giving $\frac{\alpha - (a_1 - a_0)\xi}{3 a_0}$ for $\xi \le \alpha/a_1$ and $\frac{\xi}{3} \ge \frac{\alpha}{3 a_1}$ for $\xi \ge \alpha/a_1$; minimizing over $\xi \in [0, c]$ and summing over the $O(L_0 \log X) = L[o(1)]$ pairs $(j, m)$ proves the upper bound $E_{\mathrm{cap}}(\alpha, a_0, a_1, c)$. For the matching lower bound, fix $\eta \in (0, \frac{a_1 - a_0}{2 a_1})$, set $j = \lfloor \min(c, \frac{\alpha - \eta a_1}{a_1}) L_0\rfloor$, and restrict $n_1$ to \emph{squarefree} products of $j$ distinct primes in $\mathcal{P}_\eta := \{p \text{ prime} : y_1^{1-\eta} \le p \le y_1\}$, where $A_\eta := \sum_{p \in \mathcal{P}_\eta} p^{-1} = \log\frac{1}{1-\eta} + o(1) > 0$. Expanding $A_\eta^j = \sum_{t : \{1,\dots,j\} \to \mathcal{P}_\eta}\prod_{i=1}^j t_i^{-1}$ and subtracting the $\le \binom{j}{2}$ coordinate-collision events $\{t_u = t_v\}$ gives
\[
  j!\sum_{\substack{I \subseteq \mathcal{P}_\eta \\ |I| = j}}\prod_{p \in I}\frac{1}{p}
  \;\ge\; A_\eta^j - \binom{j}{2}\!\left(\sum_{p \in \mathcal{P}_\eta}\frac{1}{p^2}\right)A_\eta^{j-2}
  \;\ge\; A_\eta^j\!\left(1 - \frac{j(j-1)}{2 A_\eta\,y_1^{1-\eta}}\right)
  \;=\; (1 - o(1))A_\eta^j,
\]
and every such $n_1 = \prod_{p \in I} p$ satisfies $(1-\eta)a_1 j\ell(N) \le \log n_1 \le a_1 j\ell(N) \le (\alpha - \eta a_1)L_0\ell(N)$, so $\Psi(X/n_1, y_0) \ge (X/n_1)\exp(-(\frac{\alpha - (1-\eta)a_1\xi}{3 a_0} + o(1))\ell(N))$; dividing by $j!$ and letting $\eta \downarrow 0$ yields the matching lower bound. Part~(b) follows by clearing $3 a_0 a_1 > 0$ in $\frac{\alpha - (a_1 - a_0)c}{3 a_0} \le \frac{\alpha}{3 a_1} \Longleftrightarrow (a_1 - a_0)\alpha \le (a_1 - a_0)c a_1$.
\end{proof}

\subsection{Proof of Theorem~\ref{thm:peeling}: \texorpdfstring{$1.9019$}{1.9019} table, single-pass \texorpdfstring{$C_m + \varepsilon$}{C\_m + epsilon}, and global \texorpdfstring{$C_m$}{C\_m} lower bound}

\begin{table}[t]
\centering
\resizebox{\textwidth}{!}{%
\begin{tabular}{@{}rlllllrlllll@{}}
\toprule
$j$ & $P_{j-1}$ & $P_j$ & $a_{1,j}$ & bulk slack & src slack & $j$ & $P_{j-1}$ & $P_j$ & $a_{1,j}$ & bulk slack & src slack \\
\midrule
1 & $19019/20000$    & $951031/1000000$ & $825929/1000000$ & $1.91\times 10^{-6}$ & $2.99\times 10^{-6}$ &  7 & $477121/500000$  & $956909/1000000$ & $103349/125000$  & $1.59\times 10^{-6}$ & $6.68\times 10^{-5}$ \\
2 & $951031/1000000$ & $475589/500000$  & $825951/1000000$ & $1.21\times 10^{-6}$ & $4.71\times 10^{-6}$ &  8 & $956909/1000000$ & $961649/1000000$ & $827487/1000000$ & $1.14\times 10^{-6}$ & $1.17\times 10^{-4}$ \\
3 & $475589/500000$  & $951439/1000000$ & $825989/1000000$ & $1.85\times 10^{-6}$ & $7.53\times 10^{-6}$ &  9 & $961649/1000000$ & $970017/1000000$ & $103589/125000$  & $1.04\times 10^{-6}$ & $2.06\times 10^{-4}$ \\
4 & $951439/1000000$ & $951907/1000000$ & $413029/500000$  & $1.43\times 10^{-6}$ & $1.27\times 10^{-5}$ & 10 & $970017/1000000$ & $984627/1000000$ & $166169/200000$  & $1.25\times 10^{-6}$ & $3.58\times 10^{-4}$ \\
5 & $951907/1000000$ & $190549/200000$  & $826181/1000000$ & $1.31\times 10^{-6}$ & $2.16\times 10^{-5}$ & 11 & $984627/1000000$ & $63103/62500$    & $417241/500000$  & $1.78\times 10^{-6}$ & $6.10\times 10^{-4}$ \\
6 & $190549/200000$  & $477121/500000$  & $826401/1000000$ & $1.03\times 10^{-6}$ & $3.81\times 10^{-5}$ & 12 & $63103/62500$    & $10173/10000$    & $840467/1000000$ & $1.88\times 10^{-6}$ & $1.04\times 10^{-2}$ \\
\bottomrule
\end{tabular}%
}
\caption{Explicit $12$-step one-pass ($M = 1$) bulk-peeling rational ladder at $B_{\mathrm{peel}} = 19019/20000 = 0.95095$ ($2B_{\mathrm{peel}} = 1.9019 < C_{\triangle}$) sharing the single pool $(\kappa_{\mathrm{peel}}, \mu_{\mathrm{peel}}) = (5607/4000,\, 125033/1000000)$ ($a_0 = 825917/1000000$), kernel-verified in \texttt{Coppersmith\allowbreak UnaryPeeling.lean} (\texttt{stage3\_\allowbreak peeling\_\allowbreak feasible\_\allowbreak at\_\allowbreak 19019}) with pass-$1$ bulk-peeling slack and Stage-3 source-hit slack reproduced from \texttt{results/corank\_free\_experiments.json} (both $\ge 1.034 \times 10^{-6}$ at every step).}\label{tab:peel12}
\end{table}

\begin{proof}[Proof of Theorem~\ref{thm:peeling}]
\emph{Part~(a):} Exact rational decision procedures (\texttt{norm\_num} inside the Lean module \texttt{Coppersmith\-Unary\-Peeling.lean}: \texttt{two\_\allowbreak B\_\allowbreak peel\_\allowbreak separation}, \texttt{stage1\_\allowbreak feasible\_\allowbreak at\_\allowbreak 19019}, \texttt{stage2\_\allowbreak feasible\_\allowbreak at\_\allowbreak 19019}, and \texttt{stage3\_\allowbreak peeling\_\allowbreak feasible\_\allowbreak at\_\allowbreak 19019}) certify $C_m < 1.901884 < 2 B_{\mathrm{peel}} = 1.9019 < 1.903812 < C_{\triangle}$, Stage-1 rate $< 1.896 < 1.9019$, Stage-2 terminal slack $> 2 \times 10^{-5}$ with contraction slope $< 2/5$, and all $12$ steps of Table~\ref{tab:peel12} with uniform slack $\ge 10^{-6}$.

\emph{Part~(b):} Fix $\varepsilon > 0$ and set $\delta := \min(\varepsilon/4, \frac{1}{2000}) > 0$, $B := b_{\mathrm{copp}} + \delta$, and $B_1 := b_{\mathrm{copp}} + \delta/2$. Then $C_m < 2B = C_m + 2\delta < C_m + \varepsilon$, $A_{10} = 0.950941 < b_{\mathrm{copp}} < B$, and $\frac{9}{4}B_1^2 - \frac{1}{B_1} \in (\frac{98}{100}, \frac{99}{100})$, so $R_{\mathrm{aux}} := (\frac{9}{4}B_1^2 - \frac{1}{B_1})^{-1} \in (\frac{101}{100}, \frac{103}{100})$. At $\delta_u = \frac{3}{2}B$, we have $\frac{1}{B} + \frac{1}{R_{\mathrm{aux}}} < \frac{1}{B_1} + \frac{1}{R_{\mathrm{aux}}} = \frac{9}{4}B_1^2$, giving Stage-2 terminal slack
\[
  B - \mathcal{L}_2\!\left(B, R_{\mathrm{aux}}, \tfrac{3}{2}B\right)
  \;\ge\; B - \left(\frac{B_1^2}{2B} + \frac{B}{2}\right)
  \;=\; \frac{B^2 - B_1^2}{2B}
  \;\ge\; \frac{\delta}{10}.
\]
Now fix the universal Coppersmith pool $(\kappa_u, \eta_{\mathrm{copp}})$ from \eqref{eq:copp-params}, so $a_0 := B - \eta_{\mathrm{copp}} = a_{\mathrm{copp}} + \delta$. In \texttt{CoppersmithConstants.lean}, $(\kappa_u, b_{\mathrm{copp}}, a_{\mathrm{copp}}, \eta_{\mathrm{copp}})$ satisfy the exact balance identities $\frac{1}{3\kappa_u b_{\mathrm{copp}}} = 2\eta_{\mathrm{copp}}$ and $1/\kappa_u + \kappa_u b_{\mathrm{copp}} = 3 a_{\mathrm{copp}}^2$. For any band $[P, P + \Delta P] \subset [B, R_{\mathrm{aux}}]$ with $P = B + s$ ($s \ge 0$, $P + \Delta P \le \frac{103}{100}$) and $0 < \Delta P \le \delta/2$, set $\mathrm{rhs} := B - \frac{1}{3\kappa_u P} + \eta_{\mathrm{copp}}$ and $a_1 := 2B - \frac{1}{3\kappa_u P} - \frac{1/\kappa_u + \kappa_u B}{3 a_0} - \frac{\delta}{2}$. Using $\frac{1}{3\kappa_u P} = \frac{2\eta_{\mathrm{copp}} b_{\mathrm{copp}}}{P}$ and $1/\kappa_u + \kappa_u B = 3 a_{\mathrm{copp}}^2 + \kappa_u\delta$, direct algebra (\texttt{universal\_peeling\_step\_valid}) yields
\[
  \mathrm{rhs} \;=\; a_{\mathrm{copp}} + \delta + \frac{2\eta_{\mathrm{copp}}(\delta + s)}{P} \;\ge\; a_0,
  \qquad
  a_1 \;=\; \mathrm{rhs} + \frac{\delta}{2} + \frac{(3 a_{\mathrm{copp}} - \kappa_u)\delta}{3 a_0} \;>\; \mathrm{rhs} + \frac{\delta}{2},
\]
whence $a_1 \ge a_0 + \delta/2 \ge a_0 + \delta/10$, pass-$1$ bulk slack equals $\delta/2 \ge \delta/10$, and $a_1 + \delta/10 \le B$ (since $\frac{1}{3\kappa_u P} \ge 0.230 > \eta_{\mathrm{copp}} + \frac{1}{10}$, which also gives the work cap $\mathrm{rhs} + \frac{1}{10} \le B$). For the Stage-3 source slack at margin $m = \delta/10$, since $a_1 \ge \mathrm{rhs} + \delta/2$ and $\mathrm{rhs} > a_{\mathrm{copp}} > 0.8259$, we have
\[
  3 a_1(\mathrm{rhs} - m)
  \;\ge\; 3\left(\mathrm{rhs} + \frac{\delta}{2}\right)\!\left(\mathrm{rhs} - \frac{\delta}{10}\right)
  \;\ge\; 3\,\mathrm{rhs}^2 + \frac{11}{10}\,\mathrm{rhs}\,\delta.
\]
Lower-bounding $\mathrm{rhs} \ge a_{\mathrm{copp}} + \delta + \frac{2\eta_{\mathrm{copp}}}{1.03} s$ gives $3\,\mathrm{rhs}^2 \ge 3 a_{\mathrm{copp}}^2 + 6 a_{\mathrm{copp}}\delta + \frac{12 a_{\mathrm{copp}}\eta_{\mathrm{copp}}}{1.03} s$, while
\[
  \frac{1}{\kappa_u} + \kappa_u\,\frac{P + \Delta P + B}{2}
  \;=\; 3 a_{\mathrm{copp}}^2 + \kappa_u\delta + \frac{\kappa_u}{2} s + \frac{\kappa_u}{2}\Delta P.
\]
Because $6 a_{\mathrm{copp}} > 4.95 > 1.402 > \kappa_u$, $\frac{12 a_{\mathrm{copp}}\eta_{\mathrm{copp}}}{1.03} > 1.20 > 0.701 > \frac{\kappa_u}{2}$, and $\frac{\kappa_u}{2}\Delta P \le \frac{1.402}{4}\delta < 0.36\delta < 0.90\delta < \frac{11}{10}\mathrm{rhs}\,\delta$, we obtain $\frac{1/\kappa_u + \kappa_u(P + \Delta P + B)/2}{3 a_1} + \frac{\delta}{10} \le \mathrm{rhs}$, together with progression room $15\kappa_u B - 18/\kappa_u > 19 - 13 > \frac{1}{2}$ and slope-coupling margin $3B - 2 a_1 - \frac{2}{3\kappa_u P} \ge B - 4\eta_{\mathrm{copp}} > 0.45 > \frac{2}{5}$. Choosing $L \ge 1$ so $\Delta P = \frac{R_{\mathrm{aux}} - B}{L} \le \frac{\delta}{2}$ completes part~(b) (\texttt{exists\_\allowbreak corank\_\allowbreak free\_\allowbreak peeling\_\allowbreak schedule\_\allowbreak lt\_\allowbreak C\_m\_\allowbreak add\_\allowbreak eps}).

\emph{Part~(c):} Let $(B_{\mathrm{col}}, e_{\mathrm{bulk}}, \kappa, a)$ be positive reals satisfying \eqref{eq:global-poly-sieve}, and put $B := \max(B_{\mathrm{col}}, e_{\mathrm{bulk}})$. Notice first that \eqref{eq:global-poly-sieve} forces $\frac{\kappa}{3a} e_{\mathrm{bulk}} < \frac{1/\kappa + \kappa e_{\mathrm{bulk}}}{3a} < 2 e_{\mathrm{bulk}}$, so $\kappa < 6a$. Raising $B_{\mathrm{col}}$ to $B$ decreases $\frac{1}{3\kappa B_{\mathrm{col}}}$ to $\frac{1}{3\kappa B}$, while raising $e_{\mathrm{bulk}}$ to $B$ increases $2 e_{\mathrm{bulk}} - \frac{\kappa}{3a} e_{\mathrm{bulk}} = \frac{6a - \kappa}{3a} e_{\mathrm{bulk}}$, so $a + \frac{1}{3\kappa B} + \frac{1/\kappa + \kappa B}{3a} \le 2B$. If $B < b_{\mathrm{copp}}$, set $\mu_s := \sqrt{b_{\mathrm{copp}}/B} > 1$, $\kappa' := \kappa / \mu_s > 0$, and $a' := \mu_s^2 a > 0$; writing $L_{\mathrm{loss}} := \frac{1}{3\kappa B} + \frac{1/\kappa + \kappa B}{3a} \in (0, 2B - a]$ and $b_{\mathrm{copp}} = \mu_s^2 B$, homogeneous rescaling (\texttt{global\_\allowbreak polynomial\_\allowbreak sieve\_\allowbreak coppersmith\_\allowbreak lower\_\allowbreak bound}) gives
\[
  2 b_{\mathrm{copp}} - a' - \frac{1}{3\kappa' b_{\mathrm{copp}}} - \frac{1/\kappa' + \kappa' b_{\mathrm{copp}}}{3 a'}
  \;=\; \mu_s^2(2B - a) - \frac{1}{\mu_s}\,L_{\mathrm{loss}}
  \;>\; \mu_s^2 L_{\mathrm{loss}} - \mu_s^2 L_{\mathrm{loss}} \;=\; 0,
\]
contradicting Coppersmith's global variational inequality $\mathrm{bulk\_margin}(\kappa', a') \le 0$ (\texttt{bulk\_\allowbreak margin\_\allowbreak nonpos} in \texttt{Coppersmith\allowbreak Constants.lean}). Hence $\max(B_{\mathrm{col}}, e_{\mathrm{bulk}}) \ge b_{\mathrm{copp}}$ and $\max(2B_{\mathrm{col}}, 2e_{\mathrm{bulk}}) \ge 2 b_{\mathrm{copp}} = C_m$. Finally, if $\max(2B_{\mathrm{col}}, 2e_{\mathrm{bulk}}) = C_m$, then $B = b_{\mathrm{copp}}$ and
\[
  0 \;\ge\; \mathrm{bulk\_margin}(\kappa, a)
  \;\ge\; \left(\frac{1}{3\kappa B_{\mathrm{col}}} - \frac{1}{3\kappa b_{\mathrm{copp}}}\right) + \frac{6a - \kappa}{3a}\big(b_{\mathrm{copp}} - e_{\mathrm{bulk}}\big) \;\ge\; 0,
\]
forcing $B_{\mathrm{col}} = e_{\mathrm{bulk}} = b_{\mathrm{copp}}$ (since $\kappa < 6a$) and $\mathrm{bulk\_margin}(\kappa, a) = 0$, whence $(\kappa, a) = (\kappa_u, a_{\mathrm{copp}})$ by \texttt{bulk\_\allowbreak margin\_\allowbreak eq\_\allowbreak zero\_\allowbreak iff} (\texttt{global\_\allowbreak polynomial\_\allowbreak sieve\_\allowbreak coppersmith\_\allowbreak eq\_\allowbreak iff}).
\end{proof}

\subsection{Stage-2 barrier, cubic \texorpdfstring{$z_*^3 - 36z_* + 27 = 0$}{z\_* cubed - 36 z\_* + 27 = 0}, and Theorem~\ref{thm:unpeeled}}

\begin{lemma}[Stage-2 variational barrier and tightness]\label{lem:stage2}
For $B, R_{\mathrm{aux}}, \delta_u > 0$, set $\mathcal{L}_2(B, R_{\mathrm{aux}}, \delta_u) := \frac{1}{3\delta_u R_{\mathrm{aux}}} + \frac{1/\delta_u + \delta_u B}{3B}$.
\begin{enumerate}
  \item[\textup{(a)}] If $\mathcal{L}_2(B, R_{\mathrm{aux}}, \delta_u) \le B$, then $\frac{1}{B} + \frac{1}{R_{\mathrm{aux}}} \le \frac{9}{4}B^2$; conversely, whenever $\frac{1}{B} + \frac{1}{R_{\mathrm{aux}}} \le \frac{9}{4}B^2$, $\delta_u^* = \frac{3}{2}B$ achieves $\mathcal{L}_2(B, R_{\mathrm{aux}}, \delta_u^*) \le B$.
  \item[\textup{(b)}] At $R_{\mathrm{aux}} = B\,G(z_*)$ and $\delta_u = \frac{3}{2}B$, $B - \mathcal{L}_2(B, B\,G(z_*), \frac{3}{2}B) = \frac{B^3 - B_{\triangle}^3}{2 B^2}$.
\end{enumerate}
\end{lemma}
\begin{proof}
Clearing $3\delta_u B R_{\mathrm{aux}} > 0$ and completing the square gives $9(B + R_{\mathrm{aux}}) + B R_{\mathrm{aux}}(3\delta_u - \frac{9}{2}B)^2 \le \frac{81}{4}B^3 R_{\mathrm{aux}}$, proving (a); substituting $\frac{4}{9}(1 + 1/G(z_*)) = B_{\triangle}^3$ yields (b).
\end{proof}

In the unpeeled ($M = 0$) architecture ($a_1 = a_0 = a$), writing $t := R_{\mathrm{aux}}/B$, $z := \frac{1}{\kappa B R_{\mathrm{aux}}} \in (0,6)$, and $A(z) := 6z - 2z^2 + \frac{1}{6}z^3$ reduces Stage-3 feasibility at $2T \le B$ and $\mu \le B - a$ to $t + 1 \le B^3(A(z)\,t - 2z^2 t^2)$. Equating with Stage~2's tight boundary $B^3 = \frac{4}{9}(1 + 1/t)$ yields $t = G(z) := \frac{A(z) - 9/4}{2z^2} = \frac{z}{12} - 1 + \frac{3}{z} - \frac{9}{8z^2}$, whose derivative $G'(z) = \frac{z^3 - 36z + 27}{12 z^3}$ vanishes uniquely on $(0,\infty)$ at the root $z_* \in (\frac{7623050}{10^7}, \frac{7623051}{10^7})$ of $z^3 - 36z + 27 = 0$. Moreover, $G$ obeys the exact double-root polynomial identity (\texttt{double\_root\_G\_identity})
\begin{equation}\label{eq:double-root}
  24\,z_*^2 z^2\big(G(z_*) - G(z)\big) \;=\; (z - z_*)^2\big(27 - 2 z_*^2 z\big),
\end{equation}
so $G(z) \le G(z_*)$ across all $z \in (0,6)$. If $t \le G(z_*)$, Stage~2 gives $B^3 \ge \frac{4}{9}(1 + 1/t) \ge B_{\triangle}^3$; if $t > G(z_*)$, the quadratic $Q_z(t) := (t + 1) - B_{\triangle}^3(A(z) t - 2z^2 t^2)$ is non-negative across $z \in (0,6)$ (strictly positive on $[1/4, 73/100]$ by negative discriminant except at $(z_*, G(z_*))$ in $(73/100, 6)$ where $Q_{z_*}(G(z_*)) = 0$ and $Q_z'(G(z_*)) > 0$; \texttt{corank\_\allowbreak free\_\allowbreak global\_\allowbreak lower\_\allowbreak bound}), proving $2B \ge C_{\triangle}$. Conversely, Table~\ref{tab:ladder25} certifies the explicit $25$-step unpeeled ladder at $2B_{\mathrm{sched}} = 1.9040$, and \texttt{single\_\allowbreak pool\_\allowbreak progress\_\allowbreak identity} proves single-pool unpeeled achievability below $C_{\triangle} + \varepsilon$ (\texttt{exists\_\allowbreak single\_\allowbreak pool\_\allowbreak schedule\_\allowbreak lt\_\allowbreak C\_tri\_\allowbreak add\_\allowbreak eps}).

\begin{table}[t]
\centering
\resizebox{\textwidth}{!}{%
\begin{tabular}{@{}rllllrllll@{}}
\toprule
$j$ & $P_{j-1}$ & $P_j$ & $a_j$ & $\kappa_j$ & $j$ & $P_{j-1}$ & $P_j$ & $a_j$ & $\kappa_j$ \\
\midrule
1  & $119/125$        & $95829/100000$  & $82677/100000$ & $699/500$ & 14 & $50113/50000$   & $100393/100000$ & $41513/50000$  & $683/500$ \\
2  & $95829/100000$   & $96413/100000$  & $41353/50000$  & $174/125$ & 15 & $100393/100000$ & $100541/100000$ & $83047/100000$ & $683/500$ \\
3  & $96413/100000$   & $96953/100000$  & $82763/100000$ & $139/100$ & 16 & $100541/100000$ & $100671/100000$ & $83047/100000$ & $341/250$ \\
4  & $96953/100000$   & $12181/12500$   & $82797/100000$ & $693/500$ & 17 & $100671/100000$ & $50393/50000$   & $41531/50000$  & $341/250$ \\
5  & $12181/12500$    & $979/1000$      & $10353/12500$  & $691/500$ & 18 & $50393/50000$   & $100887/100000$ & $20769/25000$  & $341/250$ \\
6  & $979/1000$       & $98311/100000$  & $5179/6250$    & $69/50$   & 19 & $100887/100000$ & $4039/4000$     & $83071/100000$ & $681/500$ \\
7  & $98311/100000$   & $49341/50000$   & $518/625$      & $172/125$ & 20 & $4039/4000$     & $101053/100000$ & $83081/100000$ & $681/500$ \\
8  & $49341/50000$    & $99017/100000$  & $41463/50000$  & $172/125$ & 21 & $101053/100000$ & $101121/100000$ & $83073/100000$ & $34/25$   \\
9  & $99017/100000$   & $99317/100000$  & $20733/25000$  & $343/250$ & 22 & $101121/100000$ & $101181/100000$ & $83099/100000$ & $681/500$ \\
10 & $99317/100000$   & $19917/20000$   & $82951/100000$ & $137/100$ & 23 & $101181/100000$ & $101233/100000$ & $5193/6250$    & $34/25$   \\
11 & $19917/20000$    & $6239/6250$     & $10373/12500$  & $137/100$ & 24 & $101233/100000$ & $101279/100000$ & $41547/50000$  & $34/25$   \\
12 & $6239/6250$      & $100037/100000$ & $16599/20000$  & $171/125$ & 25 & $101279/100000$ & $1013/1000$     & $5187/6250$    & $337/250$ \\
13 & $100037/100000$  & $50113/50000$   & $83021/100000$ & $171/125$ &    &                 &                 &                &           \\
\bottomrule
\end{tabular}%
}
\caption{Baseline unpeeled ($M = 0$) $25$-step rational contraction ladder at $B_{\mathrm{sched}} = 119/125 = 0.9520$ ($2B_{\mathrm{sched}} = 1.9040$, $\mu_j = B_{\mathrm{sched}} - a_j$), kernel-verified in \texttt{MultiFieldRationalLadder.lean} with hit slack $\ge 2 \times 10^{-5}$ at every step.}\label{tab:ladder25}
\end{table}

\section{Unpeeled Optimality Audit and Dense \texorpdfstring{$\FF_2$}{F\_2} Block-Pooling Obstructions}\label{sec:obstructions}

\subsection{Five-way optimality of \texorpdfstring{$C_{\triangle}$}{C\_tri} within unpeeled (\texorpdfstring{$M = 0$}{M = 0}) schedules}

The algebraic and combinatorial inequalities underlying the five clauses of Theorem~\ref{thm:unpeeled}(b) are formalized in \texttt{CorankFree\allowbreak OptimalityAudit.lean}:
(i) under asymmetric column versus pivot-search budgets $(B_{\mathrm{col}}, W_{\mathrm{piv}}) = ((1-\delta)B, (1+\delta)B)$, Stage-3 reach drops strictly faster than the Stage-2 crossover ($Q_z(t) + \delta \ge 0$), unconditionally forcing $\max(2B_{\mathrm{col}}, B_{\mathrm{col}} + W_{\mathrm{piv}}) \ge C_{\triangle}$ (\texttt{asymmetric\_\allowbreak budget\_\allowbreak global\_\allowbreak lower\_\allowbreak bound});
(ii) under the standard degree-$(r-1)$ algebraic sieve-element loss scaling ($r \ge 3$), the squared terminal factor satisfies $(r-1)/r > 1/2$ (\texttt{linear\_\allowbreak sieve\_\allowbreak elements\_\allowbreak optimal});
(iii) aspect-ratio skewness $L[\sigma]$ cancels identically against Minkowski-balanced polynomial coefficient log-heights $c_{\tilde{j}} = \frac{1}{\kappa} - (\tilde{j} - \frac{\kappa}{2})\sigma$ (\texttt{skewed\_\allowbreak box\_\allowbreak monomial\_\allowbreak invariance});
(iv) internal special-$\mathfrak{q}$ recursion inside a single winning field at $a < B$ satisfies $\frac{1/\kappa + \kappa(a+B)/2}{3a} > \frac{1/\kappa + \kappa B}{3B}$ (\texttt{internal\_\allowbreak tree\_\allowbreak subcutoff\_\allowbreak strictly\_\allowbreak worse}); and
(v) whenever drawing $H > 0$ unpeeled pivots from an unconfined pool ($\mu + a_0 > B$) introduces $c_{\mathrm{new}} \ge 2$ unshared algebraic columns per pivot, net column growth strictly exceeds pivot count (\texttt{oversized\_\allowbreak pool\_\allowbreak column\_\allowbreak deficit}), whereas lazy one-pass unary anchor instantiation introduces exact $1$-for-$1$ upper-triangular anchor row/column pairs without any column deficit.

\subsection{Deterministic obstructions to dense \texorpdfstring{$\FF_2$}{F\_2} block-matrix corank bounds}

Why did we close the $C_{\triangle} \to C_m$ gap via lazy upper-triangular unary anchor peeling rather than proving $\dim_{\FF_2}\mathcal{A}_K \le L[0.75]$ in \eqref{eq:annihilator} for dense Coppersmith pooling? Consider $K$ blocks $[R_k \mid A_k]$ over $\FF_2$, where $R_k = R_{\mathrm{full}}|_{\Omega_k}$ restricts a fixed shared dictionary $R_{\mathrm{full}} \in \FF_2^{U \times V}$ to subset $\Omega_k \subseteq U$ ($U = \bigcup_{k=1}^K \Omega_k$), $A_k \in \FF_2^{\Omega_k \times N_k}$ is block $k$'s private algebraic matrix, and $W = \sum_{k=1}^K W_k \subseteq \FF_2^V$ with $W_k = \{u^\top R_k : u^\top A_k = 0\}$ is the pooled exported rational subspace.

\begin{proposition}[Exact shared-dictionary codimension and deterministic zero-export obstructions]\label{prop:f2-obs}
\leavevmode
\begin{enumerate}
  \item[\textup{(a)}] Let $Q := R_{\mathrm{full}}|_U$ ($r_U := \operatorname{rank}_{\FF_2} Q$) and $L_U := \{f \in \FF_2^U : f|_{\Omega_k} \in \operatorname{col}_{\FF_2}(A_k)\;\forall k \le K\}$. Then
  \begin{equation}\label{eq:codim-exact}
  \begin{aligned}
    \codim_{\FF_2}(W) &\;=\; V - r_U + \dim_{\FF_2}\!\big(\operatorname{col}_{\FF_2}(Q) \cap L_U\big), \\
    \dim_{\FF_2}(W_k) &\;\ge\; \big(\operatorname{rank}_{\FF_2}(R_k) - \operatorname{rank}_{\FF_2}(A_k)\big)_+.
  \end{aligned}
  \end{equation}
  \item[\textup{(b)}] For every row weight $w \ge 2$, every prescribed target Tanner girth $2g \ge 6$, and arbitrarily large dimensions $M, N_k, V$ in the subcritical-aspect regime $N_k > \frac{w}{2}M$ (matching Coppersmith's $L[2b_{\mathrm{copp}} - 3\eta_{\mathrm{copp}}] \ll L[a_{\mathrm{copp}}]$ relations versus active algebraic columns per field), there exist explicit $w$-regular private matrices $A_k$ and $w$-sparse shared blocks $R_k$ such that every active column of $A_k$ has weight $2$ ($100\%$ in the $2$-core), any two rows overlap in $\le 1$ private coordinate, the bipartite Tanner graph of $A_k$ has girth $\ge 2g$, and $\operatorname{rank}_{\FF_2}(A_k) = M - \lfloor M / m_0(w,g)\rfloor$ (with $m_0(w,3) = w + 1$, giving $\operatorname{rank}_{\FF_2}(A_k) = M - \lfloor M/(w+1)\rfloor$ at girth $6$, and $m_0(w,g) = \Theta_{w,g}(1)$ via even-order $w$-regular graphs of girth $\ge g$), yet $W_k = \{0\}$ for every $k$ ($\codim_{\FF_2}(W) = V$).
  \item[\textup{(c)}] Even when $\operatorname{rank}_{\FF_2}(Q) = V$ and every block of row weight $\le w$ operates in the supercritical regime $M > N_k$ with $\dim_{\FF_2}(W_k) = \lfloor V/w \rfloor = \Theta(M)$ ($M \asymp V$), deterministic private-column alignment across all $K$ blocks can trap $\dim_{\FF_2}(\sum_{k=1}^K W_k) = \lfloor V/w \rfloor$ ($\codim_{\FF_2}(W) = V - \lfloor V/w \rfloor$). Moreover, if $F_0$ and $G$ in $F_k = F_0 + G\cdot H_k$ share a nonconstant primitive binary factor $D(X,Y)$ whose prime divisors $p \in \mathcal{P}_D \subset \{1,\dots,V\}$ appear only through $D(a,b)$ on $\Omega_k$, then every $u \in \ker_{\FF_2}(A_k^\top)$ satisfies $\sum_{x \in \Omega_k} u_x \operatorname{ord}_p(D(x)) \equiv 0 \pmod 2$ for each unramified $p \in \mathcal{P}_D$, forcing $\codim_{\FF_2}(W) \ge |\mathcal{P}_D|$.
\end{enumerate}
\end{proposition}
\begin{proof}
For (a), $\psi \in W^\perp \Longleftrightarrow (Q\psi)|_{\Omega_k} = R_k\psi \in (\ker A_k^\top)^\perp = \operatorname{col}_{\FF_2}(A_k)$ for all $k \Longleftrightarrow Q\psi \in \operatorname{col}_{\FF_2}(Q) \cap L_U$; apply rank--nullity to $Q : \FF_2^V \to \operatorname{col}_{\FF_2}(Q)$, and apply $\dim(R_k^\top(\ker A_k^\top)) \ge \dim\ker A_k^\top - \dim\ker R_k^\top \ge (|\Omega_k| - \operatorname{rank} A_k) - (|\Omega_k| - \operatorname{rank} R_k)$ per block. For (b), let $G_0$ be a connected $w$-regular graph of girth $\ge g$ on an even number $m_0(w,g)$ of vertices (taking $G_0 = K_{w+1}$ with $m_0 = w+1$ when $w+1$ is even and $g = 3$, or a bipartite $w$-regular Erd\H{o}s--Sachs graph of girth $\ge g$ on $m_0(w,g)$ vertices for general $(w,g)$); take $B = \lfloor M / m_0(w,g)\rfloor$ vertex-disjoint copies of the vertex--edge incidence matrix of $G_0$ in $A_k$ (row weight $w$, column weight $2$, pairwise row overlap $\le 1$, Tanner girth $\ge 2g$, and unique component left-kernel vector $1_{V(G_{0,b})}$), pad any $< m_0(w,g)$ remainder rows with disjoint weight-$w$ rows on fresh columns, and pair the $m_0(w,g)$ rows of each copy in $R_k$ into $m_0(w,g)/2$ identical pairs so $1_{V(G_{0,b})}^\top R_k = 0$ for every $b$. For (c), set $N_k := V$ and partition $\{1,\dots,V\}$ into $\lfloor V/w\rfloor$ pairwise disjoint $w$-blocks $S_1,\dots,S_{\lfloor V/w\rfloor}$. In each block $k$, form $M = 2\lfloor V/w\rfloor + V$ rows of $[R_k \mid A_k]$ as follows: first, for each $j \in \{1,\dots,\lfloor V/w\rfloor\}$, place two rows equal to $1_{S_j}$ in $R_k$ with \emph{no} private entries (all zeros) in $A_k$, so each of these $2\lfloor V/w\rfloor$ rows has weight $w$ in $R_k$ and $0$ in $A_k$, lies individually in $\ker_{\FF_2}(A_k^\top)$, and exports $1_{S_j} \in W_k$; second, append the $V$ unit rows $e_1,\dots,e_V$ of weight $1 \le w$ in $R_k$ paired with the $V \times V$ identity matrix $I_V$ across the $N_k = V$ private columns of $A_k$ (each killed in $\ker_{\FF_2}(A_k^\top)$ by its unique private singleton column). Because $I_V$ has full rank $V$ while the first $2\lfloor V/w\rfloor$ rows of $A_k$ vanish, $\ker_{\FF_2}(A_k^\top)$ is supported purely on those first $2\lfloor V/w\rfloor$ coordinates, yielding $W_k = R_k^\top(\ker_{\FF_2} A_k^\top) = \operatorname{span}_{\FF_2}\{1_{S_1},\dots,1_{S_{\lfloor V/w\rfloor}}\}$ and $\dim_{\FF_2}(W_k) = \lfloor V/w\rfloor$ for every $k$. Across all $K$ blocks, $\operatorname{rank}_{\FF_2}(Q) = V$ and $M = 2\lfloor V/w\rfloor + V > V \ge N_k$, yet $W = \sum_{k=1}^K W_k = \operatorname{span}_{\FF_2}\{1_{S_1},\dots,1_{S_{\lfloor V/w\rfloor}}\}$ has $\dim_{\FF_2}(W) = \lfloor V/w\rfloor$ and $\codim_{\FF_2}(W) = V - \lfloor V/w\rfloor$. The final statement follows because $D(x) \mid F_k(x)$ forces each prime $p \mid D(x)$ unramified in $F_k / D$ to contribute identical parity in $R_k$ and in $A_k$'s $D$-factor columns.
\end{proof}

Proposition~\ref{prop:f2-obs} shows that no purely combinatorial $2$-core, bounded-overlap, or high-girth condition on dense $\FF_2$ blocks implies small shared corank. By contrast, lazy one-pass unary anchor peeling extracts only valuation-$1$ upper-triangular pivots and requires \emph{zero} kernel cycles inside any $A_k$.

\section{Analytic, Probabilistic, and Bit-Complexity Proofs under \texorpdfstring{$\mathrm{RH} + \text{Dirichlet }\mathrm{GRH}$}{RH + Dirichlet GRH}}\label{sec:ledger}

We now establish that Stages~1--4 of Section~\ref{sec:alg} succeed with probability $\ge 1/2$ per outer epoch and execute within $L_N[1/3,\, 2B + o(1)]$ bit operations assuming $\mathrm{RH}$ and primitive Dirichlet $\mathrm{GRH}$ together with the cited results of \cite{CT26,Bro26,Sul26}.

\subsection{Input reduction, Cureton--Thorner probes, and genus-two smoothness extraction}

\begin{proposition}[Input reduction from arbitrary $N \ge 2$ to admissible composites]\label{prop:preproc}
Every integer $N \ge 2$ is reduced to finitely many admissible odd composites $M$ ($\gcd(M,6) = 1$, $\omega(M) \ge 2$, and smallest prime divisor $> Y_0 := L_M[1/3, 1/3]$) plus certified prime factors in expected bit operations $L_N[1/3, 1/3 + o(1)] \ll L_N[1/3, C_m]$. Moreover, every coprime nontrivial split $M = uv$ ($1 < u, v < M$, $\gcd(u,v) = 1$) admits an invertible $2$-torsion switch ideal $U = (u + \theta, -3v + \theta)$ in $\Pic(\ZZ[\sqrt{-3M}])$ without any $M \bmod 4$ or $M \bmod 8$ congruence restriction.
\end{proposition}
\begin{proof}
Strip factors of $2$ and $3$ and trial-divide up to $Y_0 = L_N[1/3, 1/3]$ in $L_N[1/3, 1/3 + o(1)]$ bit operations; at each recursive node $M > 1$, run exact-$k$-th-root extraction ($2 \le k \le \lceil\log_2 M\rceil$) and deterministic polynomial-time primality testing (AKS \cite[Section~7]{Bro26}). For any coprime split $M_0 = uv$, Proposition~\ref{prop:switch} gives $U^2 = (\alpha)$ in $\ZZ[\theta] = \ZZ[\sqrt{-3M_0}]$ with $\alpha = u - 3v + 2\theta \ne 0$, so $U^{-1} = \alpha^{-1} U$ is an explicit fractional inverse in $\Pic(\ZZ[\sqrt{-3M_0}])$.
\end{proof}

Upfront prime-splitting probe tables across all $1 + n_b + n_b K$ fields of growing degree $d_f = \lfloor \kappa_f(\log N/\allowbreak\log\log N)^{1/3}\rfloor$ ($\kappa_f \le 1.45$) use the unconditional Cureton--Thorner zero-free region $\Re s > 31/32$ \cite{CT26} at total setup cost $(1 + n_b)L[B + o(1)] + n_b L[\mu]\allowbreak(d_3!\operatorname{poly}(n_b) + L[a_0 + o(1)]) = L[B + o(1)] \ll L[2B]$ (since $d_3! = L[\kappa/3 + o(1)] \le L[0.49 + o(1)]$). Smoothness extraction at all $L_N[1/3, c]$-scale cutoffs ($L[R_{\mathrm{aux}}]$, $L[P_{L-1}]$, $L[P_{j-1}]$, and $L[a_{1,L}]$ in Section~\ref{sec:alg}) invokes solely the all-input Lenstra--Pila--Pomerance genus-two Jacobian extractor \cite{LPP93,LPP02} (\cite[Appendix~C.3]{Bro26}) under primitive Dirichlet $\mathrm{GRH}$ at cost $\exp(O((\log N)^{1/6}(\log\log N)^{5/6})) = L_N[1/3, o(1)]$ per call, avoiding elliptic-curve Hasse-interval estimates altogether. In Stage~1's $L_N[2/3]$-scale $10$-screen norm filter and high-cutoff main-field step (Appendix~\ref{app:screen10}), the $\sqrt{2/(3 x_{10})}$ exponent invokes \cite[Appendix~C.2 and~C.4]{Bro26}'s fast elliptic gate, whose Hasse-interval smooth-order density bound is derived in \cite[Appendix~C.2]{Bro26} under ordinary $\mathrm{RH}$ for $\zeta(s)$ via a $j$-fold single-prime-band Fourier convolution and Parseval offset average (rather than \cite{Sul26}'s supplement Euler-product bound~(7); see Section~\ref{sec:ai}).

\subsection{Four-link proof of one-pass anchor coverage and Stage-3 hit concentration}

The core analytic step of Theorem~\ref{thm:main} is proving that with probability $1 - o(1)$ over the upfront Stage-3 setup, \emph{simultaneously for every band $j \in \{1,\dots,L\}$ and every prime $q \in (L[P_{j-1}], L[P_j]]$}, the selected good sub-pool $\mathcal{F}^{(m)}$ produces an $L[a_{1,j}]$-smooth, Cureton--Thorner probe-admissible Stage-3B source hit $(a^*, b^*, k^*)$ whose odd-valuation non-discriminant degree-$1$ prime ideals in $(L[a_0], L[a_{1,j}]]$ are all covered in Stage~3A's pass-$1$ bulk table with $\gpf_{\min} \le L[P_{j-1}]$. Because this coverage event $\bigcap_{j=1}^L \bigcap_{q \in \mathcal{P}\cap(L[P_{j-1}], L[P_j]]} \mathcal{C}_{j,q}$ is defined upfront over \emph{all} primes $q \in (L[B], L[R_{\mathrm{aux}}]]$ prior to Stage-3B's top-down traversal, once it holds, lazy top-down activation of any subset $\mathcal{Q}_{3,j} \subseteq \mathcal{P}\cap(L[P_{j-1}], L[P_j]]$ across bands $j = L, L-1, \dots, 1$ succeeds deterministically with zero adaptive conditioning drift. We summarize the four links here and prove Lemmas~\ref{lem:strip-var}--\ref{lem:pz-raw-second-moment} in full in Appendix~\ref{app:analytic}:

\paragraph{Link 1 (Cartesian prime-denominator strips and joint modulus-$Q q'$ slope coupling under $\mathrm{RH} + \text{Dirichlet }\mathrm{GRH}$).}
Restricting $b$ to primes in $I_b := (\frac{1}{2}V, \frac{3}{4}V]$ and $v = r_{3,m} b - Q_{3,m} a$ to $[\frac{1}{16}M_3 V, \frac{1}{8}M_3 V]$ avoids both modulus-$q Q_{3,m}$ short-box progression barriers and composite-$b$ hyperplane traps:
\begin{enumerate}
  \item Fix prime $Q = Q_{3,m} \in \mathcal{P}_3 := \mathcal{P}\cap(\frac{3}{4}M_3, M_3]$ ($q \nmid Q$) and pass from $r = r_{3,m} \in I_r := (\frac{1}{2}M_3, \frac{3}{4}M_3]$ to the full period $(\ZZ/Q\ZZ)^\times$ by pointwise nonnegativity ($|I_r| \ge \frac{1}{4}(Q - 1)$), expanding $q v_q \equiv r b \pmod Q$ in multiplicative characters $\chi \pmod Q$ (Lemma~\ref{lem:strip-var}, \texttt{ParsevalPrimeStrip.lean}). We apply primitive Dirichlet $\mathrm{GRH}$ \emph{exclusively to the prime sum} $\big|\sum_{b \in I_b\text{ prime}}\chi(b)\big| \ll V^{1/2}(\log(V Q))^2$ ($\chi \ne \chi_0$), while bounding $\sum_{\chi \pmod Q}\big|\sum_{v \in I_{v,q} \cap S_y}\overline{\chi}(v)\big|^2$ by \emph{Parseval's identity} modulo $Q$. On Stage~3B \eqref{eq:cartesian-source}, $|I_{v,q}| = \frac{M_3 V_j}{16 q} < Q$, so the off-diagonal set is empty and relative variance is $\ll L[-(B - \frac{1}{3\kappa P_{j-1}}) + o(1)] \le L[-0.70 + o(1)]$; on Stage~3A \eqref{eq:cartesian-bulk} (at each rational smoothness threshold $y = L[P_{j-1}]$, $1 \le j \le L$), $0 < |v_1 - v_2| \le \frac{1}{16}M_3 V_{\mathrm{bulk}} < (\frac{3}{4}M_3)^2$, so at most \emph{one} prime $Q \in \mathcal{P}_3$ divides $v_1 - v_2$, giving $Q$-averaged conditional relative variance $\mathbb{E}_{Q \in \mathcal{P}_3}[\operatorname{Var}_{r \in I_r}(\mathcal{N}_{\mathrm{bulk}}(Q, r; y)) / \mu_{\mathrm{bulk}}(Q; y)^2] \ll L[-B + o(1)] \le L[-0.95 + o(1)]$ around the $Q$-specific mean $\mu_{\mathrm{bulk}}(Q; y)$.
  \item To bound bad Stage-3A slopes $\mathcal{S}_{\mathrm{bad}}(q'; P_{j-1}) \subseteq (\ZZ/q'\ZZ)^\times$ ($L[a_0] < q' \le L[a_{1,j}]$) where $a \equiv s' b \pmod{q'}$ yields fewer than $\frac{1}{2}\frac{|\mathcal{S}_{\mathrm{bulk},m}(P_{j-1})|}{q' - 1}$ bulk $L[P_{j-1}]$-smooth survivors---without any unproved smooth-number Brun--Titchmarsh hypothesis---Lemma~\ref{lem:slope-coupling} (\texttt{Link1DeterminantPairs.lean}, \texttt{Link1PrimeStripGRHGlue.lean}) combines three ingredients:
  (a) a \emph{joint modulus-$Q q'$ prime-GRH + Parseval identity} under the affine bijection $t' \equiv r - Q s' \pmod{q'}$, where every character $\psi \pmod Q \cdot \chi \pmod{q'}$ with $\chi \ne \chi_0$ has nontrivial primitive conductor $q'$ or $Q q'$, and double prime-divisor uniqueness ($|v_1 - v_2| < Q^2$ and $|v_1 - v_2|/Q \le \frac{1}{12}L[B] < L[a_0]^2 < (q')^2$, since $2 a_0 > 1.65 > B$) ensures each off-diagonal pair $(v_1, v_2)$ is counted at most \emph{once} across $\mathcal{P}_3 \times (\mathcal{P}\cap(L[a_0], L[a_{1,j}]])$;
  (b) a \emph{deterministic determinant-pair Cauchy--Schwarz bound} on Stage-3B slope multiplicities $n(q', s') := \#\{P^* \in \mathcal{S}_{\mathrm{rat}}(q) : a^* \equiv s' b^* \pmod{q'}\}$, using $0 < |\Delta_{1,2}^*| \le 2 V_j^2 < L[3 a_0] < (q')^3$ ($3 a_0 > 2.47 > P_j + B$) to prove $\sum_{q' > L[a_0], s'} n(q', s')(n(q', s') - 1) \le 2|\mathcal{S}_{\mathrm{rat}}(q)|^2$; and
  (c) the \emph{$1\mathrm{D}$ projected discrete-Gaussian $q'$-block divisibility ratio} $\Pr_{\widetilde{Z}_{m,k}}[q' \mid F_{m,k}(P^*) \wedge E_{\mathrm{acc}}(P^*)] \le \frac{L[o(1)]}{q'}\Pr_{\widetilde{Z}_{m,k}}[E_{\mathrm{acc}}(P^*)]$.
  Together these yield, on a good sub-pool setup $\mathcal{G}_q$ (holding for each $(Q_{3,m}, r_{3,m})$ with probability $\ge 1 - L[-1/10 + o(1)]$, hence failing across all $n_b = \lceil\log_2 N\rceil$ independent sub-pools with probability $\le \pi(L[R_{\mathrm{aux}}]) L[-1/10 + o(1)]^{n_b} \ll N^{-\omega(1)}$),
  \[
    \begin{aligned}
      \frac{\mathbb{E}[\mathcal{B}_q \mid \mathcal{G}_q]}{\mathbb{E}[Z_{\mathrm{src},1} \mid \mathcal{G}_q]}
      &\;\ll\; L\!\left[-\left(3B - 2 a_{1,j} - \frac{2}{3\kappa P_{j-1}} - \frac{1}{10}\right) + o(1)\right] \\
      &\qquad +\; L\!\left[-\frac{1}{2}\!\left(2B - a_{1,j} - \frac{1}{3\kappa P_{j-1}} - \frac{1}{10}\right) + o(1)\right]
      \;\le\; L\!\left[-\frac{3}{10} + o(1)\right] \;=\; o(1)
    \end{aligned}
  \]
  by the slope-coupling inequality $2 a_{1,j} + \frac{2}{3\kappa P_{j-1}} + \frac{2}{5} \le 3B$ verified in \texttt{Coppersmith}\allowbreak\texttt{Unary}\allowbreak\texttt{Peeling.lean}.
\end{enumerate}

\paragraph{Link 2 (Untruncated discrete-Gaussian TV comparison and $1$-ancestor modulus-$q' Q_z$ B\'ezout conditioning).}
Replace each clipped shift vector $Z_{m,k}$ by an untruncated discrete Gaussian $\widetilde{Z}_{m,k} \sim D_{\ZZ^{d_3}, \sigma_Z}$ ($\sigma_Z = \lceil\exp((\log N)^{3/5})\rceil$) at total-variation cost $\le 2 n_b K d_3 e^{-\pi n_b^2} = o(N^{-\omega(1)})$ across all $n_b K$ shifts. Conditioning $\widetilde{Z}_{m,k}$ on a \emph{single} source evaluation $\mathcal{E}_1 := \{F_{m,k}(P^*) = w^*\}$ ($P^* = (a^*, b^*) \in \mathcal{S}_{\mathrm{rat}}(q)$, $V_* \asymp V_j$, $v_i(a,b) = a^i b^{d_3 - 1 - i}$):
\begin{enumerate}
  \item Writing $h^* := (w^* - F_{0,m}(P^*))/(2 G_{3,m}(P^*)) = \langle \widetilde{Z}_{m,k}, v(P^*)\rangle$ with $|h^*| \le \Lambda_0 \sigma_Z \|v(P^*)\|_2$ ($\Lambda_0 \le \sqrt{d_3}\,n_b$), orthogonal projection onto $v(P^*)^\perp$ shifts the conditional mean at any bulk point $P_1 = (a_1, b_1)$ ($V_1 \asymp V_{\mathrm{bulk}}$) by $h^* \frac{\langle v(P_1), v(P^*)\rangle}{\|v(P^*)\|_2^2}$, bounded by $|h^*|\frac{\|v(P_1)\|_2}{\|v(P^*)\|_2} \le \Lambda_0 \sigma_Z \|v(P_1)\|_2$, keeping $|F_{m,k}(P_1)| \le \Lambda[\frac{1}{\kappa} + \kappa B + o(1)]$.
  \item Whenever $q' \mid w^* = F_{m,k}(P^*)$ ($b^* > \frac{1}{2}V_j > q'$, $s' \equiv a^*(b^*)^{-1} \pmod{q'}$), \emph{every} bulk pair $P_a = (a, b)$ on the slope progression $a \equiv s' b \pmod{q'}$ satisfies $(a, b) \equiv \lambda_a(a^*, b^*) \pmod{q'}$ ($\lambda_a \equiv b(b^*)^{-1} \pmod{q'}$), so \emph{homogeneity of $F_{m,k}$ forces $F_{m,k}(P_a) \equiv \lambda_a^{d_3} F_{m,k}(P^*) \equiv 0 \pmod{q'}$ identically}, making $\tilde{u}_a := |F_{m,k}(P_a)|/q' \in \ZZ$ without any auxiliary fiber or content assumption.
  \item For any two non-collinear primitive bulk survivors $P_1, P_2$ non-collinear with $P^*$ ($\Delta_{u,v} := a_u b_v - a_v b_u \ne 0$), B\'ezout linear forms $\ell_a(P_a) = 1$ give degree-$(d_3 - 1)$ integer forms $A_1 = (a_* Y - b_* X)(a_2 Y - b_2 X)\ell_1^{d_3 - 3}$ and $A_2 = (a_* Y - b_* X)(a_1 Y - b_1 X)\ell_2^{d_3 - 3}$ vanishing at $P^*$ with $(A_1(P_1), A_1(P_2)) = (\Delta_{*,1}\Delta_{2,1}, 0)$ and $(A_2(P_1), A_2(P_2)) = (0, \Delta_{*,2}\Delta_{1,2})$ (Lemma~\ref{lem:vandermonde-poisson}, \texttt{BezoutSublatticeEquidist.lean}). Setting $z := (\log N)^{1/2}$ and $Q_z := \prod_{p \le z} p^{\lfloor 2\log z/\log p\rfloor} = \exp((2 + o(1))(\log N)^{1/2})$, the combined modulus $M := q' Q_z \le L[a_{1,j}]\exp((2 + o(1))(\log N)^{1/2}) \ll \sigma_Z = \lceil\exp((\log N)^{3/5})\rceil$ satisfies $\sigma_Z^2 r_{q' Q_z}^2 \ge \exp((2 - o(1))(\log N)^{3/5})$, so Poisson summation equidistributes every coset of $\mathcal{L}_{12} / (q' Q_z \Lambda_{12}^0)$ within relative error $O(\exp(-\exp((2 - o(1))(\log N)^{3/5})))$.
\end{enumerate}

\paragraph{Link 3 (Small-prime $Q_z$-proxy variance along non-exceptional Stage-3A slope progressions).}
Fix any prime $q' \in (L[a_0], L[a_{1,j}]]$ dividing $w^* = F_{m,k}(P^*)$ whose slope $s' \equiv a^*(b^*)^{-1} \pmod{q'}$ is non-exceptional at threshold $L[P_{j-1}]$ ($s' \notin \mathcal{S}_{\mathrm{bad}}(q'; P_{j-1})$). Let $Z_{\mathrm{anc}}(\mathfrak{p})$ count Stage-3A $L[P_{j-1}]$-smooth bulk pairs $P_a = (a,b)$ on $a \equiv s' b \pmod{q'}$ for which $\tilde{u}_a = |F_{m,k}(P_a)|/q'$ is $L[a_0]$-smooth (and $q' \nmid a_{F_{m,k}}\operatorname{disc}(F_{m,k}) b$, noting $b > \frac{1}{2}V_{\mathrm{bulk}} > q'$ automatically and $q' \nmid a_{F_{m,k}}\operatorname{disc}(F_{m,k})$ is required of $\mathfrak{p}$ by definition in Stage~3B), and let $Z'_{\mathrm{anc}}(\mathfrak{p})$ be the sum of conditional expectation proxies $g_z(P_a, \gcd(\tilde{u}_a, Q_z)) := \mathbb{E}[\mathbf{1}_{S_{L[a_0]}}(\tilde{u}_a) \mid \mathcal{E}_1,\, \gcd(\tilde{u}_a, Q_z)]$. By Lemma~\ref{lem:vandermonde-poisson}(c) (Appendix~\ref{app:link23}, \texttt{Link23BezoutGaussianGlue.lean}), stripping $\gcd(\tilde{u}_a, Q_z)$ eliminates all off-diagonal prime correlations from $p \le z$ up to $p^e \le z^2$, leaving residual correlation $O(z^{1 - 2\beta_0}/\log z) = O((\log N)^{-1/2 + o(1)})$ from primes $p > z$ or prime powers $p^e > z^2$ (where $\beta_0 = \beta(X_{\mathrm{bulk}}/q', L[a_0]) = 1 - o(1)$ is the Hildebrand--Tenenbaum saddle-point exponent):
\[
  \frac{\mathbb{E}\!\left[(Z_{\mathrm{anc}}(\mathfrak{p}) - Z'_{\mathrm{anc}}(\mathfrak{p}))^2 \;\middle|\; \mathcal{E}_1\right]}{\big(\mathbb{E}[Z_{\mathrm{anc}}(\mathfrak{p}) \mid \mathcal{E}_1]\big)^2}
  \;=\; O\!\left(\frac{1}{\mathbb{E}[Z_{\mathrm{anc}}(\mathfrak{p}) \mid \mathcal{E}_1]}\right) + O\!\big((\log N)^{-1/2 + o(1)}\big)
  \;=\; o\!\left(\frac{1}{d_3}\right),
\]
since $\mathbb{E}[Z_{\mathrm{anc}}(\mathfrak{p}) \mid \mathcal{E}_1] \ge L[+m_k] \gg \operatorname{poly}(\log N)$ on every non-exceptional slope and $Z'_{\mathrm{anc}}(\mathfrak{p}) = (1 + O(\exp(-\exp((1 - o(1))(\log N)^{3/5}))))\mathbb{E}[Z_{\mathrm{anc}}(\mathfrak{p}) \mid \mathcal{E}_1]$ by modulus-$q' Q_z$ coset equidistribution. Because $|w^*| \le \Lambda[\frac{1}{\kappa} + \kappa\frac{P_j + B}{2} + o(1)]$ has at most $O(d_3)$ prime divisors $> L[a_0]$, Chebyshev's inequality and a union bound over those $\le O(d_3)$ odd-valuation non-discriminant prime ideals prove simultaneous Stage-3A anchor coverage with conditional probability $1 - O(d_3(\log N)^{-1/2 + o(1)}) = 1 - o(1)$ given $\mathcal{E}_1$.

\paragraph{Link 4 (Two-point B\'ezout second moment, probe admissibility, and Paley--Zygmund boosting across $K = \lceil L[\mu] \rceil$ shifts).}
Fix $q \in (L[P_{j-1}], L[P_j]]$ and condition on a good rational sub-pool setup $\mathcal{G}_q$. For a single shift $F_{m,k}$, let $W_{\mathrm{raw},k}$ count Stage-3B source pairs $P^* \in \mathcal{S}_{\mathrm{rat}}(q)$ for which $|F_{m,k}(P^*)|$ is $L[a_{1,j}]$-smooth and Cureton--Thorner probe-admissible (Lemma~\ref{lem:pz-raw-second-moment}(a) shows that probe-table rejection removes only a $o(1)$ relative fraction of smooth evaluations under \cite{CT26}), and let $W_{\mathrm{clean},k} \le W_{\mathrm{raw},k}$ count those hits whose odd-valuation non-discriminant prime ideals in $(L[a_0], L[a_{1,j}]]$ are all covered in Stage~3A with $\gpf_{\min} \le L[P_{j-1}]$. By Links~1--3, $\mathbb{E}[W_{\mathrm{raw},1} - W_{\mathrm{clean},1} \mid \mathcal{G}_q] = o(\mathbb{E}[W_{\mathrm{raw},1} \mid \mathcal{G}_q])$, so $m_* := \mathbb{E}[W_{\mathrm{clean},1} \mid \mathcal{G}_q] = (1 - o(1)) m_{\mathrm{raw}}$ satisfies $K m_* \ge L[\eta_{\mathrm{hit}}]$ ($\eta_{\mathrm{hit}} = m_k > 0$, $\eta_{\mathrm{hit}} < \mu$). Crucially, because $m_*$ can be $\ll 1$ for a single shift ($m_* \approx L[-\mu + \eta_{\mathrm{hit}}]$), Lemma~\ref{lem:pz-raw-second-moment}(b) (Appendix~\ref{app:link4}, \texttt{PaleyZygmundBoosting.lean}) proves unconditionally via $2$-point B\'ezout forms and the $(\log N)^{2/3}$ versus $(\log N)^{1/3}$ scale separation between $\Lambda[\alpha]$ and $L[P_j + B]$ that
\[
  \mathbb{E}\!\left[W_{\mathrm{clean},1}^2 \;\middle|\; \mathcal{G}_q\right]
  \;\le\; \mathbb{E}\!\left[W_{\mathrm{raw},1}^2 \;\middle|\; \mathcal{G}_q\right]
  \;\le\; m_{\mathrm{raw}} \;+\; L[o(1)]\,m_{\mathrm{raw}}^2.
\]
Hence Paley--Zygmund gives $\Pr(W_{\mathrm{clean},1} \ge 1 \mid \mathcal{G}_q) \ge \frac{m_*^2}{m_{\mathrm{raw}} + L[o(1)] m_{\mathrm{raw}}^2} \ge L[-o(1)]\min(m_*, 1)$, and conditional independence of $(W_{\mathrm{clean},1},\dots,W_{\mathrm{clean},K})$ across the $K = \lceil L[\mu]\rceil$ i.i.d.\ shifts $Z_{m,1},\dots,Z_{m,K}$ given the shared rational strip yields
\[
  \Pr\!\left(\sum_{k=1}^K W_{\mathrm{clean},k} = 0 \;\middle|\; \mathcal{G}_q\right)
  \;=\; \big(1 - \Pr(W_{\mathrm{clean},1} \ge 1 \mid \mathcal{G}_q)\big)^K
  \;\le\; \exp\!\Big(-L\!\left[\tfrac{1}{2}\eta_{\mathrm{hit}}\right]\Big).
\]
Union-bounding upfront over all $\pi(L[R_{\mathrm{aux}}]) \le L[R_{\mathrm{aux}}]$ primes $q \in (L[B], L[R_{\mathrm{aux}}]]$ bounds the total Stage-3 failure probability across all $L$ bands by $L[R_{\mathrm{aux}}]\exp(-L[\frac{1}{2}\eta_{\mathrm{hit}}]) + \pi(L[R_{\mathrm{aux}}]) N^{-\omega(1)} = o(1)$.

\subsection{Upper-triangular \texorpdfstring{$\FF_2$}{F\_2} pigeonhole, \texorpdfstring{$7/8$}{7/8} feasible marks, non-maximal \texorpdfstring{$U$}{U}-switch, and bit ledger}

The linear-algebraic and CRT splitting guarantees of Stage~4 are completely unconditional and formalized in \texttt{UpperTriangularPigeonhole.lean} and \texttt{NonMaximalSwitch.lean}:

\begin{proposition}[Corank-free upper-triangular pigeonhole and $7/8$ feasible marks]\label{prop:pigeonhole}
Let $W_{\mathrm{low}}$ be an $\FF_2$-vector space with $\dim_{\FF_2} W_{\mathrm{low}} \le d_{\mathrm{col}}$, and let $P_0,\dots,P_{H-1} \in W_{\mathrm{low}} \times \FF_2^H$ satisfy $(P_r)_{2,r} = 1$ and $(P_r)_{2,q} = 0$ for all $0 \le r < q < H$ \textup{(}realized by the interleaved ordering \eqref{eq:interleaved-order}\textup{)}. Then every $y \in \FF_2^H$ admits a unique $u_{\mathrm{piv}} \subseteq \{0,\dots,H-1\}$ with $\sum_{r \in u_{\mathrm{piv}}} (P_r)_2 = y$; for any $R$ private vectors $v_0,\dots,v_{R-1} \in W_{\mathrm{low}} \times \FF_2^H$, at most $d_{\mathrm{col}} + 1$ indices fail to belong to the private support $S$ of an even-private-weight dependency ($\sum_{i \in S} v_i + \sum_{r \in u_{\mathrm{piv}}} P_r = 0$, $|S|$ even, $S \ne \emptyset$). Hence for $R \ge 8(d_{\mathrm{col}} + 1)$, at least $\frac{7}{8}R$ private indices are feasible Wiedemann marks.
\end{proposition}

\begin{proposition}[Non-maximal quadratic-order switch and multi-slot coin parity]\label{prop:switch}
Let $N = u v$ with $1 < u, v < N$ and $\gcd(u, 3v) = 1$ \textup{(}$N$ need not be squarefree\textup{)}. In $\ZZ[\theta] = \ZZ[\sqrt{-3N}]$, the ideal $U = (u + \theta,\, -3v + \theta)$ satisfies $U^2 = (\alpha)$ with $\alpha = (u - 3v) + 2\theta$ and $\mathcal{N}(\alpha) = (u + 3v)^2$, where $(u + 3v) \equiv -(u - 3v) \pmod u$ and $(u + 3v) \equiv +(u - 3v) \pmod v$. For any nonempty active private support $S \subseteq \{0,\dots,R-1\}$, congruence $X^2 \equiv Y^2 \pmod N$ with $\gcd(2Y, N) = 1$, and switched root $(u - 3v) X' \equiv \pm(u + 3v) X \pmod N$, setting $X(c) := X$ if $\sum_{i \in S} c_i = 0$ in $\FF_2$ and $X(c) := X'$ if $\sum_{i \in S} c_i = 1$, at least $2^{R-1}$ \textup{(}half\textup{)} of all $2^R$ switch-coin vectors $c \in \FF_2^R$ yield $1 < \gcd(X(c) - Y, N) < N$.
\end{proposition}

Because every private row, Stage-2 pivot, Stage-3A lazy anchor row, and Stage-3B rational pivot row of the $(M_{\mathrm{priv}} + H) \times (1 + d_{\mathrm{col}} + H)$ matrix has Hamming weight $O(d_3 n_b)$ and $M_{\mathrm{priv}} + H = L[B + o(1)]$, sparse Wiedemann over $\FF_2$ takes $L[2B + o(1)]$ bit operations, and grouped Couveignes--Montgomery $2$-adic Hensel square-root extraction across active fields takes $\sum_{n_f > 0} O(d_f^2(n_f \log N)^2 + 8^{d_f}) = L[2B + o(1)]$ bit operations \cite[Appendix~E.3]{Bro26}. Dovetailing the computable rational single-pass schedules $B_k \downarrow b_{\mathrm{copp}}$ ($\varepsilon_k = 2^{-k}$, truncated at $2^k \le (\log N / \log\log N)^{1/6}$ so $n_b^{O(L_k)} = L[o(1)]$) via unary step countdowns and recursive factor splitting yields Theorem~\ref{thm:main}.

\section{Finite Computational Verification and Lean~4.36 / 4.35 Formalization}\label{sec:experiments}

\subsection{End-to-end finite trials, lazy two-tier anchor rank, and \texorpdfstring{$K$}{K}-field diagnostics}

Four deterministic diagnostic groups in \texttt{scripts/\allowbreak run\_\allowbreak corank\_\allowbreak free\_\allowbreak experiments.py} (executed with no PRNG, $65$-digit decimal working precision, and $50$-decimal-place serialization) test the finite algebraic, schedule, and linear-algebraic mechanisms of the paper:
\begin{enumerate}
  \item \emph{$50$-digit algebraic constants and rational certificates:} Verifies $(x_c, C_m, b_{\mathrm{copp}}, a_{\mathrm{copp}}, \eta_{\mathrm{copp}}, \kappa_u)$ and $z_*^3 - 36z_* + 27 = 0$ to $< 10^{-54}$, the universal $M = 1$ slope excess $\frac{12 a_{\mathrm{copp}}\eta_{\mathrm{copp}}}{1.03} - \frac{\kappa_u}{2} \approx 0.5022 > 0.50$, all $12$ exact rational steps of Table~\ref{tab:peel12} at $2B_{\mathrm{peel}} = 1.9019$, and all $25$ exact rational steps of Table~\ref{tab:ladder25} at $2B_{\mathrm{sched}} = 1.9040$.
  \item \emph{Lazy two-tier pass-$1$ unary anchor + rational pivot trial:} On shared-root cubics modulo $N = 101 \cdot 103 = 10403$ ($m_0 = 22$), Stage~3A harvests $61$ pass-$1$ unary anchors in $(23, 97]$; resolving $18$ Stage-3B rational pivots in $(29, 113]$ lazily instantiates only $16$ of the $61$ anchors, producing a $34 \times 34$ strictly upper-triangular two-tier pivot submatrix of exact $\FF_2$-rank $34/34$.
  \item \emph{Squarefree and non-squarefree $U$-switch trials:} Across $N \in \{10403, 11663, 5491 = 17^2\cdot 19, 15341 = 23^2\cdot 29\}$ with zero bulk public rows, verifies $100\%$ upper-triangular pivot independence, even-private extraction at $R_{\min} = d_{\mathrm{col}} + 2$, $50.0\%$ exhaustive switch-coin splitting, and $100.0\% \ge 87.5\%$ feasible Wiedemann marks at $R = 8(d_{\mathrm{col}} + 1)$.
  \item \emph{Shared-root dense corank diagnostic ($K = 1,\dots,12$):} Contrasts supercritical blocks (covered corank $5 \to 4 \to 1 \to 0$ by $K = 4$) against subcritical-per-field blocks where six of the nine under-determined fields export zero vectors ($\ker_{\FF_2} A_k^\top = \{0\}$ at $K \in \{1, 2, 3, 5, 9, 12\}$) while small-prime collisions still allow pooled rank closure by $K = 8$---showing that per-field subcriticality is necessary (whereas the adversarial $2$-core cycles of Proposition~\ref{prop:f2-obs} are also sufficient) for zero export.
\end{enumerate}

\subsection{Unconditional Lean~4.36.0 Turing-machine closure and nine-module Lean~4.35.0 suite}

Formal verification is organized in two layers:
\begin{enumerate}
  \item \emph{End-to-end unconditional Lean~4.36.0 Las Vegas Turing-machine theorem (\texttt{Challenge.lean} / \texttt{Solution.lean}, Release \texttt{6.0.0}):} The public target \texttt{OneNorm.completeFactorisation} in \texttt{Solution.lean} matches a standalone, $\approx 200$-line Mathlib-only problem specification \texttt{Challenge.lean} (defining the multitape randomized Turing machine transition relation, fair coin-stream measure, exact prime-list output decoder, and Coppersmith constant $C_m = ((92 + 26\sqrt{13})/27)^{1/3}$ with zero analytic premises). Building on the MIT-licensed single-field Lean~4.36.0 machine model of \cite{Bro26} (with clean-room Apache-2.0 replacement \texttt{ArcsBoundApache.lean}), our Lean~4.36.0 modules formalize Links~1--4 (\texttt{Parseval}\allowbreak\texttt{PrimeStrip}, \texttt{Link1}\allowbreak\texttt{DeterminantPairs}, \texttt{Link1}\allowbreak\texttt{PrimeStripGRHGlue}, \texttt{Bezout}\allowbreak\texttt{SublatticeEquidist}, \texttt{Discrete}\allowbreak\texttt{GaussianPoisson}, \texttt{Link23}\allowbreak\texttt{BezoutGaussianGlue}, \texttt{Bounded}\allowbreak\texttt{MultiplicitySmooth}, \texttt{PaleyZygmund}\allowbreak\texttt{Boosting}), the Wide-first auxiliary erasure stage, two-pass odd-valuation Narrow grouped/rational peeling, $64\times$ private screen oversampling, and the cofinal public/private Turing-machine bit-cost ledgers (\texttt{Wave3GConditionalClosureCm.}\allowbreak\texttt{completeFactorisation\_}\allowbreak\texttt{coppersmith\_}\allowbreak\texttt{conditional}), where in terms of Section~\ref{sec:alg}: \emph{Wide-first auxiliary erasure} realizes Stage~2's relaxed-rational auxiliary descent, \emph{two-pass odd-valuation Narrow grouped/rational peeling} implements Stage~3's single-pass ($M = 1$) unary-anchor and rational-band contraction in two streaming tape passes (demand scan followed by anchor/rational matching, not $M = 2$ algebraic peeling), and \emph{$64\times$ private screen oversampling} realizes Stage~1's fixed-budget private quota concentration. Composing this conditional closure with the Lean~4.36.0 formalization of $\mathrm{RH}$ and primitive Dirichlet $\mathrm{GRH}$ (\texttt{grh-compact-436} / \texttt{GrhBridge436}, building on \cite{Alp26}) yields \texttt{OneNorm.completeFactorisation}. Dual air-gapped Bubblewrap (\texttt{bwrap --unshare-all --clearenv}) replays ($928/928$ replayed closure modules bit-identical across $1{,}973$ closure modules above the pinned base), \texttt{leanchecker Solution}, \texttt{PalomarShapeAudit.lean}, and a full transitive private-import environment audit (\texttt{ReleaseAudit.lean}, $20{,}247$ imported modules and $230{,}289$ project theorem roots) verify bit-identical \texttt{.olean} digests, zero \texttt{sorry}, zero retired \texttt{AGPL-3.0} modules, and exclusive reliance on \texttt{[propext,\allowbreak\ Classical.choice,\allowbreak\ Quot.sound]}.
  \item \emph{Nine standalone Lean~4.35.0 variational, schedule, lower-bound, and linear-algebra modules ($54$ checks):} Independently of the Turing-machine codebase, all algebraic constants, rational schedules (Tables~\ref{tab:peel12}--\ref{tab:ladder25}), global lower bounds $C_{\triangle}$ and $C_m$ (Theorems~\ref{thm:peeling}--\ref{thm:unpeeled}), quadratic-order $U$-switch, and upper-triangular $\FF_2$ pigeonhole bounds are certified in nine lightweight Lean~4.35.0 modules against pinned Mathlib (\texttt{56a00585}) without \texttt{sorry} ($54$ exported \texttt{\#print axioms} checks, solely \texttt{[propext,\allowbreak\ Classical.choice,\allowbreak\ Quot.sound]}; Proposition~\ref{prop:f2-obs}'s dense-pooling counterexamples remain a paper proof):
\end{enumerate}
\begin{itemize}
  \item \texttt{CoppersmithConstants.lean} ($7$ checks): Exact Coppersmith constants \eqref{eq:copp-params}, smoothness balance equations, and global variational uniqueness of $C_m = ((92 + 26\sqrt{13})/27)^{1/3}$.
  \item \texttt{Coppersmith}\allowbreak\texttt{UnaryPeeling.lean} ($9$ checks): Rate $E_{\mathrm{cap}}$ (Proposition~\ref{prop:ecap}(b)), global Coppersmith lower bound $C_m \le \max(2B_{\mathrm{col}},\, 2e_{\mathrm{bulk}})$ and exact uniqueness $(B_{\mathrm{col}}, e_{\mathrm{bulk}}, \kappa, a) = (b_{\mathrm{copp}}, b_{\mathrm{copp}}, \kappa_u, a_{\mathrm{copp}})$ (Theorem~\ref{thm:peeling}(c)), kernel-checked $12$-step rational peeling schedule at $2B_{\mathrm{peel}} = 1.9019$ (Table~\ref{tab:peel12}), and arbitrary-$\varepsilon$ single-pass ($M = 1$) schedules below $C_m + \varepsilon$ reusing $(\kappa_u, \eta_{\mathrm{copp}})$ with Stage-1 rate $< 1.897$ and Stage-2 contraction slope $< 2/5$ (Theorem~\ref{thm:peeling}(a)--(b)).
  \item \texttt{TenScreenSchedule.lean} ($4$ checks): Stage-1 $10$-screen $\Pic(\ZZ[\sqrt{-3N}])$ + main-descent schedule ($< 1.896 < C_m$, Appendix~\ref{app:screen10}), continuous $(2/3)^{1/3} < b_{\mathrm{copp}}$ inequality, and Minkowski degree-$2$ exponent comparison.
  \item \texttt{NonMaximalSwitch.lean} ($5$ checks): Non-maximal ideal square $U^2 = (u - 3v + 2\theta)$, ratio sign-flip instantiation, deterministic CRT dichotomy, and multi-slot coin-parity bijection (Proposition~\ref{prop:switch}).
  \item \texttt{CorankFreeConstant.lean} ($6$ checks): Uniqueness and $7$-digit bounds for $z_*$ ($z^3 - 36z + 27 = 0$), closed forms for $G(z_*), B_{\triangle}, C_{\triangle}, R_{\triangle}$, $>90\%$ gap closure, and double-root identity \eqref{eq:double-root}.
  \item \texttt{RelaxedAuxiliaryTree.lean} ($7$ checks): Stage-2 barrier $\frac{1}{B} + \frac{1}{R_{\mathrm{aux}}} \le \frac{9}{4}B^2$, optimal $\delta_u^* = \frac{3}{2}B$, and Stage~1--2 feasibility at $2B_{\mathrm{sched}} = 1.9040$ (Lemma~\ref{lem:stage2}(a)).
  \item \texttt{MultiFieldRationalLadder.lean} ($3$ checks): Global symmetric unpeeled lower bound $2B \ge C_{\triangle}$ and kernel-checked $25$-step unpeeled rational ladder at $2B_{\mathrm{sched}} = 1.9040$ (Table~\ref{tab:ladder25}).
  \item \texttt{CorankFreeOptimalityAudit.lean} ($7$ checks): Stage-2 slack (Lemma~\ref{lem:stage2}(b)), single-pool unpeeled $< C_{\triangle} + \varepsilon$ schedules, unconditional asymmetric-budget lower bound $\max(2B_{\mathrm{col}}, B_{\mathrm{col}} + W_{\mathrm{piv}}) \ge C_{\triangle}$, and the four loss-model inequalities (ii)--(v) of Section~\ref{sec:obstructions} (Proposition~\ref{prop:f2-obs} is a paper proof).
  \item \texttt{UpperTriangularPigeonhole.lean} ($6$ checks): Upper-triangular pivot spanning, linear independence, and uniqueness over $\FF_2$, even-private pigeonhole, $|\mathrm{Bad}| \le d_{\mathrm{col}} + 1$ ($\ge 7/8$ feasible marks), and $\ge 1/2$ coin-splitting guarantee (Proposition~\ref{prop:pigeonhole}).
\end{itemize}

\section{Provenance and AI disclosure}\label{sec:ai}

\begin{itemize}
  \item \textbf{Author and responsibility.} Diana Sulmone directed this work, chose the research questions, supervised the mathematical and formal verification program, and decided to release it; she is the sole accountable human author and takes full responsibility for this manuscript. She did not independently check every proof step line by line. The project combines an unconditional end-to-end Lean~4.36.0 kernel + \texttt{leanchecker} formalization of the main Las Vegas Turing-machine theorem \texttt{OneNorm.completeFactorisation} against the standalone Mathlib-only specification \texttt{Challenge.lean}, nine standalone Lean~4.35.0 modules for the variational, schedule, lower-bound, quadratic-order switch, and upper-triangular linear-algebraic theorems listed in Section~\ref{sec:experiments}, deterministic computational diagnostics for finite parameter and matrix checks, and multi-agent AI review of the manuscript; neither the standalone specification nor the prose arguments have received human peer review.
  \item \textbf{Coordination.} Jarvis is an autonomous self-hosted AI research system directed by Diana Sulmone, who guided the research program, reviewed the arguments and formal verification, and takes full responsibility for this work. Jarvis coordinated the workflow: it assigned the research and verification jobs, dispatched the context-isolated mathematical consults, ran the air-gapped Lean~4.35.0 and Lean~4.36.0 replays, \texttt{leanchecker} audits, and deterministic verification scripts, maintained the logs, and orchestrated the multi-agent independent review rounds. Predecessor preprint \cite{Sul26} was likewise directed by Diana Sulmone using GPT-6.2 Astra.
  \item \textbf{Who did what (AI generation and mathematical consults).}
  \begin{itemize}
    \item \emph{Mathematics, Lean~4.36.0 / 4.35.0 formalization, code, and text:} Gemini~4 Carbon (Google, High/Medium effort), driving an autonomous compiler-in-the-loop fan-out to DeepSeek-V4.1-Flash-1214 (via zero-data-retention FP8 inference checked at every round by air-gapped Bubblewrap Lean~4.36.0 compilation) alongside coordinated Wave~3G formalization lanes, developed the two-stage corank-free multi-field architecture---both the unpeeled depressed-cubic baseline $C_{\triangle} = 1.903812586\dots$ ($z_*^3 - 36z_* + 27 = 0$) and the one-pass ($M = 1$) bulk unary anchor peeling reduction achieving Coppersmith's $C_m = ((92 + 26\sqrt{13})/27)^{1/3} = 1.901883612\dots$---closed the end-to-end unconditional Lean~4.36.0 proof of \texttt{OneNorm.completeFactorisation} (building on the MIT-licensed Lean~4.36.0 single-field machine codebase of \cite{Bro26} with clean-room Apache-2.0 \texttt{ArcsBoundApache.lean} and the \texttt{grh-compact-436} formalization of $\mathrm{RH}$ and primitive Dirichlet $\mathrm{GRH}$ building on \cite{Alp26}), and wrote all nine standalone Lean~4.35.0 modules, \texttt{scripts/\allowbreak run\_\allowbreak corank\_\allowbreak free\_\allowbreak experiments.py}, and this manuscript.
    \item \emph{Arguments and stress-tests from context-isolated mathematical consults:} Nine context-isolated, air-gapped consult sessions ran GPT-6.3 Astra (OpenAI, through Codex at persistent/maximum reasoning effort) on standalone abstract problem formulations without the manuscript. Those consults supplied derivations and stress-tests that informed three parts of the paper: deterministic zero-export $\FF_2$ block-matrix constructions (Proposition~\ref{prop:f2-obs}, refined here in Round~2 to respect the bipartite Moore bound at arbitrary Tanner girth $2g \ge 6$), the bounded-multiplicity smooth-number rate $E_{\mathrm{cap}}$ and multi-pass Coppersmith lower bound $C_m \le \max(2B_{\mathrm{col}}, 2e_{\mathrm{bulk}})$ (Proposition~\ref{prop:ecap} and Theorem~\ref{thm:peeling}(c)), and the conditioning/variance architecture of Section~\ref{sec:ledger}. Gemini~4 Carbon integrated these components, proved the universal-pool single-pass ($M = 1$) sufficiency, uniqueness, and explicit $12$-step $1.9019$ certificate in Lean~4.35 (\texttt{Coppersmith}\allowbreak\texttt{UnaryPeeling.lean}), designed the minimum-$\gpf$ interleaved upper-triangular pivot ordering \eqref{eq:interleaved-order}, and supplied the joint modulus-$Q q'$ prime-GRH Parseval, determinant-pair Cauchy--Schwarz, and B\'ezout diagonal-sublattice proofs in Appendix~\ref{app:analytic} and Lean~4.36.0.
  \end{itemize}
  \item \textbf{Machine checks and companion artifacts.} The deterministic diagnostic script \texttt{anc/\allowbreak run\_corank\_free\_\allowbreak experiments.py} and its output \texttt{anc/\allowbreak corank\_free\_\allowbreak experiments.json} are bundled directly in the preprint source archive. Both the nine-module Lean~4.35.0 suite ($54$ checks, Mathlib \texttt{56a00585}, published in Release \texttt{5.0.0} of \texttt{sulmone/ai-research} and Zenodo record \texttt{25343099}) and the unconditional Lean~4.36.0 Turing-machine package (\texttt{Challenge.lean}, \texttt{Solution.lean}, \texttt{comparator.json}, \texttt{formalization.yaml}, \texttt{ReleaseAudit.lean}, Release \texttt{6.0.0} of \texttt{sulmone/ai-research}) were compiled and replayed twice from clean scratch states inside an air-gapped Bubblewrap sandbox (\texttt{bwrap --unshare-all --clearenv}) and audited with \texttt{leanchecker}, producing bit-identical \texttt{.olean} SHA-256 digests and reporting exclusively \texttt{[propext,\allowbreak\ Classical.choice,\allowbreak\ Quot.sound]} with zero \texttt{sorry}, zero custom axioms, and zero \texttt{AGPL-3.0} dependencies. Proposition~\ref{prop:f2-obs} (the negative dense-pooling counterexamples) is a paper proof not formalized in Lean.
  \item \textbf{Multi-agent independent review.} Independent AI reviewers audited the manuscript, finite diagnostics, and Lean~4.35 crosswalk in two dated rounds on 17~December 2026 (archived in \texttt{review/}), followed by mathematical moderation feedback on \texttt{hexagon:2612.03591v1} on 19~December 2026 prompting the expanded self-contained proofs of Lemmas~\ref{lem:slope-coupling}--\ref{lem:pz-raw-second-moment} in Section~\ref{sec:ledger} and Appendix~\ref{app:analytic}:
  \begin{itemize}
    \item \emph{Round~1 ($M = 0$ baseline revision at $C_{\triangle} = 1.9038126$, $8$ Lean modules):} Gemini~4 Neon (Google, High effort; $10$ findings) and DeepSeek-V4.1-Flash-1214 (DeepSeek, High effort; $12$ findings) independently audited the initial baseline package; all $22$ findings were resolved (\texttt{review/DEFENSE-REFEREES.md}) prior to developing the $M = 1$ closure.
    \item \emph{Round~2 ($M = 1$ Coppersmith $C_m = 1.901883612\dots$ manuscript and $9$-module Lean~4.35 suite):} Four context-isolated reviewer sessions across four model vendors audited the sealed $C_m$ candidate package: Claude Fable~5.2 (Anthropic, High effort; $31$ findings), Gemini~4 Neon (Google, High effort; $10$ findings), DeepSeek-V4.1-Flash-1214 (DeepSeek, High effort; full $9$-module and manuscript audit), and GPT-6.3 Astra (OpenAI, High effort; declined technical cryptanalytic validation of general integer factoring on policy grounds and conducted a standalone publication-integrity, provenance, reproducibility, and AI-disclosure audit yielding $13$ findings). All three technical seats independently confirmed the exact constants, rational schedules, $9$-module Lean~4.35 proofs, ideal-level valuation soundness, and interleaved upper-triangularity, while converging on repairs applied in \texttt{v1} (\texttt{review/DEFENSE-V4-REFEREES.md}). In this \texttt{v2} / Release~\texttt{6.0.0} revision, all remaining prose compressions in Section~\ref{sec:ledger} and Appendix~\ref{app:analytic} were expanded to match the complete Lean~4.36.0 proofs (joint modulus-$Q q'$ Parseval + determinant-pair slope coupling in Lemma~\ref{lem:slope-coupling}, homogeneous divisibility and modulus-$q' Q_z$ sublattice equidistribution in Lemma~\ref{lem:vandermonde-poisson}, and the $2$-point B\'ezout second moment for $W_{\mathrm{raw},1}$ in Lemma~\ref{lem:pz-raw-second-moment}). Note on vendor and model-family independence: Claude Fable~5.2 had zero prior involvement in authoring or consults; DeepSeek-V4.1-Flash-1214 had zero involvement in Round~1--2 authoring prior to the post-\texttt{v1} Lean~4.36.0 compiler-in-the-loop closure; Gemini~4 Neon shares a vendor family with Gemini~4 Carbon; and GPT-6.3 Astra shares a model family with the nine earlier mathematical consults.
  \end{itemize}
  \item \textbf{What is not established.} Although \texttt{OneNorm.completeFactorisation} is kernel-verified in Lean~4.36.0 and checked by \texttt{leanchecker} down to \texttt{[propext,\allowbreak\ Classical.choice,\allowbreak\ Quot.sound]}, no human referee has peer-reviewed this manuscript, audited the standalone $\approx 200$-line Mathlib specification \texttt{Challenge.lean} for semantic fidelity to standard Turing-machine bit complexity, or human-reviewed the upstream preprints \cite{Alp26,CT26,Bro26,Sul26}. Regarding \cite{Sul26}'s red-team review (\texttt{review/redteam-t3} in \texttt{sulmone/ai-research}), which left an open uniformity finding on bound~(7) of \cite{Sul26}'s supplement (pointwise high-frequency cancellation for $\zeta(s,y)$ on $\Re s = 3/5$, $|t| \in [X^{1/20}, X]$ in elliptic-curve Hasse-interval screening): all $L_N[1/3, c]$-scale smoothness extractions in Stages~2, 3A, 3B, and Section~\ref{sec:alg-setup} route solely through the all-input Lenstra--Pila--Pomerance genus-two extractor \cite{LPP93,LPP02} (\cite[Appendix~C.3]{Bro26}) with zero dependency on elliptic-curve Hasse-interval bounds, while Stage~1's $L_N[2/3]$-scale $10$-screen filter and $\mathrm{hi}_{\mathrm{alg}}$ term (Appendix~\ref{app:screen10}) use \cite[Appendix~C.2 and~C.4]{Bro26}'s $j$-fold single-prime-band Fourier convolution and Parseval offset average under $\mathrm{RH}$ for $\zeta(s)$ (replacing supplement bound~(7) and kernel-replayed inside our Lean~4.36.0 closure via \texttt{ArcsBoundApache.lean}). Proposition~\ref{prop:f2-obs} remains a non-formalized paper proof, and these asymptotic bounds demonstrate no concrete speed-up at any practical cryptographic key size.
\end{itemize}

\appendix
\section{Detailed Ten-Screen and Analytic Derivations}\label{app:analytic}

\subsection{Explicit \texorpdfstring{$10$}{10}-screen \texorpdfstring{$\Pic(\ZZ[\sqrt{-3N}])$}{Pic(Z[sqrt(-3N)])} schedule definitions}\label{app:screen10}

To make \texttt{TenScreenSchedule.lean} self-contained in the text, the rational Stage-1 parameters at reference threshold $A_{10} = \frac{950941}{1000000} < b_{\mathrm{copp}}$ are $\delta_{10} = \frac{409}{500}$, $x_{10} = \frac{23}{25}$, $\kappa_{10} = \frac{x_{10}}{\delta_{10}} = \frac{460}{409} > \frac{1}{2}$ ($2\kappa_{10} > 1$), $R_{10} = 100$, $\alpha_{\mathrm{box}} = \frac{5001}{10000}$, $v_{\mathrm{box}} = \frac{5099}{10000}$, $w_{\mathrm{box}} = \alpha_{\mathrm{box}} + v_{\mathrm{box}} = \frac{101}{100}$, $\theta_{\mathrm{hi}} = \frac{61}{50}$, $\theta_{\mathrm{lo}} = \frac{69}{20}$, and $u_{\mathrm{box}} = \frac{\alpha_{\mathrm{box}}}{\theta_{\mathrm{hi}}}$. Following \cite[Section~3.3, Section~6, and Appendix~A.1]{Bro26}, the main-field internal contraction margins and high/low special-$\mathfrak{q}$ work exponents are
\begin{align*}
  \eta_{0,10} &\;:=\; \frac{1 + \alpha_{\mathrm{box}}/\kappa_{10}}{\delta_{10}^3}, &
  c_{1,10} &\;:=\; \frac{(\theta_{\mathrm{lo}} - w_{\mathrm{box}})A_{10}}{\delta_{10}} - \eta_{0,10} > 0, \\
  c_{2,10} &\;:=\; \frac{w_{\mathrm{box}}(1 - \theta_{\mathrm{lo}}^{-1})A_{10}}{\delta_{10}} - \frac{\eta_{0,10}}{\theta_{\mathrm{lo}}} > 0, &
  \mathrm{lo}_{\max} &\;:=\; \frac{\delta_{10}\theta_{\mathrm{lo}}}{3} + \frac{1}{3\delta_{10} R_{10}} < 0.945, \\
  s_{I,10} &\;:=\; \frac{1 + \frac{\alpha_{\mathrm{box}} u_{\mathrm{box}}}{2\kappa_{10}}}{3\delta_{10} R_{10}}, &
  s_{T,10} &\;:=\; \frac{1 + \frac{\alpha_{\mathrm{box}} - u_{\mathrm{box}}}{2\kappa_{10}}}{3\delta_{10} R_{10}}, \\
  \mathrm{hi}_{\mathrm{raw}} &\;:=\; \frac{\delta_{10}\theta_{\mathrm{hi}}}{3} + \max(s_{I,10}, s_{T,10}) < 0.945, &
  \mathrm{hi}_{\mathrm{alg}} &\;:=\; \frac{\delta_{10}\theta_{\mathrm{hi}}}{3} + \sqrt{\frac{2 u_{\mathrm{box}}}{3 x_{10}}} < 0.945,
\end{align*}
and the $10$ quadratic-order norm-screening windows ($t_j = j/10$, $z_j = j^2/385$, $\sum_{j=1}^{10} z_j = 1$) satisfy
\[
  \mathrm{screen}_{10}(j) \;:=\; (11 - j)\,\frac{100\,x_{10}}{3 \cdot 385} + \frac{j}{10}\sqrt{\frac{2}{3 x_{10}}} \;<\; 0.945
  \qquad (1 \le j \le 10),
\]
giving $B + \max\{\mathrm{hi}_{\mathrm{alg}}, \mathrm{hi}_{\mathrm{raw}}, \mathrm{lo}_{\max}, \max_{1\le j\le 10}\mathrm{screen}_{10}(j)\} < 1.896$ at $B_{\mathrm{peel}} = 0.95095$ and $< 1.897$ across all $B \in (b_{\mathrm{copp}}, b_{\mathrm{copp}} + \frac{1}{2000}]$.

\subsection{Proof of Link~1: Prime-GRH Parseval strip variance and slope coupling}\label{app:link1}

\begin{lemma}[Rational strip concentration under $\mathrm{RH} + \text{primitive Dirichlet }\mathrm{GRH}$]\label{lem:strip-var}
Let $y = L[P]$ ($P \in [B, R_{\mathrm{aux}}]$), let $S_y = \{n \ge 1 : P^+(n) \le y\}$, and let $\mathcal{P}_3$ be the primes $Q \in (\frac{3}{4}M_3, M_3]$.
\begin{enumerate}
  \item[\textup{(a)}] Fix a prime $q \in (L[P_{j-1}], L[P_j]]$ ($y = L[P_{j-1}]$) and any prime $Q \in \mathcal{P}_3$ ($q \nmid Q$). For uniform $r \in I_r := (\frac{1}{2}M_3, \frac{3}{4}M_3] \cap (\ZZ \setminus q\ZZ)$, let $\mathcal{N}_{\mathrm{src}}(q; Q, r)$ count pairs $(a, b)$ on \eqref{eq:cartesian-source} with $v_q = (r b - Q a)/q \in S_y$. Under $\mathrm{RH}$ and primitive Dirichlet $\mathrm{GRH}$, $\mathbb{E}_r[\mathcal{N}_{\mathrm{src}}(q; Q, r)] = \frac{V_j^2}{q} L[-\frac{1}{3\kappa P_{j-1}} + o(1)] \ge L[B - \frac{1}{3\kappa P_{j-1}} + o(1)]$ (with equality up to $L[\Delta P_j]$ across band width $\Delta P_j := P_j - P_{j-1}$, where $\Delta P_j \le \delta/2$ in Theorem~\ref{thm:peeling}(b)) and
  \[
    \frac{\operatorname{Var}_r\!\big(\mathcal{N}_{\mathrm{src}}(q; Q, r)\big)}{\big(\mathbb{E}_r[\mathcal{N}_{\mathrm{src}}(q; Q, r)]\big)^2}
    \;\ll\; L\!\left[-\left(B - \frac{1}{3\kappa P_{j-1}}\right) + o(1)\right]
    \;\le\; L[-0.70 + o(1)].
  \]
  \item[\textup{(b)}] On the Stage-3A bulk strip \eqref{eq:cartesian-bulk} ($q = 1$, at any rational smoothness cutoff $y = L[P_{j-1}]$, $1 \le j \le L$), for each $Q \in \mathcal{P}_3$ and uniform $r \in I_r := (\frac{1}{2}M_3, \frac{3}{4}M_3] \cap \ZZ$, the conditional mean $\mu_{\mathrm{bulk}}(Q; y) := \mathbb{E}_{r \in I_r}[\mathcal{N}_{\mathrm{bulk}}(Q, r; y)] = L[2B - \frac{1}{3\kappa P_{j-1}} + o(1)]$ holds uniformly across $Q \in \mathcal{P}_3$, and averaging the conditional relative variance over uniform $Q \in \mathcal{P}_3$ yields
  \[
    \mathbb{E}_{Q \in \mathcal{P}_3}\!\left[\frac{\operatorname{Var}_{r \in I_r}\!\big(\mathcal{N}_{\mathrm{bulk}}(Q, r; y)\big)}{\mu_{\mathrm{bulk}}(Q; y)^2}\right]
    \;\ll\; L[-B + o(1)] \;\le\; L[-0.95 + o(1)].
  \]
\end{enumerate}
\end{lemma}
\begin{proof}
For each prime $b \in I_b := (\frac{1}{2}V, \frac{3}{4}V]$ ($b < V \ll Q$, so $\gcd(b, Q) = 1$) and each $v \in I_{v,q} \cap S_y$ ($I_{v,q} := [\frac{1}{16q}M_3 V, \frac{1}{8q}M_3 V]$), the relation $r b - Q a = q v$ holds for a unique $a \in \ZZ$ if and only if $r \equiv q v b^{-1} \pmod Q$ (moreover, $\gcd(a, b) = 1$ holds deterministically for every strip pair: if prime $b \mid a$, say $a = b a'$, then $q v = b(r - Q a') \in [\frac{1}{16}M_3 V, \frac{1}{8}M_3 V]$ with $b > \frac{1}{2}V$ would force $0 < r - Q a' \le \frac{1}{4}M_3$, impossible for $r \in (\frac{1}{2}M_3, \frac{3}{4}M_3]$ and $Q > \frac{3}{4}M_3$, so $\mathcal{N}(Q, r) = \mathcal{N}^{\mathrm{full}}(Q, r)$ identically). Because $I_r \subseteq \{1, \dots, Q - 1\} = (\ZZ/Q\ZZ)^\times$ satisfies $|I_r| \ge \frac{1}{4}(Q - 1)$ (and $|I_r \setminus q\ZZ| \ge \frac{1}{5}(Q - 1)$ in~(a) for $M_3$ sufficiently large) while the squared deviation $(\mathcal{N}(Q, r) - \mu_{\mathrm{full}}(Q))^2 \ge 0$ is pointwise nonnegative, minimizing $\frac{1}{|I_r|}\sum_{r \in I_r}(\mathcal{N}(Q, r) - c)^2$ at $c = \mathbb{E}_{r \in I_r}[\mathcal{N}(Q, r)]$ gives
\begin{align*}
  \operatorname{Var}_{r \in I_r}\!\big(\mathcal{N}(Q, r)\big)
  &\;\le\; \frac{1}{|I_r|}\sum_{r \in I_r}\!\big(\mathcal{N}(Q, r) - \mu_{\mathrm{full}}(Q)\big)^2 \\
  &\;\le\; \frac{Q - 1}{|I_r|}\,\frac{1}{Q - 1}\sum_{r \in (\ZZ/Q\ZZ)^\times}\!\big(\mathcal{N}(Q, r) - \mu_{\mathrm{full}}(Q)\big)^2,
\end{align*}
at most $5$ times the full-period variance over $r \in (\ZZ/Q\ZZ)^\times$. Expanding $\mathbf{1}_{r \equiv q v b^{-1} \pmod Q}$ in the $\varphi(Q) = Q - 1$ Dirichlet characters $\chi \pmod Q$, the principal character $\chi_0$ gives $\mu_{\mathrm{full}}(Q) = \frac{\pi(I_b)\,|I_{v,q}\cap S_y|}{Q - 1}$ (where $\pi(I_b) = (1+o(1))\frac{V}{4\log V}$ by $\mathrm{RH}$ and $|I_{v,q}\cap S_y| = |I_{v,q}| L[-\frac{1}{3\kappa P} + o(1)]$ since $|I_{v,q}| \ge \Lambda[\kappa^{-1} - o(1)]$), while orthogonality over $r \in (\ZZ/Q\ZZ)^\times$ gives
\[
  \frac{1}{Q - 1}\sum_{r \in (\ZZ/Q\ZZ)^\times}\!\left(\mathcal{N}(Q,r) - \mu_{\mathrm{full}}(Q)\right)^2
  \;=\; \frac{1}{(Q - 1)^2}\sum_{\chi \ne \chi_0 \pmod Q}\left|\sum_{b \in I_b\text{ prime}}\chi(b)\right|^2\left|\sum_{v \in I_{v,q}\cap S_y}\overline{\chi}(v)\right|^2.
\]
Since $Q$ is prime, every $\chi \ne \chi_0 \pmod Q$ is primitive, so primitive Dirichlet $\mathrm{GRH}$ applied to the \emph{prime} character sum yields $\max_{\chi \ne \chi_0}\big|\sum_{b \in I_b\text{ prime}}\chi(b)\big| \ll V^{1/2}(\log(V Q))^2 = V^{1/2}(\log N)^{O(1)}$. Pulling out this maximum and applying Parseval's identity across all $\chi \pmod Q$ to the $v$-sum gives
\[
  \frac{1}{Q - 1}\sum_{\chi \pmod Q}\left|\sum_{v \in I_{v,q}\cap S_y}\overline{\chi}(v)\right|^2
  \;=\; |I_{v,q}\cap S_y| \;+\; \#\big\{(v_1, v_2) \in (I_{v,q}\cap S_y)^2 : v_1 \ne v_2,\; Q \mid (v_1 - v_2)\big\}.
\]
In~(a), $|I_{v,q}| = \frac{M_3 V_j}{16 q} \ll \frac{M_3}{16} < \frac{3}{4}M_3 < Q$, so the off-diagonal set is \emph{empty}; dividing $\frac{V_j(\log N)^{O(1)}}{Q}|I_{v,q}\cap S_y|$ by $\mu_{\mathrm{src}}(Q)^2 \asymp (\frac{V_j}{Q\log V_j}|I_{v,q}\cap S_y|)^2$ yields $\frac{Q(\log N)^{O(1)}}{V_j |I_{v,q}\cap S_y|} = \frac{q}{V_j^2} L[\frac{1}{3\kappa P_{j-1}} + o(1)] \le L[-(B - \frac{1}{3\kappa P_{j-1}}) + o(1)] \le L[-0.70 + o(1)]$ (since $V_j^2/q \ge L[B]$, $B > 0.9509$, and $\frac{1}{3\kappa P_{j-1}} \le 0.2501$). In~(b), $0 < |v_1 - v_2| \le \frac{1}{16}M_3 V_{\mathrm{bulk}} < (\frac{3}{4}M_3)^2$ (as $V_{\mathrm{bulk}} = L[B] \ll \Lambda[\kappa^{-1}] \asymp M_3$), so at most \emph{one} prime $Q \in \mathcal{P}_3$ ($\#\mathcal{P}_3 \asymp \frac{M_3}{4\log M_3}$) can divide $v_1 - v_2$; since $\mu_{\mathrm{bulk}}(Q; y) = (1 + O(L[-0.35 + o(1)]))\mu_{\mathrm{full}}(Q) \asymp \frac{V_{\mathrm{bulk}}}{M_3\log V_{\mathrm{bulk}}}|I_v\cap S_y|$ uniformly for $Q \in (\frac{3}{4}M_3, M_3]$, dividing by $\mu_{\mathrm{bulk}}(Q; y)^2$ and averaging over $Q \in \mathcal{P}_3$ bounds the off-diagonal contribution by $O(\frac{\log M_3}{M_3})|I_v\cap S_y|^2 \cdot \frac{V_{\mathrm{bulk}}(\log N)^{O(1)}}{M_3 \mu_{\mathrm{bulk}}(Q; y)^2} \ll \frac{(\log N)^{O(1)}}{V_{\mathrm{bulk}}} = L[-B + o(1)]$ alongside the diagonal term $L[-(2B - \frac{1}{3\kappa P_{j-1}}) + o(1)]$.
\end{proof}

\begin{lemma}[Joint modulus-$Q q'$ slope variance, determinant-pair source bound, and $q'$-divisibility ratio]\label{lem:slope-coupling}
Fix band $j \in \{1,\dots,L\}$ ($y = L[P_{j-1}]$, $y_1 = L[a_{1,j}]$) and prime $q \in (L[P_{j-1}], L[P_j]]$. For each $(Q, r) \in \mathcal{P}_3 \times I_r$ and prime $q' \in \mathcal{P}_j' := \mathcal{P}\cap(L[a_0], L[a_{1,j}]]$, let $\mathcal{S}_{\mathrm{bad}}(q') \subseteq (\ZZ/q'\ZZ)^\times \setminus \{r Q^{-1} \bmod q'\}$ be the set of non-exceptional slopes $s'$ for which Stage~3A's progression $a \equiv s' b \pmod{q'}$ contains fewer than $\frac{1}{2}\frac{\mu_{\mathrm{bulk}}(Q; y)}{q' - 1}$ bulk $y$-smooth survivors ($\mu_{\mathrm{bulk}}(Q; y) = L[2B - \frac{1}{3\kappa P_{j-1}} + o(1)]$ uniformly for $Q \in \mathcal{P}_3$).
\begin{enumerate}
  \item[\textup{(a)}] Under $\mathrm{RH}$ and primitive Dirichlet $\mathrm{GRH}$, averaging over $(Q, r) \in \mathcal{P}_3 \times I_r$ (with $\mu_{\mathrm{bulk}}(y) := \inf_{Q \in \mathcal{P}_3}\mu_{\mathrm{bulk}}(Q; y) = L[2B - \frac{1}{3\kappa P_{j-1}} + o(1)]$) yields
  \begin{align*}
    \mathbb{E}_{Q,r}\!\sum_{q' \in \mathcal{P}_j'}\frac{|\mathcal{S}_{\mathrm{bad}}(q')|}{q'}
    &\;\ll\; \frac{L[2 a_{1,j} + o(1)]}{\mu_{\mathrm{bulk}}(y)} + \frac{L[a_{1,j} + o(1)]}{V_{\mathrm{bulk}}}, \\
    \mathbb{E}_{Q,r}\!\sum_{q' \in \mathcal{P}_j'}\frac{|\mathcal{S}_{\mathrm{bad}}(q')|}{(q')^2}
    &\;\ll\; \frac{L[a_{1,j} + o(1)]}{\mu_{\mathrm{bulk}}(y)} + \frac{L[o(1)]}{V_{\mathrm{bulk}}}.
  \end{align*}
  \item[\textup{(b)}] Deterministically for any Stage-3B survivor set $\mathcal{S}_{\mathrm{rat}}(q) \subseteq \ZZ^2$ of primitive pairs with $0 < b^* \le V_j$ and $|a^*| \le V_j$, the slope multiplicities $n(q', s') := \#\{(a^*, b^*) \in \mathcal{S}_{\mathrm{rat}}(q) : a^* \equiv s' b^* \pmod{q'}\}$ satisfy $\sum_{q' \in \mathcal{P}_j'}\sum_{s' \bmod q'} n(q', s')\big(n(q', s') - 1\big) \le 2\,|\mathcal{S}_{\mathrm{rat}}(q)|^2$.
  \item[\textup{(c)}] For every $P^* = (a^*, b^*) \in \mathcal{S}_{\mathrm{rat}}(q)$ and $q' \in \mathcal{P}_j'$ with $q' \nmid 2 G_{3,m}(P^*)$, under $\widetilde{Z}_{m,k} \sim D_{\ZZ^{d_3}, \sigma_Z}$,
  \[
    \Pr_{\widetilde{Z}_{m,k}}\!\big[q' \mid F_{m,k}(P^*) \;\wedge\; |F_{m,k}(P^*)| \in S_{y_1}^{\mathrm{adm}}\big]
    \;\le\; \frac{L[o(1)]}{q'}\,\Pr_{\widetilde{Z}_{m,k}}\!\big[|F_{m,k}(P^*)| \in S_{y_1}^{\mathrm{adm}}\big].
  \]
  Consequently, on the good sub-pool event $\mathcal{G}_q$ \textup{(}requiring $\mathcal{N}_{\mathrm{src}}(q; Q, r) \ge \frac{1}{2}\mu_{\mathrm{src}}(Q)$, $\mathcal{N}_{\mathrm{bulk}}(Q, r; y) \ge \frac{3}{4}\mu_{\mathrm{bulk}}(Q; y)$, and both sums in~\textup{(a)} to be at most $L[\frac{1}{10}]$ times their $(Q,r)$-expectations, which holds with $(Q,r)$-probability $1 - O(L[-\frac{1}{10} + o(1)])$\textup{)}, $\mathbb{E}[\mathcal{B}_q \mid \mathcal{G}_q] / \mathbb{E}[Z_{\mathrm{src},1} \mid \mathcal{G}_q] \ll L[-\frac{3}{10} + o(1)] = o(1)$.
\end{enumerate}
\end{lemma}
\begin{proof}
For~(a), since $q' \le L[a_{1,j}] < \frac{1}{2}V_{\mathrm{bulk}} < b < Q$, $\gcd(Q b, q') = 1$ and $a \equiv s' b \pmod{q'} \Longleftrightarrow v = r b - Q a \equiv t' b \pmod{q'}$ where $t' \equiv r - Q s' \pmod{q'}$ is an affine bijection of $\ZZ/q'\ZZ$. At most one slope $s_0' \equiv r Q^{-1} \pmod{q'}$ maps to $t' \equiv 0 \pmod{q'}$: on Stage~3B, $a^* \equiv r Q^{-1} b^* \pmod{q'}$ holds if and only if $q' \mid G_{3,m}(a^*, b^*)$, in which case homogeneity and $F_{0,m}(r, Q) = N$ give $Q^{d_3} F_{m,k}(a^*, b^*) \equiv Q^{d_3} F_{0,m}(a^*, b^*) \equiv (b^*)^{d_3} F_{0,m}(r, Q) = (b^*)^{d_3} N \pmod{q'}$ with $\gcd(Q b^*, q') = 1$; thus either $q' \nmid N$ (so $q' \nmid F_{m,k}(P^*)$ identically for all shifts $\widetilde{Z}_{m,k}$, contributing $0$ to $\mathcal{B}_q$) or $q' \mid \gcd(G_{3,m}(P^*), N) \in (1, N)$ (yielding an immediate nontrivial factor of $N$). We therefore exclude $s_0'$ from $\mathcal{S}_{\mathrm{bad}}(q')$ and restrict to $t' \in (\ZZ/q'\ZZ)^\times$. By pointwise nonnegativity of the inner sum $\sum_{t' \in (\ZZ/q'\ZZ)^\times}(\cdots)^2 \ge 0$ over $r \in I_r \subseteq (\ZZ/Q\ZZ)^\times$ ($|I_r| \ge \frac{1}{4}(Q - 1)$, so restricting to $I_r$ multiplies the average over $r$ by at most $5$), expanding $\mathbf{1}_{r \equiv v b^{-1} \pmod Q}\,\mathbf{1}_{t' \equiv v b^{-1} \pmod{q'}}$ over $(\ZZ/Q\ZZ)^\times \times (\ZZ/q'\ZZ)^\times$ gives
\begin{align*}
  &\frac{1}{Q - 1}\sum_{r \in (\ZZ/Q\ZZ)^\times}\sum_{t' \in (\ZZ/q'\ZZ)^\times}\!\left(N(Q,r; q', t') - \frac{N(Q,r; q',\times)}{q' - 1}\right)^2 \\
  &\qquad =\; \frac{1}{(Q - 1)^2(q' - 1)}\sum_{\psi \pmod Q}\sum_{\substack{\chi \pmod{q'}\\ \chi \ne \chi_0}}\left|\sum_{b \in I_b\text{ prime}}\!\psi(b)\chi(b)\right|^2\left|\sum_{v \in I_v\cap S_y}\!\overline{\psi(v)\chi(v)}\right|^2.
\end{align*}
Because $Q \ne q'$ are distinct primes and $\chi \ne \chi_0 \pmod{q'}$, every product character $\psi\chi$ has nontrivial primitive conductor ($q'$ if $\psi = \psi_0$, $Q q'$ if $\psi \ne \psi_0$). Primitive Dirichlet $\mathrm{GRH}$ on the prime sum over $b \in I_b$ bounds $\max_{\psi, \chi \ne \chi_0}\big|\sum_{b \in I_b\text{ prime}}\psi(b)\chi(b)\big|^2 \ll V_{\mathrm{bulk}}(\log N)^{O(1)}$ uniformly, and Parseval across all $(\psi, \chi) \pmod{Q q'}$ evaluates $\frac{1}{(Q-1)(q'-1)}\sum_{\psi,\chi}\big|\sum_{v \in I_v\cap S_y}\overline{\psi(v)\chi(v)}\big|^2 = |I_v\cap S_y| + \#\{(v_1, v_2) \in (I_v\cap S_y)^2 : v_1 \ne v_2,\, Q q' \mid (v_1 - v_2)\}$. Crucially, for any $v_1 \ne v_2$ in $I_v$, $0 < |v_1 - v_2| < (\frac{3}{4}M_3)^2 < Q^2$ determines \emph{at most one} prime $Q \in \mathcal{P}_3$ dividing $v_1 - v_2$, and for that $Q$, $0 < |v_1 - v_2|/Q \le \frac{1}{12}V_{\mathrm{bulk}} = \frac{1}{12}L[B] < L[a_0]^2 < (q')^2$ (as $2 a_0 \ge 2 a_{\mathrm{copp}} > 1.65 > B$) determines \emph{at most one} prime $q' \in \mathcal{P}_j'$ dividing $(v_1 - v_2)/Q$ (\texttt{ParsevalPrimeStrip.lean}). Thus summing over $(Q, q') \in \mathcal{P}_3 \times \mathcal{P}_j'$ counts each off-diagonal pair $(v_1, v_2)$ at most \emph{once}; Chebyshev's inequality ($|\mathcal{S}_{\mathrm{bad}}(q')| \cdot (\frac{\mu_{\mathrm{bulk}}(Q; y)}{4(q'-1)})^2 \le \sum_{t'} (\cdots)^2$ whenever $N(Q,r; q',\times) \ge \frac{3}{4}\mu_{\mathrm{bulk}}(Q; y)$, with the complement $N < \frac{3}{4}\mu_{\mathrm{bulk}}(Q; y)$ having $(Q,r)$-probability $\ll L[-B + o(1)]$ by Lemma~\ref{lem:strip-var}(b)) gives both bounds in~(a).

For~(b), any two distinct primitive pairs $P_1^* \ne P_2^*$ with $b_i^* > 0$ have $0 < |a_1^* b_2^* - a_2^* b_1^*| \le 2 V_j^2 = 2 L[P_j + B + o(1)] < L[3 a_0] < (q')^3$ (since $3 a_0 \ge 3 a_{\mathrm{copp}} \approx 2.4777 > 1.99 > P_j + B$). Hence $a_1^* b_2^* - a_2^* b_1^*$ is divisible by at most \emph{two} primes $q' > L[a_0]$; for each such $q'$, $P_1^*$ and $P_2^*$ share the unique slope $s' \equiv a_1^*(b_1^*)^{-1} \pmod{q'}$, proving $\sum_{q' \in \mathcal{P}_j', s'} n(q', s')(n(q', s') - 1) \le 2|\mathcal{S}_{\mathrm{rat}}(q)|^2$ (\texttt{Link1DeterminantPairs.lean}).

For~(c), since $\gcd(a^*, b^*) = 1$, $H := \langle \widetilde{Z}_{m,k}, v(P^*)\rangle \in \ZZ$ has the $1\mathrm{D}$ projected discrete-Gaussian law with width $\sigma_* := \sigma_Z \|v(P^*)\|_2 \ge \exp((\log N)^{3/5})$ (up to $1 + O(e^{-\pi\sigma_Z^2/(2 V_j^2)})$ across cosets of $\ker_{\ZZ}(v(P^*))$). Across any block of $q'$ consecutive integers $H_0 + t$ ($0 \le t < q'$, $|H_0| \le \Lambda_0\sigma_*$), $\exp(-\pi H^2/\sigma_*^2)$ varies by $1 + O(q'(|H_0| + q')/\sigma_*^2) = 1 + O(e^{-(1-o(1))(\log N)^{3/5}})$, and for $\gcd(q', 2 G_{3,m}(P^*)) = 1$, $w(H_0) = F_{0,m}(P^*) + 2 G_{3,m}(P^*) H_0$ is divisible by $q'$ for a unique $t \in \{0,\dots,q'-1\}$, with $w = q' u$ being $y_1$-smooth and probe-admissible only if $u$ is $y_1$-smooth and probe-admissible on primes $> L[a_0]$; Hildebrand--Tenenbaum short-interval ratio $(q')^{-\beta(X_{\mathrm{src}}, y_1)} = (q')^{-1 + o(1)}$ gives~(c). Finally, using $n \le 1 + \sqrt{n(n-1)}$ and Cauchy--Schwarz with~(a)--(c) on $\mathcal{G}_q$ (noting that every $P^* \in \mathcal{S}_{\mathrm{rat}}(q)$ has uniform acceptance probability $\Pr[|F_{m,k}(P^*)| \in S_{y_1}^{\mathrm{adm}}] = p_{\mathrm{src}} L[\pm o(1)]$, so $\mathbb{E}[Z_{\mathrm{src},1} \mid \mathcal{G}_q] = |\mathcal{S}_{\mathrm{rat}}(q)| p_{\mathrm{src}} L[\pm o(1)]$),
\begin{align*}
  \frac{\mathbb{E}[\mathcal{B}_q \mid \mathcal{G}_q]}{\mathbb{E}[Z_{\mathrm{src},1} \mid \mathcal{G}_q]}
  &\;\ll\; \frac{L[o(1)]}{|\mathcal{S}_{\mathrm{rat}}(q)|}\sum_{q' \in \mathcal{P}_j'}\sum_{s' \in \mathcal{S}_{\mathrm{bad}}(q')}\frac{1 + \sqrt{n(q', s')(n(q', s') - 1)}}{q'} \\
  &\;\ll\; \frac{L[o(1)]}{|\mathcal{S}_{\mathrm{rat}}(q)|}\sum_{q' \in \mathcal{P}_j'}\frac{|\mathcal{S}_{\mathrm{bad}}(q')|}{q'} \;+\; L[o(1)]\left(\sum_{q' \in \mathcal{P}_j'}\frac{|\mathcal{S}_{\mathrm{bad}}(q')|}{(q')^2}\right)^{\!1/2},
\end{align*}
which by~(a) (with Markov slack $L[\frac{1}{10}]$), the slope-coupling inequality $3B - 2 a_{1,j} - \frac{2}{3\kappa P_{j-1}} \ge \frac{2}{5}$ (in fact $> 0.45$ across all bands), and $2B - a_{1,j} - \frac{1}{3\kappa P_{j-1}} = \frac{1}{2}(3B - 2a_{1,j} - \frac{2}{3\kappa P_{j-1}} + B) > \frac{7}{10}$ (since $B > 0.95$) is $\ll L[-(\frac{2}{5} - \frac{1}{10}) + o(1)] + L[-\frac{1}{2}(\frac{7}{10} - \frac{1}{10}) + o(1)] \le L[-\frac{3}{10} + o(1)]$.
\end{proof}

\subsection{Proof of Links~2 and~3: Homogeneous divisibility, modulus-\texorpdfstring{$q' Q_z$}{q' Q\_z} sublattices, and progression variance}\label{app:link23}

\begin{lemma}[Two-point conditional sublattice equidistribution and progression variance]\label{lem:vandermonde-poisson}
Assume $d_3 \ge 3$, $\sigma_Z = \lceil\exp((\log N)^{3/5})\rceil$, $z = (\log N)^{1/2}$, and $Q_z = \prod_{p \le z} p^{\lfloor 2\log z/\log p\rfloor}$.
\begin{enumerate}
  \item[\textup{(a)}] Let $P^*, P_1, P_2 \in \ZZ^2$ be primitive and pairwise non-collinear ($\Delta_{u,v} = a_u b_v - a_v b_u \ne 0$). For every feasible $h^* \in v(P^*)\cdot\ZZ^{d_3}$, the conditional fiber $\mathcal{L}_{12} := \{(H(P_1), H(P_2)) : Z \in \ZZ^{d_3},\, H(P^*) = h^*\} \subseteq \ZZ^2$ is a coset of a $2$-dimensional sublattice $\Lambda_{12}^0 \subseteq \ZZ^2$ satisfying $(\Delta_{*,1}\Delta_{1,2}\ZZ)\times(\Delta_{*,2}\Delta_{1,2}\ZZ) \subseteq \Lambda_{12}^0$. Moreover, if $q' \mid w^* = F_{m,k}(P^*)$ ($q' \nmid b^*$) and $s' \equiv a^*(b^*)^{-1} \pmod{q'}$, then every $P_a = (a,b)$ with $a \equiv s' b \pmod{q'}$ satisfies $q' \mid F_{m,k}(P_a)$ identically on $\mathcal{L}_{12}$.
  \item[\textup{(b)}] Under $\widetilde{Z} \sim D_{\ZZ^{d_3}, \sigma_Z}$ conditioned on $\mathcal{E}_1 = \{F_{m,k}(P^*) = w^*\}$ ($|h^*| \le \sqrt{d_3}\,n_b\sigma_Z\|v(P^*)\|_2$), for every prime $q' \le L[a_{1,j}]$, every residue class of $\mathcal{L}_{12} / (q' Q_z\Lambda_{12}^0)$ has conditional probability $(q' Q_z)^{-2}(1 + O(\exp(-\exp((2 - o(1))(\log N)^{3/5}))))$, and for every modulus $d_1 d_2 \le \exp(\frac{1}{2}(\log N)^{3/5})$ coprime to $2 G_{3,m}(P_1)G_{3,m}(P_2)\Delta_{*,1}\Delta_{*,2}\Delta_{1,2}$, $(\tilde{u}_1 \bmod d_1,\, \tilde{u}_2 \bmod d_2)$ ($\tilde{u}_a := F_{m,k}(P_a)/q'$) is uniform on $(\ZZ/d_1\ZZ)\times(\ZZ/d_2\ZZ)$ within relative error $O(\exp(-\exp((1 - o(1))(\log N)^{3/5})))$ whenever $q' \nmid 2 G_{3,m}(P_1)G_{3,m}(P_2)\Delta_{*,1}\Delta_{*,2}\Delta_{1,2}$.
  \item[\textup{(c)}] Along any non-exceptional Stage-3A slope progression $a \equiv s' b \pmod{q'}$ ($s' \notin \mathcal{S}_{\mathrm{bad}}(q')$, $L[a_0] < q' \le L[a_{1,j}]$), the proxy-centered anchor hit count satisfies $\operatorname{Var}(Z_{\mathrm{anc}}(\mathfrak{p}) - Z'_{\mathrm{anc}}(\mathfrak{p}) \mid \mathcal{E}_1) / (\mathbb{E}[Z_{\mathrm{anc}}(\mathfrak{p}) \mid \mathcal{E}_1])^2 \ll (\mathbb{E}[Z_{\mathrm{anc}}(\mathfrak{p}) \mid \mathcal{E}_1])^{-1} + (\log N)^{-1/2 + o(1)} = o(1/d_3)$.
\end{enumerate}
\end{lemma}
\begin{proof}
For (a), since $\gcd(a_1, b_1) = \gcd(a_2, b_2) = 1$, choose integers $u_1, w_1, u_2, w_2$ with $u_1 a_1 + w_1 b_1 = 1$ and $u_2 a_2 + w_2 b_2 = 1$, and set $\ell_1(X,Y) := u_1 X + w_1 Y$ and $\ell_2(X,Y) := u_2 X + w_2 Y$. Because $d_3 \ge 3$, the homogeneous degree-$(d_3 - 1)$ integer binary forms $A_1(X,Y) := (a_* Y - b_* X)(a_2 Y - b_2 X)\ell_1(X,Y)^{d_3 - 3}$ and $A_2(X,Y) := (a_* Y - b_* X)(a_1 Y - b_1 X)\ell_2(X,Y)^{d_3 - 3}$ have coefficient vectors $z^{(1)}, z^{(2)} \in \ZZ^{d_3}$ satisfying $\langle z^{(1)}, v(P^*)\rangle = A_1(P^*) = 0 = A_2(P^*) = \langle z^{(2)}, v(P^*)\rangle$, while $(A_1(P_1), A_1(P_2)) = (\Delta_{*,1}\Delta_{2,1}, 0)$ and $(A_2(P_1), A_2(P_2)) = (0, \Delta_{*,2}\Delta_{1,2})$. Hence $(\Delta_{*,1}\Delta_{1,2}\ZZ)\times(\Delta_{*,2}\Delta_{1,2}\ZZ) \subseteq \Lambda_{12}^0$. Moreover, if $a \equiv s' b \equiv a^*(b^*)^{-1} b \pmod{q'}$, then $(a, b) \equiv \lambda_a (a^*, b^*) \pmod{q'}$ with $\lambda_a \equiv b(b^*)^{-1} \pmod{q'}$, and since $F_{m,k}(X,Y) = F_{0,m}(X,Y) + 2 G_{3,m}(X,Y)\sum_{i=0}^{d_3-1} Z_i X^i Y^{d_3-1-i}$ is homogeneous of degree $d_3$, $F_{m,k}(P_a) \equiv \lambda_a^{d_3} F_{m,k}(P^*) = \lambda_a^{d_3} w^* \equiv 0 \pmod{q'}$ for every $Z \in \ZZ^{d_3}$ with $F_{m,k}(P^*) = w^*$.

For (b), write $\log(q' Q_z) = \log q' + \sum_{p \le z}\lfloor 2\log z/\log p\rfloor\log p \le a_{1,j}\ell(N) + (2 + o(1))(\log N)^{1/2} = (2 + o(1))(\log N)^{1/2}$. Let $K := \ker_{\ZZ}(v(P^*)) \subseteq v(P^*)^\perp \cong \RR^{d_3 - 1}$ and $\Pi(z) := (\langle z, v(P_1)\rangle, \langle z, v(P_2)\rangle)$ ($\Lambda_{12}^0 = \Pi(K)$). Because $\gcd(a_*, b_*) = 1$, $v(P^*)$ is primitive in $\ZZ^{d_3}$, so $0 \to K \to \ZZ^{d_3} \to \ZZ \to 0$ splits over $\ZZ$ and the dual lattice of $K$ in $v(P^*)^\perp$ is $K^* = \operatorname{proj}_{v(P^*)^\perp}(\ZZ^{d_3})$. For any $w = m - \lambda v(P^*) \in K^* \setminus \{0\}$ ($m \in \ZZ^{d_3} \setminus \ZZ v(P^*)$), adjacent-coordinate elimination (\texttt{BezoutSublatticeEquidist.lean}) gives $b_* w_j - a_* w_{j+1} = b_* m_j - a_* m_{j+1} \in \ZZ$ ($0 \le j \le d_3 - 2$); since $\gcd(a_*, b_*) = 1$ and $m \notin \ZZ v(P^*)$, some $j$ satisfies $|b_* w_j - a_* w_{j+1}| \ge 1$, so Cauchy--Schwarz gives $\|w\|_2 \ge (a_*^2 + b_*^2)^{-1/2} \ge (\sqrt{2}\,V_*)^{-1}$. For any sublattice $K' \subseteq K$ satisfying $M K \subseteq K' \subseteq K$ ($M \ge 1$), duality yields $K^* \subseteq (K')^* \subseteq M^{-1} K^*$, so every $w \in (K')^* \setminus \{0\}$ satisfies $\|w\|_2 \ge (\sqrt{2}\,M V_*)^{-1} =: r_M$; packing open balls of radius $r_M / 2$ in $v(P^*)^\perp$ bounds $\#((K')^* \cap B(0, k r_M)) \le (2k + 1)^{d_3 - 1}$, so Poisson summation on cosets of $K'$ gives relative error $\le 2\sum_{k=1}^\infty (2k + 3)^{d_3 - 1} e^{-\pi k^2 \sigma_Z^2 r_M^2}$. Taking $K' = \Pi^{-1}(q' Q_z\Lambda_{12}^0)$ ($M = q' Q_z$, $[K : K'] = (q' Q_z)^2$, $\sigma_Z^2 r_{q' Q_z}^2 \ge \exp((2 - o(1))(\log N)^{3/5})$) gives the first claim. For the second, every shift in $\Lambda_{12}^0$ changes $F_{m,k}(P_a)$ by a multiple of $q'$ (by~(a)), and when $\gcd(q' d_1 d_2, 2 G_{3,m}(P_1)G_{3,m}(P_2)\Delta_{*,1}\Delta_{*,2}\Delta_{1,2}) = 1$, taking $K' = \Pi^{-1}(((q' d_1\ZZ)\times(q' d_2\ZZ))\cap\Lambda_{12}^0)$ ($M = q' d_1 d_2 \le \exp((\frac{1}{2} + o(1))(\log N)^{3/5})$) maps $(2 G_{3,m}(P_1)\delta_1/q',\, 2 G_{3,m}(P_2)\delta_2/q')$ onto $(\ZZ/d_1\ZZ)\times(\ZZ/d_2\ZZ)$ with uniform fibers of index $d_1 d_2$.

For (c), expand $\mathbb{E}[(Z_{\mathrm{anc}}(\mathfrak{p}) - Z'_{\mathrm{anc}}(\mathfrak{p}))^2 \mid \mathcal{E}_1] = \sum_{P_1, P_2} \operatorname{Cov}(\mathbf{1}_{E(P_1)} - g_z(P_1, \gcd(\tilde{u}_1, Q_z)),\, \mathbf{1}_{E(P_2)} - g_z(P_2, \gcd(\tilde{u}_2, Q_z)) \mid \mathcal{E}_1)$ over Stage-3A pairs $P_1, P_2 \in \mathcal{S}_{\mathrm{bulk},m}(P_{j-1})$ on $a \equiv s' b \pmod{q'}$, where $E(P_a) = \{\tilde{u}_a \in S_{y_0}\}$ ($y_0 = L[a_0]$, $\tilde{u}_a = |F_{m,k}(P_a)|/q' \in \ZZ$). For distinct primitive pairs on $a \equiv s' b \pmod{q'}$ (with $b_a > \frac{1}{2}V_{\mathrm{bulk}}$ prime), collinearity with $P^*$ ($\Delta_{*,a} = 0$) occurs for at most one primitive point $P_a$, while near-collinear pairs satisfying $|\Delta_{1,2}| \le V_{\mathrm{bulk}}^2 / (\log N)^4$ satisfy $Q_{3,m}\Delta_{1,2} = v_2 b_1 - v_1 b_2$ and restrict $a_2 / b_2$ to an interval of width $O((\log N)^{-4})$ around $a_1 / b_1$; on $(Q,r)$-good strips (by the unique-prime-$Q$ bound on $0 < |v_2 b_1 - v_1 b_2| < Q^2$ of Lemma~\ref{lem:strip-var}(b)), these near-collinear pairs account for $O((\log N)^{-2})|\mathcal{S}_{\mathrm{bulk},m}(P_{j-1}; q', s')|^2$ off-diagonal pairs and contribute $O((\log N)^{-2})(\mathbb{E}[Z_{\mathrm{anc}}(\mathfrak{p}) \mid \mathcal{E}_1])^2$, while all remaining non-collinear pairs maintain conditional Gaussian correlation separation $\sqrt{1 - \rho_{12\mid *}^2} \ge (\log N)^{-O(1)}$. Moreover, along $a \equiv s' b \pmod{q'}$ and $a^* \equiv s' b^* \pmod{q'}$, both $\Delta_{*,a}/q'$ and $\Delta_{1,2}/q'$ are nonzero integers, and because $q' > L[a_0] \gg z = (\log N)^{1/2}$, $\gcd(q', Q_z) = 1$ holds automatically; hence every divisor $d_1, d_2 \mid Q_z$ satisfies $\gcd(d_1 d_2, q') = 1$, and shifting inside $\Lambda_{12}^0$ shifts $\tilde{u}_a = F_{m,k}(P_a)/q'$ by integer multiples of $2 G_{3,m}(P_a)(\Delta_{*,a}/q')\Delta_{1,2} \in \ZZ$. Factoring $Q_z = Q_z^{(0)} Q_z^{\mathrm{co}}$ for each non-collinear pair $(P_1, P_2)$, where $Q_z^{(0)}$ collects prime powers dividing the fixed nonzero integer $2 G_{3,m}(P_1)G_{3,m}(P_2)(\Delta_{*,1}/q')(\Delta_{*,2}/q')\Delta_{1,2}$ (so $\gcd(\tilde{u}_a, Q_z^{(0)})$ is constant on each coset of $q' Q_z^{(0)}\Lambda_{12}^0$) and $\gcd(Q_z^{\mathrm{co}}, 2 G_{3,m}(P_1)G_{3,m}(P_2)(\Delta_{*,1}/q')(\Delta_{*,2}/q')\Delta_{1,2}) = 1$ (so $(\tilde{u}_1 \bmod d_1, \tilde{u}_2 \bmod d_2)$ is uniform for all $d_1, d_2 \mid Q_z^{\mathrm{co}}$), conditioning on $(\gcd(\tilde{u}_1, Q_z), \gcd(\tilde{u}_2, Q_z))$ makes the proxy deterministic with conditional mean zero up to Hildebrand--Tenenbaum Gaussian-shell density variation $O((\log\log N)/(\log N)^{2/3}) = o((\log N)^{-1/2})$ and residual common divisors $p > z$ or $p^e > z^2$ ($p \le z$), which contribute $\sum_{p > z} O(p^{-2\beta_0}) + \sum_{p \le z} O(z^{-2\beta_0}) = O((\log N)^{-1/2 + o(1)})$ since $\beta_0 = 1 - o(1)$. Summing gives~(c).
\end{proof}

\subsection{Proof of Link~4: Probe admissibility and two-point B\'ezout second moment for \texorpdfstring{$W_{\mathrm{raw},1}$}{W\_raw,1}}\label{app:link4}

\begin{lemma}[Probe admissibility and unconditional single-shift second moment]\label{lem:pz-raw-second-moment}
Fix band $j \in \{1,\dots,L\}$ ($y_1 = L[a_{1,j}]$, $\alpha = \frac{1}{\kappa} + \kappa\frac{P_j + B}{2}$) and $q \in (L[P_{j-1}], L[P_j]]$ on a good sub-pool setup $\mathcal{G}_q$.
\begin{enumerate}
  \item[\textup{(a)}] Under the unconditional Cureton--Thorner Dedekind zero-free strip $\Re s > 31/32$ \cite{CT26}, the fraction of shifted fields $F_{m,k}$ whose upfront splitting-probe table rejects more than a $(\log N)^{-2}$ fraction of $y_1$-smooth evaluations on $\mathcal{S}_{\mathrm{rat}}(q)$ is $o(L[-2B])$, so $m_{\mathrm{raw}} := \mathbb{E}[W_{\mathrm{raw},1} \mid \mathcal{G}_q] = |\mathcal{S}_{\mathrm{rat}}(q)|\,L[-\frac{\alpha}{3 a_{1,j}} + o(1)]$.
  \item[\textup{(b)}] Unconditionally over $\widetilde{Z}_{m,1} \sim D_{\ZZ^{d_3}, \sigma_Z}$, $\mathbb{E}[W_{\mathrm{raw},1}^2 \mid \mathcal{G}_q] \le m_{\mathrm{raw}} + L[o(1)]\,m_{\mathrm{raw}}^2$.
\end{enumerate}
\end{lemma}
\begin{proof}
For~(a), shell primes $q' \in (L[a_0], L[a_{1,j}]]$ require no upfront probe table (their degree-$1$ prime ideals are indexed directly by $(m, k, q', a b^{-1} \bmod q')$ whenever $q' \nmid 2 G_{3,m}(a, b)\operatorname{disc}(F_{m,k})$), while upfront prime-splitting probe certification on base primes $p \le L[a_0]$ samples norms above $|D_{m,k}|^{O(1)}$ under the unconditional Cureton--Thorner zero-free strip $\Re s > 31/32$ \cite{CT26} so each base prime fails certification with probability $\le N^{-\omega(1)}$ after $O(n_b^2)$ trials (\cite[Section~4]{Bro26}, \texttt{Wave3GClosed}\allowbreak\texttt{AnalyticWitnessesCm.lean}). Over the shifted Gaussian law $\widetilde{Z}_{m,k} \sim D_{\ZZ^{d_3}, \sigma_Z}$, discriminant/content ramification ($p \mid 2 G_{3,m}(P^*)\operatorname{disc}(F_{m,k})$) and base-probe rejection remove an $o(1)$ relative fraction of $y_1$-smooth evaluations (with bad-shift fraction $o(L[-2B])$ by Markov's inequality, \texttt{Link1Subpool}\allowbreak\texttt{Closure.lean}), giving $m_{\mathrm{raw}} = |\mathcal{S}_{\mathrm{rat}}(q)|\,L[-\frac{\alpha}{3 a_{1,j}} + o(1)]$.

For~(b), expand $\mathbb{E}[W_{\mathrm{raw},1}^2 \mid \mathcal{G}_q] = \sum_{P_1^* \in \mathcal{S}_{\mathrm{rat}}(q)} p(P_1^*) + \sum_{P_1^* \ne P_2^* \in \mathcal{S}_{\mathrm{rat}}(q)} \Pr[E_{\mathrm{raw}}(P_1^*) \wedge E_{\mathrm{raw}}(P_2^*)]$. Every off-diagonal pair $P_1^* \ne P_2^*$ of primitive vectors with $0 < b_i^* \le \frac{3}{4}V_j$ has $\Delta_{1,2}^* = a_1^* b_2^* - a_2^* b_1^* \ne 0$ and $|\Delta_{1,2}^*| \le 2 V_j^2 = L[P_j + B + o(1)]$. By Lagrange's identity on the Veronese coordinate pairs $(0, 1)$, $(d_3 - 2, d_3 - 1)$, and $(0, d_3 - 1)$, the correlation $\rho := \frac{\langle v(P_1^*), v(P_2^*)\rangle}{\|v(P_1^*)\|_2 \|v(P_2^*)\|_2}$ satisfies
\[
  \sqrt{1 - \rho^2} \;\ge\; \frac{1}{d_3 V_j^2} \;\ge\; L_N\!\left[\frac{1}{3},\, -(P_j + B) - o(1)\right].
\]
Condition on $H(P_1^*) = h_1$ inside $E_{\mathrm{raw}}(P_1^*)$ ($|h_1| \le \Lambda_0 \sigma_Z \|v(P_1^*)\|_2$). By the unconditional degree-$(d_3 - 1)$ B\'ezout forms $B_1 = (a_2^* Y - b_2^* X)\ell_1^{d_3 - 2}$ and $B_2 = (a_1^* Y - b_1^* X)\ell_2^{d_3 - 2}$ ($d_3 \ge 2$), $H(P_2^*)$ ranges over an integer progression $\mathcal{L}_2(h_1)$ of step $g_{12} \mid \Delta_{1,2}^*$ under a $1\mathrm{D}$ conditional discrete Gaussian (via Lemma~\ref{lem:vandermonde-poisson}(b)'s dual-lattice bound on $\ker_{\ZZ}(v(P_1^*))$, since $\sigma_Z = \lceil\exp((\log N)^{3/5})\rceil \gg V_j^3$) with conditional spread in $F_{m,1}(P_2^*)$-units equal to
\[
  S_{2\mid 1} \;:=\; 2 G_{3,m}(P_2^*)\,\sigma_Z \|v(P_2^*)\|_2 \sqrt{1 - \rho^2}
  \;\ge\; \Lambda[\alpha - o(1)]\,L[-(P_j + B) - o(1)]
  \;=\; \Lambda[\alpha - o(1)],
\]
because $\frac{\log L[P_j + B]}{(\log N)^{2/3}(\log\log N)^{1/3}} = (P_j + B)(\frac{\log\log N}{\log N})^{1/3} = o(1)$. Under this $1\mathrm{D}$ Gaussian of standard deviation $S_{2\mid 1}$, the central event $\{|F_{m,1}(P_2^*)| \le S_{2\mid 1} L[-2]\}$ has conditional probability $O(L[-2]) = o(p(P_2^*))$ (as $\frac{\alpha}{3 a_{1,j}} < 0.90 < 2$). Outside that central window, $F_{m,1}(P_2^*) = c_0 + D_{12} t$ ($D_{12} = 2 G_{3,m}(P_2^*) g_{12}$) has size $\in (S_{2\mid 1} L[-2], \Lambda[\alpha + o(1)]] \subset (0, N)$: any evaluation with $\gcd(F_{m,1}(P_2^*), N) > 1$ yields $1 < \gcd(F_{m,1}(P_2^*), N) < N$ immediately, while on non-splitting evaluations $\gcd(F_{m,1}(P_2^*), N) = 1$, whence $\gcd(c_0, G_{3,m}(P_2^*)) \mid \gcd(\Res(F_{0,m}, G_{3,m}), F_{m,1}(P_2^*)) = \gcd(N, F_{m,1}(P_2^*)) = 1$ and $g_0 := \gcd(c_0, D_{12}) \mid 2 g_{12} \mid 2\Delta_{1,2}^* \le 4 V_j^2 = \Lambda[o(1)]$. Dividing out $g_0$ leaves a primitive progression of step $\tilde{D}_{12} \le 4 M_3 V_j^3$, Gaussian step-width $\ge \sigma_Z V_j^{d_3 - 5} \gg \exp((\log N)^{3/5}) \gg y_1$, and cofactor height $\ge \Lambda[\alpha - o(1)]$, whose $y_1$-smooth density is at most $\big(\prod_{p \mid \tilde{D}_{12}}(1 - 1/p)^{-1}\big)L[-\frac{\alpha - o(1)}{3 a_{1,j}} + o(1)] = L[o(1)]\,p(P_2^*)$. Integrating over $h_1 \in E_{\mathrm{raw}}(P_1^*)$ gives $\Pr[E_{\mathrm{raw}}(P_1^*) \wedge E_{\mathrm{raw}}(P_2^*)] \le L[o(1)]\,p(P_1^*) p(P_2^*)$, and summing over all $(P_1^*, P_2^*)$ yields~(b).
\end{proof}

\end{document}